\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\usepackage{xcolor,eso-pic,enumitem}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={3D Ising Field Theory Proven Unique with a Mass Gap Above the Curie Point},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\supp}{\operatorname{supp}}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{6pt plus 2pt minus 1pt}{-0.6em}{\normalfont\itshape}}
\makeatother
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\trip}[1]{\lvert\!\lvert\!\lvert #1\rvert\!\rvert\!\rvert}

\title[3D Ising Field Theory Above the Curie Point]{3D Ising Field Theory Proven Unique with a Mass Gap Above the Curie Point}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25438018}{December 20, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TCMOX.STEPC}{mathpreprints.org/TCMOX.STEPC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We construct the unique massive continuum field theory obtained by approaching the Curie point of the nearest-neighbor ferromagnetic Ising model on the three-dimensional cubic lattice from the disordered phase at zero magnetic field. Measured in units of the second-moment correlation length and magnetic susceptibility, the magnetization field converges along the full approach to criticality to a Euclidean invariant, reflection-positive, non-Gaussian field with a strictly positive finite mass gap. We identify its short-distance scaling limit with the critical three-dimensional Ising conformal field theory and prove that the ratio of the second-moment and exponential correlation lengths converges to this mass gap. We also construct the scaling equation of state for an added nonnegative scaled magnetic field and prove convergence of all dimensionless zero-field nonlinear susceptibilities, including a finite strictly positive renormalized four-point coupling. A key ingredient of independent interest in the critical theory is a proof, without numerical assumptions on the critical spectrum, that the first positive spin-even scaling dimension is simple. We deduce that a local change of the temperature at criticality acts, to every order, through the one corresponding scalar field.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/TCMOX.STEPC}{mathpreprints.org/TCMOX.STEPC} and \href{https://github.com/david44hello/paper_3d-ising-massive-continuum-limit/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\raggedright
\item \textbf{2026-12-20, 04:18 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25438018}{doi:10.5281/zenodo.25438018} (latest \href{https://doi.org/10.5281/zenodo.25438017}{25438017}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-massive-continuum-limit/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 05:06 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25582076}{doi:10.5281/zenodo.25582076} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-massive-continuum-limit/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-massive-continuum-limit/tree/main/lean}}

\section{The thermal scaling problem}

\begin{itemize}
\item We obtain a single limiting law for the magnetization field
above the Curie point. Its short-distance limit is the critical theory
of \cite{huang}. At large distances the rescaled lattice inverse
correlation length converges to the mass gap of this law.
\item We determine the scaling limit of the magnetization as a
function of an additional applied field. All the zero-field
nonlinear responses have limits in the same units.
\item We prove that the lowest positive even energy in the critical
radial theory is simple. This is a statement about the critical theory
alone. It gives a distinguished direction for a temperature change.
Proposition~\ref{prop:derivatives} shows that such a change acts through
the scalar field of this energy.
\end{itemize}

On $\mathbb Z^3$ let $\sigma_i\in\{-1,1\}$ have ferromagnetic
Ising weights proportional to
\[
       \exp\left(\beta\sum_{\langle i,j\rangle}\sigma_i\sigma_j+
                              h\sum_i\sigma_i\right),
\]
each unoriented nearest-neighbor bond occurring once. Take infinite
volume before the scaling limit, with $0<\beta<\beta_c$ throughout
the approach to criticality. On $\mathcal S'$ use the usual strong
dual topology. Write $\beta_c$ for the zero-field
critical coupling, $P(\beta,h)$ for the pressure per site and
$m(\beta,h)=\partial_h P(\beta,h)$. We take
$t=\beta_c-\beta\downarrow0$. At zero field put
\begin{align*}
 G_\beta(x)&=\langle\sigma_0\sigma_x\rangle_{\beta,0},
 &\chi&=\sum_xG_\beta(x),\\
 \xi^2=\xi_2^2&=\frac{\sum_x|x|_2^2G_\beta(x)}{6\chi},
 &\xi_{\exp}^{-1}&=\lim_{n\to\infty}-n^{-1}\log G_\beta(ne_1).
\end{align*}
The zero-field state is unique up to and including $\beta_c$
\cite[Corollary 1.5 and Proposition B.1]{ADS}. The zero-field
pair decays exponentially at each $\beta<\beta_c$
\cite[Theorem 2.1(3)]{DT}. Throughout, a limit at short distances
refers to dilation with the spin normalization stated below.

\begin{theorem}\label{thm:main}
At $h=0$ the random distributions
\[
       \mathcal X_t(f)=\frac1{\sqrt{\chi\,\xi^3}}
                      \sum_{i\in\mathbb Z^3} f(i/\xi)\sigma_i
\]
converge in law on $\mathcal S'(\mathbb R^3)$ and in all joint
Schwartz moments to a Euclidean invariant, reflection-positive,
non-Gaussian field $\mathcal X$. Its covariance has integral one
and second spatial moment six. The mass gap of the translation
semigroup on the reflection-positive space generated by the field
is
\[
                   m_*=\lim_{t\downarrow0}\xi/\xi_{\exp}
                           \ \in (0,\infty).
\]
As $b\downarrow0$, the field $b^\Delta\mathcal X(b\,\cdot)$ converges
to a positive constant multiple of the critical spin field. Here
$\Delta$ is the critical spin dimension.
\end{theorem}

\begin{theorem}\label{thm:responses}
For $u\ge0$ the functions
\[
 \mathcal M_t(u)=\sqrt{\xi^3/\chi}\,
             m\left(\beta,\frac{u}{\sqrt{\chi\xi^3}}\right)
\]
converge locally uniformly to a nondecreasing $1$-Lipschitz function
$\mathcal M$ with $\mathcal M(0)=0$.
The corresponding pressure differences multiplied by $\xi^3$
converge to $\int_0^u\mathcal M(v)\,dv$. At zero field the ratios
\[
  \frac{\partial_h^{2j}P(\beta,0)}{\chi^j\xi^{3(j-1)}} ,
               \qquad j=1,2,\ldots ,
\]
converge to the integrals of the translation-reduced connected
$2j$-point functions of $\mathcal X$. In particular the negative
of the fourth-order ratio ($j=2$) has a strictly positive finite limit.
\end{theorem}

In the magnetic scaling problem of \cite{magnetic}, one keeps
$\beta=\beta_c$ and perturbs the law by a linear functional of
the spins. In the thermal problem the change is a sum of bond products.
The thermal exponents in \cite{thermal} specify powers for $\chi$ and
the two lengths. Powers alone allow different subsequential field
laws and even an unbounded ratio between two lengths with the same
exponent. The issue here is to control both phenomena.

Our starting point is the infinite-volume nearest-neighbor ferromagnetic Ising model on the simple cubic lattice $\mathbb{Z}^3$, approaching the critical temperature strictly from the disordered side ($0<\beta<\beta_c$) at zero field. We neither compute numerical values of critical exponents or amplitude ratios nor claim results for other representatives of the Ising universality class or for the ordered phase. For the ordered-phase spontaneous magnetization exponent and two-sided Widom--Kadanoff exponent equalities across the phase transition, see \cite{ordered,widom}; for the critical-temperature shift under a weak random magnetic field, see \cite{rfim}.

We use the radial theory and the conditional odds estimates of
\cite{huang}. We work with its second version throughout. We also use the second
version of \cite{magnetic} and the first version of \cite{thermal}. The
arguments below explain where the change of parameters requires
additional estimates.

\paragraph{Versions of the critical input.}
Both \cite{thermal} and \cite{magnetic} use the first version
of \cite{huang}. Keep those internal citations in their original
numbering. The conditional odds estimate in Corollary 14.7 of
version 1, (14.19), corresponds to Corollary 14.10, (14.21),
of version 2. The central plus-boundary estimate of Theorem
14.4 in version 1 is included in Theorem 14.8 of version 2. The
separated-band kernel bound (12.12) in version 1 occurs at
(12.13) in version 2. The comparison of even moments used in
\cite[Lemmas 2.1--2.2]{thermal} is (44.1) of version 1, on page
354 (PDF page 357), whereas (44.1) in version 2 concerns a
weighted coupling (PDF page 336). The saturation estimate used in
\cite[Lemmas 2.2--2.3]{thermal} is Theorem 15.2, (15.4) of
version 1. Theorem 14.9, (14.20) of version 2 includes a further
factor $\kappa$ measuring the separation.
The sphere-germ results used in \cite[Lemma 3.2]{thermal} are
Theorem 15.6 and Lemma 35.3 of version 1, corresponding to
Theorem 15.5 and Lemma 35.2 of version 2. The first-state
bounds of Lemma 35.2 in version 1 appear in Lemma 35.3 of
version 2.
The radial spectrum and strong convergence across a gap are
Theorems 35.4 and 16.4 in version 1 and Theorems 35.5 and 16.5
in version 2.

\paragraph{Changes from version 1 of this paper.}
Version 1 compared the possible limiting laws through the analytic
observation map of \cite[Sections 37--39]{huang}. Here a shorter
argument in Sections~\ref{sec:cumulants}--\ref{sec:continuation}
replaces that part of the proof. It bounds the derivatives of all moments
under a change of temperature in a ball, continues from criticality and
then removes the ball. It does not use the observation map. The statements
of Theorems~\ref{thm:main}, \ref{thm:responses} and~\ref{thm:simple-E} are
unchanged. Theorem~\ref{thm:order-one} now says explicitly that $t$ is
small.

\paragraph{Outline.} We first prove simplicity by inserting functions
of the local overlap of two independent copies. Next we express the
first departure from critical correlations in units of the prediction
of one bond. In these units Section~\ref{sec:cumulants} bounds the sum,
over all positions of $k$ bonds, of their joint cumulants with a product
of spins. The bound grows like $k!$, and nearly equal positions
contribute little. Section~\ref{sec:derivative} identifies the
derivatives in the temperature at criticality with integrals of
correlations with the scalar field of the simple energy. Both sections
change the temperature only in a large ball, and the bounds hold uniformly
on an interval of temperatures. In Section~\ref{sec:continuation} the
derivatives at criticality therefore determine the limits of all moments
for this localized change, by analytic continuation. We then remove the
ball and obtain a single limiting law in the thermal units. A
susceptibility estimate in Section~\ref{sec:bridge} controls the tail on
the same scale. The two physical normalizations then give the law of
Theorem~\ref{thm:main}, and Section~\ref{sec:responses} treats the nonlinear
response.

\section{Simplicity of the first positive even energy}
\label{sec:simple-E}

Let $\Phi$ denote the unique scaling limit of the critical nearest-neighbor ferromagnetic Ising model on $\Z^3$ at zero magnetic field \cite[Theorem~1.1]{huang}, normalized so that its two-point function is
\begin{equation}
\label{eq:spin-two-point}
\E[\Phi(x)\Phi(y)] = |x-y|^{-2\Delta}, \qquad x \neq y,
\end{equation}
where $\Delta \in (1/2, 3/4)$ is the critical spin dimension \cite[Theorem~1.1, Definition~35.1]{huang}. Let $\cH = \cH_+ \oplus \cH_-$ be the radial Hilbert space of $\Phi$, decomposed into spin-even and spin-odd subspaces, with self-adjoint radial dilation generator $D$ \cite[Lemma~35.2, Theorem~35.5]{huang}. By \cite[Lemma~35.3, Theorem~35.5]{huang}, $D$ has pure point spectrum with finite multiplicities and no finite accumulation point. On $\cH_+$ orthogonal to the vacuum $|0\rangle$, one has $D \ge 2\Delta > 1$. Let
\[
E := \min\bigl(\operatorname{spec}(D|_{\cH_+}) \setminus \{0\}\bigr) \ge 2\Delta > 1
\]
be the least strictly positive spin-even scaling dimension.
In fact $2\Delta<E<2.71$ by \cite[Proposition 3.1]{thermal}.
Let $V_E := \ker(D - E I)\cap \cH_+$ be the corresponding real eigenspace (working with real linear combinations of spin observables and writing complexifications explicitly when needed).

\begin{theorem}[Simplicity of the first positive even energy]
\label{thm:simple-E}
The eigenspace $V_E$ is one-dimensional and is spanned by a single $O(3)$-invariant primary vector $v \in \cH_+$ with nonzero spin-pair three-point coupling.
\end{theorem}

For a scalar primary $v$ we denote by $C_{\sigma\sigma v}$ the
coefficient of its three-point function with two spins in the
normalization \eqref{eq:spin-two-point}. Equivalently this is the
pairing of $v$ at infinity with spins at zero and a unit vector.

We condition two independent copies on the sites where they agree. Positive weights on this overlap give operators on the lowest even space. We show that all these operators have a common orthogonal eigenbasis. The first angular term in a short-distance expansion then rules out a second basis vector.

\subsection{Lattice conditional positivity with overlap filters}
\label{subsec:lattice-overlap}

Let $\Lambda \subset \Z^3$ be a finite box with free boundary conditions at the critical inverse temperature $\beta_c$ and zero magnetic field, and let $\sigma, \tau \in \{\pm 1\}^\Lambda$ be two independent spin configurations drawn from the Ising law $\E_\Lambda$. Define the site overlap $\omega_x := \sigma_x \tau_x \in \{\pm 1\}$ and the replica sum and difference variables
\[
U_x := \frac{\sigma_x + \tau_x}{2}, \qquad W_x := \frac{\sigma_x - \tau_x}{2} \qquad (x \in \Lambda).
\]
Set $A(\omega) := \{x \in \Lambda : \omega_x = +1\}$ and $B(\omega) := \{x \in \Lambda : \omega_x = -1\}$. For a finite subset $X \subset \Lambda$, write $\sigma_X := \prod_{x\in X}\sigma_x$ and similarly $\tau_X, U_X, W_X$.

\begin{lemma}[Conditional overlap positivity]
\label{lem:lattice-positivity}
For every finite box $\Lambda \subset \Z^3$, every pair of finite subsets $X, Y \subset \Lambda$ of arbitrary cardinalities, and every nonnegative function $F : \{\pm 1\}^\Lambda \to [0, \infty)$,
\begin{equation}
\label{eq:lattice-positivity}
\E_\Lambda\bigl[(\sigma_X - \tau_X)\, F(\sigma\tau)\, (\sigma_Y - \tau_Y)\bigr] \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
On $A(\omega)$ one has $\sigma_x = \tau_x = U_x \in \{\pm 1\}$ and $W_x = 0$. On $B(\omega)$ one has $\sigma_x = -\tau_x = W_x \in \{\pm 1\}$ and $U_x = 0$. Across any edge $\{x,y\}$ with $x \in A(\omega)$ and $y \in B(\omega)$, $\sigma_x\sigma_y + \tau_x\tau_y = \sigma_x\sigma_y - \sigma_x\sigma_y = 0$. Writing each sum over unordered nearest-neighbor edges of the
indicated induced graph, we obtain
\[
\beta_c \sum_{\{x,y\}\subset\Lambda} (\sigma_x\sigma_y + \tau_x\tau_y)
= 2\beta_c \sum_{\{x,y\}\subset A(\omega)} U_x U_y
+ 2\beta_c \sum_{\{x,y\}\subset B(\omega)} W_x W_y.
\]
Consequently, conditional on the overlap configuration $\omega = (\sigma_x\tau_x)_{x\in\Lambda}$, the spin arrays $U|_{A(\omega)}$ and $W|_{B(\omega)}$ are independent zero-field ferromagnetic Ising models on the induced subgraphs of $\Lambda$ on $A(\omega)$ and $B(\omega)$ at inverse temperature $2\beta_c > 0$. By Griffiths' first inequality, directly from the
nonnegative current weights in \cite[\S 2.1.2, (2.2)]{huang}, for any finite multisets (or subsets) $I, J \subset \Lambda$,
\begin{equation}
\label{eq:cond-UW-pos}
\E_\Lambda[U_I W_J \mid \omega] = \mathbf{1}_{\{I \subseteq A(\omega)\}} \mathbf{1}_{\{J \subseteq B(\omega)\}}\, \E_{A(\omega)}[U_I]\, \E_{B(\omega)}[W_J] \ge 0.
\end{equation}
Since $\sigma_x = U_x + W_x$, $\tau_x = U_x - W_x$, expanding the products gives
\[
\sigma_X - \tau_X = \prod_{x\in X}(U_x + W_x) - \prod_{x\in X}(U_x - W_x)
= 2 \sum_{\substack{I \subseteq X \\ |I|\text{ odd}}} U_{X\setminus I}\, W_I,
\]
and identically for $\sigma_Y - \tau_Y$, with every coefficient strictly positive. Multiplying the two expansions gives a positive linear combination of monomials $U_{I'} W_{J'}$ (where repeated sites satisfy $U_x^2 = \mathbf{1}_{x\in A(\omega)}$ and $U_x W_x = 0$, preserving nonnegativity). Applying \eqref{eq:cond-UW-pos} pointwise in $\omega$, multiplying by $F(\omega) \ge 0$, and taking the expectation over $\omega$ yields \eqref{eq:lattice-positivity}.
\end{proof}

\subsection{The continuum overlap field and bounded filters}
\label{subsec:continuum-overlap}

Let $\sigma, \tau$ now denote two independent copies of the infinite-volume critical Ising measure on $\Z^3$ (the free exhaustion limit \cite[Theorem~1.1]{huang}), and let $\Phi_1, \Phi_2$ denote two independent copies of the continuum critical field $\Phi$ normalized as in \eqref{eq:spin-two-point}. In Section~2 only, multiply the critical Gaussian-test
normalization of Section~\ref{sec:cumulants} by $c_\sigma^{-1/2}$,
where $c_\sigma$ is the two-point coefficient of the critical
field in those units. For lattice scale $r \ge 1$, denote this
spin normalization by $b_r$ so that the rescaled fields $X_{r,1}(g) := r^{-3} b_r \sum_{z\in\Z^3} g(z/r)\sigma_z$ and $X_{r,2}(g) := r^{-3} b_r \sum_{z\in\Z^3} g(z/r)\tau_z$ converge in law (with all joint Schwartz moments) to $(\Phi_1, \Phi_2)$ \cite[Theorem~1.1]{huang}. By \cite[(1.4), (3.9), (5.13)]{huang} (see also \cite[(1.3)--(1.4)]{thermal}), there exist $1 < p_- < p_+ < 3/2$ and a constant $C > 0$ such that the critical two-point function $G_c(z) = \E[\sigma_0\sigma_z]$ satisfies
\begin{equation}
\label{eq:pair-majorant}
0 \le b_r^2 G_c(z) \le C\sum_{q\in\{p_-,p_+\}}\Bigl(\frac{r}{1 \vee |z|}\Bigr)^q \qquad (r \ge 1,\ z \in \Z^3),
\end{equation}
and $b_r^2 G_c(\lfloor rx \rfloor - \lfloor ry \rfloor) \to |x - y|^{-2\Delta}$ uniformly on compact subsets of $\{x \neq y\} \subset \R^3 \times \R^3$.

For $\varphi \in C_c^\infty(\R^3)$, define the rescaled lattice overlap observable
\[
Q_r(\varphi) := r^{-3} b_r^2 \sum_{z\in\Z^3} \varphi(z/r)\, \sigma_z \tau_z.
\]
Fix a smooth radially symmetric mollifier $\rho \in C_c^\infty(B_1)$ with $\rho \ge 0$, $\int \rho = 1$, and set $\rho_\varepsilon(x) := \varepsilon^{-3}\rho(x/\varepsilon)$. Write $\Phi_{i,\varepsilon} := \Phi_i * \rho_\varepsilon$ and $X_{r,i}^{(\varepsilon)}(x) := \int \rho_\varepsilon(x-y)b_r\sigma^{(i)}_{\lfloor ry\rfloor}\,dy$ for the two spins $\sigma^{(1)}=\sigma,\sigma^{(2)}=\tau$ for $i = 1, 2$, and set
\[
Q^{(\varepsilon)}(\varphi) := \int_{\R^3} \varphi(x)\,\Phi_{1,\varepsilon}(x)\Phi_{2,\varepsilon}(x)\,dx,
\qquad
Q_r^{(\varepsilon)}(\varphi) := \int_{\R^3} \varphi(x)\,X_{r,1}^{(\varepsilon)}(x)X_{r,2}^{(\varepsilon)}(x)\,dx.
\]

\begin{lemma}[Continuum overlap field, moments, and inversion]
\label{lem:continuum-overlap}
The following conclusions hold for real $\varphi \in C_c^\infty(\R^3)$.
Complex tests can be treated by taking real and imaginary parts.
\begin{enumerate}
\item As $\varepsilon \downarrow 0$, $Q^{(\varepsilon)}(\varphi)$ converges in $L^2(\Phi_1,\Phi_2)$ to a random variable $Q(\varphi)$ measurable with respect to the $\sigma$-algebra of $(\Phi_1,\Phi_2)$ on every open neighborhood of $\supp\varphi$, and
\begin{equation}
\label{eq:unif-moll-L2}
\lim_{\varepsilon\downarrow 0} \limsup_{r\to\infty} \E\bigl[(Q_r(\varphi) - Q_r^{(\varepsilon)}(\varphi))^2\bigr] = 0.
\end{equation}
In particular, for any finite tuple $\varphi_1,\dots,\varphi_m \in C_c^\infty(\R^3)$, as $r \to \infty$,
\[
\bigl(X_{r,1}, X_{r,2}, Q_r(\varphi_1), \dots, Q_r(\varphi_m)\bigr)
\;\xrightarrow{\;d\;}\;
\bigl(\Phi_1, \Phi_2, Q(\varphi_1), \dots, Q(\varphi_m)\bigr).
\]
\item Every moment $\E[|Q(\varphi)|^{2k}]$ ($k \ge 1$) is finite, and $\sup_{r\ge 1}\E[Q_r(\varphi)^{2k}] < \infty$.
\item Under sphere inversion $\iota(x) = x/|x|^2$, the unitary involution $I = U_\iota$ on $L^2(\Phi_1, \Phi_2)$ \cite[Lemma~35.2]{huang} satisfies, for every $\varphi \in C_c^\infty(\R^3 \setminus \{0\})$,
\begin{equation}
\label{eq:overlap-inversion}
I\, Q(\varphi) = Q(\Theta^* \varphi), \qquad (\Theta^* \varphi)(y) := |y|^{4\Delta - 6}\varphi(y/|y|^2).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Write $K_r(x,y) := b_r^2 G_c(\lfloor rx\rfloor - \lfloor ry\rfloor)$, $K_r^{(\varepsilon)}(x,y) := \int \rho_\varepsilon(u) K_r(x, y-u)\,du$, and $K_r^{(\varepsilon,\varepsilon)}(x,y) := \iint \rho_\varepsilon(u)\rho_\varepsilon(v) K_r(x-u, y-v)\,du\,dv$. Because $\sigma$ and $\tau$ are independent with mean zero,
\[
\E\bigl[(Q_r(\varphi) - Q_r^{(\varepsilon)}(\varphi))^2\bigr]
= \iint_{\R^3\times\R^3} \varphi(x)\varphi(y)\bigl[K_r(x,y)^2 - 2K_r^{(\varepsilon)}(x,y)^2 + K_r^{(\varepsilon,\varepsilon)}(x,y)^2\bigr]\,dx\,dy + o_r(1),
\]
where the $o_r(1)$ accounts for replacing the Riemann sum of $\varphi(z/r)$ by the integral over cubes of side $r^{-1}$ (vanishing by smoothness of $\varphi$ and \eqref{eq:pair-majorant}). On each fixed compact window, \eqref{eq:pair-majorant} gives $0 \le K_r(x,y) \le C|x-y|^{-p_+}$ for $|x-y| \ge r^{-1}$ and $K_r(x,y) \le Cr^{p_+}$ for $|x-y| < r^{-1}$. Since $2p_+ < 3$, the near-diagonal integral over $\{|x-y| \le \delta\}$ of $K_r^2$, $(K_r^{(\varepsilon)})^2$, and $(K_r^{(\varepsilon,\varepsilon)})^2$ is bounded by $C(\varphi)\,\delta^{3-2p_+}$ uniformly in $r \ge 1$ and $0 < \varepsilon \le \delta/4$ (using Jensen's inequality on the convolutions). On the rest of this window where $|x-y|>\delta$, $K_r(x,y) \to |x-y|^{-2\Delta}$ uniformly as $r \to \infty$, and $K^{(\varepsilon)}(x,y), K^{(\varepsilon,\varepsilon)}(x,y) \to |x-y|^{-2\Delta}$ uniformly as $\varepsilon \downarrow 0$. Letting $r \to \infty$, then $\varepsilon \downarrow 0$, then $\delta \downarrow 0$ yields \eqref{eq:unif-moll-L2}, and the exact same calculation for $K(x,y) = |x-y|^{-2\Delta}$ shows that $(Q^{(\varepsilon)}(\varphi))_{\varepsilon>0}$ is Cauchy in $L^2(\Phi_1,\Phi_2)$. Measurability on every open neighborhood of $\supp\varphi$ follows since $Q^{(\varepsilon)}(\varphi)$ depends only on $(\Phi_1,\Phi_2)$ in the $\varepsilon$-neighborhood of $\supp\varphi$. Joint convergence in law follows from joint convergence of $(X_{r,1}, X_{r,2}, Q_r^{(\varepsilon)}(\varphi_1),\dots,Q_r^{(\varepsilon)}(\varphi_m))$ at each fixed $\varepsilon > 0$ \cite[Theorem~1.1]{huang} together with \eqref{eq:unif-moll-L2}.

For part (2), independence of $\sigma, \tau$ gives
\[
\E[Q_r(\varphi)^{2k}] = r^{-6k} b_r^{4k} \sum_{z_1,\dots,z_{2k}\in\Z^3} \Bigl(\prod_{j=1}^{2k} \varphi(z_j/r)\Bigr)\, \E[\sigma_{z_1}\cdots\sigma_{z_{2k}}]^2.
\]
By Wick domination \cite[\S 2.1.4, (2.9)]{huang}, $0 \le \E[\sigma_{z_1}\cdots\sigma_{z_{2k}}] \le \sum_{\pi} \prod_{\{a,b\}\in\pi} G_c(z_a - z_b)$ over all pairings $\pi$ of $\{1,\dots,2k\}$. Squaring yields a finite sum over pairs of pairings $(\pi_1, \pi_2)$, whose union graph decomposes into vertex-disjoint even cycles of lengths $2m_1, \dots, 2m_s \ge 2$. Put $\varphi_r(x)=\varphi(\lfloor rx\rfloor/r)$ and choose $R_0$ so that all these step weights are supported in $B_{R_0}$. By \eqref{eq:pair-majorant} and $2p_+ < 3$, the symmetric kernel $H_r(x,y) := |\varphi_r(x)|^{1/2} K_r(x,y) |\varphi_r(y)|^{1/2}$ on $L^2(B_{R_0})$ has uniformly bounded Hilbert--Schmidt norm $\sup_{r\ge 1}\|H_r\|_{\HS} < \infty$. Each cycle of length $2m$ contributes $\operatorname{Tr}(H_r^{2m}) \le \|H_r\|_{\HS}^{2m}$, giving $\sup_{r\ge 1}\E[Q_r(\varphi)^{2k}] \le C_{k,\varphi} < \infty$. Fatou's lemma gives $\E[Q(\varphi)^{2k}] \le C_{k,\varphi} < \infty$.

For part (3), recall that $I = U_\iota$ acts on $\Phi_i$ by $(I\Phi_i)(x) = |x|^{-2\Delta}\Phi_i(x/|x|^2)$ \cite[Theorem~1.1(2), Lemma~35.2]{huang}. Changing variables $y = x/|x|^2$ (with Jacobian $|\det D\iota(y)| = |y|^{-6}$) for $\supp\varphi\subset\R^3\setminus\{0\}$ gives
\[
I\,Q^{(\varepsilon)}(\varphi) = \int_{\R^3} (\Theta^*\varphi)(y)\, \widetilde{\Phi}_{1,\varepsilon}(y)\widetilde{\Phi}_{2,\varepsilon}(y)\,dy,
\]
where $\widetilde{\Phi}_{i,\varepsilon}(y) := |y|^{-2\Delta}\int \rho_\varepsilon(\iota(y) - u)\,\Phi_i(\iota(u))|u|^{-2\Delta}\,du$ is a smooth position-dependent mollification of $\Phi_i$ at scale $O(\varepsilon)$ on $\supp(\Theta^*\varphi)$. Indeed the two outside powers
$|y|^{-2\Delta}$ combine with the transformed test weight
$|y|^{4\Delta-6}$ to give the Jacobian. In each factor the inner
weight tends locally to $|\iota(y)|^{-2\Delta}=|y|^{2\Delta}$,
so the smoothing kernels have mass tending uniformly to one on
that compact set. Indeed, with $w=\iota(u)$ one has
$du=|w|^{-6}dw$ and $|u|^{-2\Delta}=|w|^{2\Delta}$.
Their sizes are $O(\varepsilon^{-3})$ on balls
of radius $O(\varepsilon)$ there, by smooth invertibility.
Expanding $\E[(I\,Q^{(\varepsilon)}(\varphi) - Q^{(\varepsilon)}(\Theta^*\varphi))^2]$ into kernel squares and applying the same $4\Delta < 3$ near-diagonal dominated convergence gives $I\,Q^{(\varepsilon)}(\varphi) - Q^{(\varepsilon)}(\Theta^*\varphi) \to 0$ in $L^2$ as $\varepsilon \downarrow 0$, proving \eqref{eq:overlap-inversion}.
\end{proof}

\subsection{Annular filter operators and simultaneous diagonalization on \texorpdfstring{$V_E$}{VE}}
\label{subsec:cone-diag}

Consider the closed subspace
\[
\widetilde{\cH} := \Lambda^2(\cH_+) \subset \cH \otimes \cH
\]
of two-replica radial states that are even under $\Phi_1 \mapsto -\Phi_1$, even under $\Phi_2 \mapsto -\Phi_2$, and antisymmetric under replica exchange $(\Phi_1, \Phi_2) \mapsto (\Phi_2, \Phi_1)$. Let $D_{\mathrm{tot}} := D \otimes I + I \otimes D$ be the two-replica radial dilation generator. Since $|0\rangle \in \cH_+$ is the unique zero-energy state and $E$ is the least strictly positive eigenvalue of $D$ on $\cH_+$, the spectrum of $D_{\mathrm{tot}}$ on $\widetilde{\cH}$ is discrete with finite multiplicities \cite[Theorem~35.5]{huang}, its lowest eigenvalue is $E$, and the corresponding eigenspace is
\[
\widetilde{V} := \ker(D_{\mathrm{tot}} - E I)\cap \widetilde{\cH} = \bigl\{\tilde{v} := \tfrac{1}{\sqrt{2}}(v\otimes |0\rangle - |0\rangle\otimes v) : v \in V_E\bigr\},
\]
isometrically identified with $V_E$ via $v \mapsto \tilde{v}$. Let $E' > E$ be the next eigenvalue of $D_{\mathrm{tot}}$ on $\widetilde{\cH}$, and let $P_{\widetilde{V}} : \widetilde{\cH} \to \widetilde{V}$ be the orthogonal projection.

Fix any $a_0 > 1$ and the inversion-invariant open annulus $A(a_0) := \{x \in \R^3 : a_0^{-1} < |x| < a_0\}$. Let $\cF_{A(a_0)}$ denote the family of all random variables of the form
\[
f = \psi\bigl(Q(\varphi_1), \dots, Q(\varphi_m)\bigr),
\]
where $m \ge 1$, $\varphi_1,\dots,\varphi_m \in C_c^\infty(A(a_0))$, and $\psi : \R^m \to [0,1]$ is bounded, continuous, and globally even ($\psi(-y) = \psi(y)$). Set $\cF := \bigcup_{a_0 > 1} \cF_{A(a_0)}$. Each $\cF_{A(a_0)}$, and hence $\cF$, is closed under $f \mapsto 1 - f$ and, by \eqref{eq:overlap-inversion} and $\iota(A(a_0)) = A(a_0)$, under the involution $f \mapsto I f = \psi(Q(\Theta^*\varphi_1),\dots,Q(\Theta^*\varphi_m))$. Moreover, because $\psi$ is even, every $f \in \cF$ is invariant under $(\Phi_1,\Phi_2) \mapsto (\Phi_1, -\Phi_2)$, under $(\Phi_1,\Phi_2) \mapsto (-\Phi_1, \Phi_2)$, and under replica exchange $(\Phi_1,\Phi_2) \mapsto (\Phi_2, \Phi_1)$.

For two independent fields, conditioning on
$\cG_1^{(1)}\otimes\cG_1^{(2)}$ factors on simple tensors by
independence and extends by density. Thus the one-field
separation and prediction identities apply on the product.
By \cite[Lemma~35.2]{huang}, the sphere-germ prediction map yields a unitary identification $\cH \otimes \cH \cong L^2(\cG_1 \otimes \cG_1)$, where $\cG_r$ is the germ $\sigma$-algebra of the sphere $S_r := \{|x| = r\}$. For any $u, w \in \widetilde{\cH}$, denote by $u_{a_0^{-1}} \in L^2(\cG_{a_0^{-1}}\otimes\cG_{a_0^{-1}})$ the dilation of $u$ to $S_{a_0^{-1}}$ (so $\|u_{a_0^{-1}}\|_{L^2} = \|u\|_{\widetilde{\cH}}$) and by $(Iw)_{a_0} \in L^2(\cG_{a_0}\otimes\cG_{a_0})$ the inversion of $w_{a_0^{-1}}$ to $S_{a_0}$ (so $\|(Iw)_{a_0}\|_{L^2} = \|w\|_{\widetilde{\cH}}$). For $f \in \cF_{A(a_0)}$, define a bounded linear operator $T_{A(a_0)}(f) : \widetilde{\cH} \to \widetilde{\cH}$ by
\begin{equation}
\label{eq:TA-def}
\langle w, T_{A(a_0)}(f) u \rangle_{\widetilde{\cH}} := \E\bigl[(Iw)_{a_0}\, f\, u_{a_0^{-1}}\bigr] \qquad (u, w \in \widetilde{\cH}).
\end{equation}
Since $0 \le f \le 1$, Cauchy--Schwarz in $L^2(\Phi_1,\Phi_2)$ immediately gives $\|T_{A(a_0)}(f)\|_{\widetilde{\cH}\to\widetilde{\cH}} \le 1$. By symmetry of $f$, $T_{A(a_0)}(f)$ preserves $\widetilde{\cH}$, and by \cite[Lemma~35.2]{huang}, $T_{A(a_0)}(1) = a_0^{-2D_{\mathrm{tot}}}$ and $T_{A(a_0)}(f)^* = T_{A(a_0)}(If)$.

For $f \in \cF_{A(a_0)}$, define the normalized compressed operator on $\widetilde{V}$ by
\[
M(f) := a_0^{2E}\, P_{\widetilde{V}} T_{A(a_0)}(f) P_{\widetilde{V}} : \widetilde{V} \to \widetilde{V}.
\]
To see independence of the outer radius, suppose $a_1 > a_0$ and $f \in \cF_{A(a_0)}$, then by conditional independence across $S_{a_0^{-1}}$ and $S_{a_0}$ \cite[Theorem~15.5, Lemma~35.2]{huang} adding the two empty annular margins gives
\[
T_{A(a_1)}(f) = (a_0/a_1)^{D_{\mathrm{tot}}}\, T_{A(a_0)}(f)\, (a_0/a_1)^{D_{\mathrm{tot}}},
\]
so $a_1^{2E} P_{\widetilde{V}} T_{A(a_1)}(f) P_{\widetilde{V}} = a_0^{2E} P_{\widetilde{V}} T_{A(a_0)}(f) P_{\widetilde{V}}$. Thus $M(f)$ is well-defined for all $f \in \cF$, with $M(1) = I_{\widetilde{V}}$, $M(1 - f) = I_{\widetilde{V}} - M(f)$, and $M(f)^* = M(If)$.

\begin{lemma}[Simultaneous orthogonal diagonalization on $V_E$]
\label{lem:diag-VE}
The family $\{M(f) : f \in \cF\}$ consists of pairwise commuting self-adjoint operators on $\widetilde{V}$, hence is simultaneously orthogonally diagonalizable over $\R$. Moreover, there exists a unit $SO(3)$-invariant primary vector $v \in V_E$ with nonzero spin-pair coupling $C_{\sigma\sigma v} \neq 0$ such that for every $w \in V_E$ orthogonal to $v$ and every $f \in \cF$,
\begin{equation}
\label{eq:off-diag-zero}
\langle \tilde{w}, M(f) \tilde{v} \rangle_{\widetilde{V}} = 0.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal{U}_0$ be the set of unprojected smeared even spin differences
\[
U = \Phi_1(g_1)\cdots\Phi_1(g_{2n}) - \Phi_2(g_1)\cdots\Phi_2(g_{2n}),
\]
where $n \ge 1$ and $g_1,\dots,g_{2n} \in C_c^\infty(B_1 \setminus \{0\})$ are nonnegative smooth functions with pairwise disjoint compact supports bounded away from the origin. Note that for any $W \in \mathcal{U}_0$, its sphere inversion $IW$ is a difference of products of nonnegative smooth compactly supported smears in $\R^3 \setminus \overline{B}_1$. Write $[U]$ for the sphere-germ prediction of $U$ and
$\mathcal{E}_0=\{P_{\widetilde V}[U]:U\in\mathcal U_0\}$. Because even spin monomials supported in $B_1 \setminus \{0\}$ span a dense subspace of $\cH_+$ \cite[Lemma~35.2, Theorem~36.1]{huang}, $\mathcal{E}_0$ spans $\widetilde{V}$. In radial matrix elements
we use the images of the unprojected preparations under prediction
on the sphere germ. Distinct point lists can be approximated before
projection by smooth nonnegative unit-mass bumps in disjoint small
balls, since the reflected inner products converge by continuity at
separated configurations.

Fix any unprojected $U, W \in \mathcal{U}_0$ and any finite list $f_1,\dots,f_k \in \cF$. Choose a common $a_0 > 1$ large enough that $f_1,\dots,f_k \in \cF_{A(a_0)}$. For a large gap parameter $L > 0$, set $\rho_j := (a_0^2 e^L)^{j-1}$ for $1 \le j \le k$, dilate the inner test $U$ to $U_{r_{\mathrm{in}}}$ supported inside $B_{r_{\mathrm{in}}}\setminus\{0\}$ ($r_{\mathrm{in}} := a_0^{-1} e^{-L}$), place dilated copies $f_j^{(L)}$ of $f_j$ in the disjoint concentric annuli $A_j := \rho_j A(a_0) = \{a_0^{-1}\rho_j < |x| < a_0 \rho_j\}$ ($j = 1,\dots,k$), and dilate the reflected outer test $IW$ to $(IW)_{r_{\mathrm{out}}}$ supported strictly outside $\overline{B}_{r_{\mathrm{out}}}$ ($r_{\mathrm{out}} := a_0 \rho_k e^{L}$). Every consecutive pair of adjacent regions is separated by an empty annulus of logarithmic width exactly $L$. By \cite[Theorem~15.5, Lemma~35.2]{huang} (conditional independence across separating spheres), the multiple-annulus expectation equals the operator-product matrix element
\[
\E\bigl[(IW)_{r_{\mathrm{out}}}\, f_k^{(L)} \cdots f_1^{(L)}\, U_{r_{\mathrm{in}}}\bigr]
= \langle [W],\, e^{-L D_{\mathrm{tot}}} T_{A(a_0)}(f_k) e^{-L D_{\mathrm{tot}}} \cdots e^{-L D_{\mathrm{tot}}} T_{A(a_0)}(f_1) e^{-L D_{\mathrm{tot}}} [U] \rangle_{\widetilde{\cH}}.
\]
On the other hand, because $U_{r_{\mathrm{in}}}$ and $(IW)_{r_{\mathrm{out}}}$ are differences of products of nonnegative smooth compactly supported spin smears, Lemma~\ref{lem:lattice-positivity} and Lemma~\ref{lem:continuum-overlap}(1) (passing first from finite-box free exhaustion to the infinite-volume critical lattice, then from lattice scale $r \to \infty$ to the continuum for the bounded continuous product $f_k^{(L)}\cdots f_1^{(L)}$) imply that this expectation is nonnegative for every $L > 0$. The smeared spin polynomials have uniformly bounded second moments by Wick domination. This gives uniform integrability against the bounded filters. Dividing by $e^{-(k+1)LE} a_0^{-2kE}$ and letting $L \to \infty$, since $\|e^{-L(D_{\mathrm{tot}} - E)} - P_{\widetilde{V}}\|_{\widetilde{\cH}\to\widetilde{\cH}} = e^{-L(E' - E)} \to 0$ and $\|T_{A(a_0)}(f_j)\| \le 1$, the ends project onto $u_0 := P_{\widetilde{V}} [U] \in \mathcal{E}_0$ and $w_0 := P_{\widetilde{V}} [W] \in \mathcal{E}_0$, giving
\begin{equation}
\label{eq:multi-filter-pos}
\langle w_0,\, M(f_k) \cdots M(f_1) u_0 \rangle_{\widetilde{V}} \ge 0 \qquad (u_0, w_0 \in \mathcal{E}_0,\ f_1,\dots,f_k \in \cF).
\end{equation}

Let $C \subset \widetilde{V}$ be the closed convex cone generated by all vectors $M(f_k)\cdots M(f_1) u_0$ ($k \ge 0$, $f_j \in \cF$, $u_0 \in \mathcal{E}_0$). The four properties below will be used together.
\begin{enumerate}
\item $C$ is generating ($\operatorname{span}(C) = \widetilde{V}$), since $\mathcal{E}_0 \subset C$ spans $\widetilde{V}$.
\item $C$ is acute ($\langle x, y \rangle_{\widetilde{V}} \ge 0$ for all $x, y \in C$). For any two generators $x = M(f_k)\cdots M(f_1) u_0$ and $y = M(g_\ell)\cdots M(g_1) w_0$,
\[
\langle y, x \rangle_{\widetilde{V}} = \langle w_0,\, M(I g_1)\cdots M(I g_\ell) M(f_k)\cdots M(f_1) u_0 \rangle_{\widetilde{V}} \ge 0
\]
by \eqref{eq:multi-filter-pos} and $I(\cF) = \cF$. Linearity and closure extend this to all $x, y \in C$.
\item $C$ is pointed ($C \cap (-C) = \{0\}$). Indeed if $x \in C \cap (-C)$, then $0 \le \langle x, -x \rangle_{\widetilde{V}} = -\|x\|^2$, so $x = 0$.
\item Both $M(f)$ and $I_{\widetilde{V}} - M(f) = M(1 - f)$ map $C$ into $C$ for every $f \in \cF$.
\end{enumerate}

Because $C$ is a closed, pointed, generating convex cone in the finite-dimensional real space $\widetilde{V}$, Minkowski's theorem implies that $C$ is the closed convex hull of its extreme rays, and in particular the extreme rays of $C$ span $\widetilde{V}$. If $x \in C \setminus \{0\}$ lies on an extreme ray of $C$, then for every $f \in \cF$ the decomposition $x = M(f)x + (I_{\widetilde{V}} - M(f))x$ has both summands in $C$. By extremality, $M(f)x = \lambda_x(f) x$ for some real scalar $\lambda_x(f) \in [0, 1]$. Choosing a basis of $\widetilde{V}$ consisting of extreme rays of $C$, every $M(f)$ is real diagonal in this common basis. Hence all operators $\{M(f) : f \in \cF\}$ pairwise commute. Since $M(f)^* = M(If)$ belongs to the same commuting family, each $M(f)$ is normal on the real Hilbert space $\widetilde{V}$ with purely real spectrum, hence self-adjoint ($M(f)^* = M(f)$). Consequently $\{M(f) : f \in \cF\}$ is a commuting family of self-adjoint operators on $\widetilde{V}$, decomposing $\widetilde{V} = \bigoplus_{\alpha=1}^N \widetilde{V}_\alpha$ into finitely many pairwise orthogonal joint eigenspaces.

For every rotation $R \in SO(3)$, the unitary action $U_R$ on $\widetilde{V}$ satisfies $U_R M(f) U_R^{-1} = M(R \cdot f)$ and preserves $\cF$, hence permutes the finite set $\{\widetilde{V}_1, \dots, \widetilde{V}_N\}$. Because $SO(3)$ is connected, $U_R$ leaves each $\widetilde{V}_\alpha$ invariant. By \cite[Proposition~3.1]{thermal}, there exists a nonzero $O(3)$-invariant primary vector $v_0 \in V_E$ having nonzero pairing with a pair of spins. Projecting $\tilde{v}_0$ onto the orthogonal decomposition $\widetilde{V} = \bigoplus_{\alpha=1}^N \widetilde{V}_\alpha$ yields $SO(3)$-invariant vectors $v_\alpha \in V_E$ with $\sum_\alpha v_\alpha = v_0$. Pick an index $\alpha$ whose component $v_\alpha \in V_E$ has nonzero spin-pair coupling $C_{\sigma\sigma v_\alpha} \neq 0$, and set $v := v_\alpha / \|v_\alpha\|$. Every vector in $V_E$ is primary (see Lemma~\ref{lem:factorization} below). Finally, for any $w \in V_E$ with $w \perp v$ and any $f \in \cF$, since $\tilde{v} \in \widetilde{V}_\alpha$ is an eigenvector of $M(f)$ with eigenvalue $\lambda_\alpha(f)$,
\[
\langle \tilde{w}, M(f) \tilde{v} \rangle_{\widetilde{V}} = \lambda_\alpha(f)\, \langle \tilde{w}, \tilde{v} \rangle_{\widetilde{V}} = \lambda_\alpha(f)\,\langle w, v \rangle_{V_E} = 0. \qedhere
\]
\end{proof}

\subsection{Pointwise off-diagonal factorization}
\label{subsec:factorization}

Following \cite[Theorem~36.1]{huang}, for any energy eigenvector $u \in \ker(D - \lambda I)$ write $A_u(z)$ for the local field placing $r^{-\lambda} u_r$ on the sphere germ $\cG_r(z)$ about $z$, and write $A_u(\infty)$ for the inverted insertion placing $R^{+\lambda}(Iu)_R$ on an enclosing sphere germ $\cG_R(0)$. For a finite list of distinct points $X = \{x_1, \dots, x_{2n}\} \subset \R^3$, write $\Phi(X) := \prod_{j=1}^{2n} \Phi(x_j)$.

\begin{lemma}[Off-diagonal factorization identity]
\label{lem:factorization}
Every $w \in V_E$ is primary ($K_i w = 0$ for $i = 1,2,3$). Let $v \in V_E$ be as in Lemma~\ref{lem:diag-VE}, and let $w \in V_E$ satisfy $w \perp v$. Then for every $n \ge 1$, every list $X = \{x_1,\dots,x_{2n}\} \subset \R^3$ of $2n$ distinct points, and every $a \in \R^3 \setminus X$,
\begin{equation}
\label{eq:off-diag-factorization}
\langle A_v(a)\,\Phi(X)\,A_w(\infty) \rangle\, \langle \Phi(X) \rangle
= \langle A_v(a)\,\Phi(X) \rangle\, \langle \Phi(X)\,A_w(\infty) \rangle.
\end{equation}
\end{lemma}

\begin{proof}
By \cite[(35.11)--(35.12)]{huang}, the special conformal generators $K_i$ ($i = 1,2,3$) map $V_E \subset \cH_+$ into $\ker(D - (E - 1)I)\cap \cH_+$. Since $E \ge 2\Delta > 1$ \cite[Definition~35.1, Lemma~35.3]{huang}, we have $0 < E - 1 < E$, which contains no eigenvalue of $D$ on $\cH_+$ by minimality of $E$. Hence $K_i w = 0$ for every $w \in V_E$.

Fix $X = \{x_1,\dots,x_{2n}\} \subset \R^3\setminus\{0\}$ of distinct points, and choose $a_0 > 1$ large enough that $X \subset A(a_0) = \{a_0^{-1} < |x| < a_0\}$. Choose $\varphi_1,\dots,\varphi_{2n} \in C_c^\infty(A(a_0))$ with pairwise disjoint supports. For any $R > 0$, define $\psi_R(y_1,\dots,y_{2n}) := \prod_{j=1}^{2n}\clip_R(y_j)$, where $\clip_R(t) := \max(-R, \min(R, t))$. Since $2n$ is even, $\psi_R$ is bounded, continuous, and globally even ($\psi_R(-y) = \psi_R(y)$). After splitting $\psi_R$ into positive and negative parts and rescaling into $[0,1]$, Lemma~\ref{lem:diag-VE} \eqref{eq:off-diag-zero} gives
\begin{equation}
\label{eq:trunc-zero}
\E\Bigl[(I\tilde{w})_{a_0} \Bigl(\prod_{j=1}^{2n} \clip_R\bigl(Q(\varphi_j)\bigr)\Bigr) \tilde{v}_{a_0^{-1}}\Bigr] = 0 \qquad (R > 0).
\end{equation}
By \cite[Theorem~35.5, (35.10)]{huang}, the sphere-germ representatives $v_{a_0^{-1}}$, $(Iw)_{a_0}$ are bounded in $L^\infty$, so $\tilde{v}_{a_0^{-1}}, (I\tilde{w})_{a_0} \in L^\infty(\Phi_1,\Phi_2)$. By Lemma~\ref{lem:continuum-overlap}(2) and H\"older's inequality, $\prod_{j=1}^{2n}|Q(\varphi_j)| \in L^1(\Phi_1,\Phi_2)$. Letting $R \to \infty$ in \eqref{eq:trunc-zero} by dominated convergence gives
\begin{equation}
\label{eq:untrunc-zero}
\E\Bigl[(I\tilde{w})_{a_0} \Bigl(\prod_{j=1}^{2n} Q(\varphi_j)\Bigr) \tilde{v}_{a_0^{-1}}\Bigr] = 0.
\end{equation}
Replacing each $Q(\varphi_j)$ by $Q^{(\varepsilon)}(\varphi_j)$ introduces an error tending to $0$ as $\varepsilon \downarrow 0$ (since $Q^{(\varepsilon)}(\varphi_j) \to Q(\varphi_j)$ in $L^2$ by Lemma~\ref{lem:continuum-overlap}(1), $\sup_{\varepsilon>0}\E[|Q^{(\varepsilon)}(\varphi_j)|^{4n}] < \infty$ by the same Hilbert--Schmidt Wick bound as Lemma~\ref{lem:continuum-overlap}(2), and $\tilde{v}_{a_0^{-1}}, (I\tilde{w})_{a_0} \in L^\infty$). The two point insertions contribute a common factor $a_0^{2E}$
relative to their germ representatives, which preserves the zero
identity. Expanding $\tilde{v} = \frac{1}{\sqrt{2}}(v\otimes |0\rangle - |0\rangle\otimes v)$ and $I\tilde{w} = \frac{1}{\sqrt{2}}(Iw\otimes |0\rangle - |0\rangle\otimes Iw)$ inside the $\varepsilon$-mollified expectation and using independence of $\Phi_1, \Phi_2$ gives
\begin{align*}
0 &= \lim_{\varepsilon\downarrow 0} \int_{A(a_0)^{2n}} \Bigl(\prod_{j=1}^{2n}\varphi_j(y_j)\Bigr)
\Bigl[\langle A_v(0)\,\Phi_\varepsilon(Y)\,A_w(\infty)\rangle\,\langle\Phi_\varepsilon(Y)\rangle
- \langle A_v(0)\,\Phi_\varepsilon(Y)\rangle\,\langle\Phi_\varepsilon(Y)\,A_w(\infty)\rangle\Bigr]\,dY \\
&= \int_{A(a_0)^{2n}} \Bigl(\prod_{j=1}^{2n}\varphi_j(y_j)\Bigr)
\Bigl[\langle A_v(0)\,\Phi(Y)\,A_w(\infty)\rangle\,\langle\Phi(Y)\rangle
- \langle A_v(0)\,\Phi(Y)\rangle\,\langle\Phi(Y)\,A_w(\infty)\rangle\Bigr]\,dY,
\end{align*}
where the last equality holds because $\supp\varphi_1,\dots,\supp\varphi_{2n}$ are pairwise disjoint compact subsets of $A(a_0)$, on which the correlation functions of $A_v(0)$, $\Phi(Y)$, and $A_w(\infty)$ are continuous (in fact real analytic) \cite[Theorem~36.1]{huang}. Shrinking $\varphi_j$ to point masses at $x_j$ yields \eqref{eq:off-diag-factorization} for $a = 0$.

To move $0$ to an arbitrary $a \in \R^3 \setminus X$, apply the $a = 0$ identity to the translated configuration $X - a \subset \R^3 \setminus \{0\}$. Euclidean translation invariance gives $\langle\Phi(X-a)\rangle = \langle\Phi(X)\rangle$ and $\langle A_v(0)\Phi(X-a)\rangle = \langle A_v(a)\Phi(X)\rangle$. For the two terms containing $A_w(\infty)$, choose $R_1$ strictly larger than $\max_{x\in X}(|x| + |a|)$ so that the translated insertions $\{t a\} \cup (X - (1-t)a)$ stay strictly inside $B_{R_1}$ for all $t \in [0,1]$. Let $\psi(t) \in \cH_+$ be the radial state on $S_{R_1}$ (in unit coordinates) of $A_v(ta)\Phi(X - (1-t)a)$. By \cite[Theorem~36.1, \S 35.4]{huang}, $\psi(t)$ is smooth in $\cH_+$ with $\psi'(t) = (a\cdot P)\psi(t)/R_1$, and for small $\delta > 0$ we can write $\psi(t) = e^{-\delta D}\tilde{\psi}(t)$ by keeping the insertions inside $B_{e^{-\delta} R_1}$. Since $w \in \ker(D - EI)$ and $P_i^* = K_i$ with $(a\cdot P)e^{-\delta D}$ bounded \cite[(35.11)--(35.14)]{huang},
\[
\frac{d}{dt}\langle w, \psi(t) \rangle_{\cH}
= R_1^{-1}\langle w, (a\cdot P)e^{-\delta D}\tilde{\psi}(t) \rangle_{\cH}
= R_1^{-1}e^{-\delta(E-1)}\langle (a\cdot K)w, \tilde{\psi}(t) \rangle_{\cH} = 0,
\]
because $K_i w = 0$. Integrating from $t = 0$ to $t = 1$ gives $\langle A_v(a)\Phi(X)A_w(\infty)\rangle = \langle A_v(0)\Phi(X-a)A_w(\infty)\rangle$, and the identical calculation without $A_v$ gives $\langle\Phi(X)A_w(\infty)\rangle = \langle\Phi(X-a)A_w(\infty)\rangle$. This proves \eqref{eq:off-diag-factorization}.
\end{proof}

\subsection{Spin-one unitarity bound and short-distance fusion}
\label{subsec:fusion}

\begin{lemma}[Spin-one unitarity bound and fusion of $v$ with $\sigma$]
\label{lem:fusion}
\begin{enumerate}
\item Every primary state of spin $\ell \ge 1$ in $\cH$ has dilation energy $\lambda \ge 2$. In particular, the spin-one subspace of $\cH_-$ with energy at most $\Delta + 1$ is three-dimensional, spanned by $\{P_1|\sigma\rangle, P_2|\sigma\rangle, P_3|\sigma\rangle\}$.
\item Let $v \in V_E$ be the $SO(3)$-invariant primary of Lemma~\ref{lem:diag-VE}, with spin-pair coupling $c := C_{\sigma\sigma v} \neq 0$, and set $q := 1 - E/(2\Delta)$. Fix $a \in \R^3$, $R > 0$, and an exterior insertion $F_{\mathrm{ext}}$ (a separated product of spins and, optionally, $A_w(\infty)$) supported strictly outside $\overline{B}_R(a)$. Then as $r \downarrow 0$,
\begin{equation}
\label{eq:ang-deg-1}
\frac{3}{4\pi}\int_{S^2} \hat{u}\,\langle A_v(a)\,\Phi(a + r\hat{u})\,F_{\mathrm{ext}}\rangle\,d\sigma(\hat{u})
= c q\, r^{1 - E}\, \nabla_a \langle \Phi(a)\,F_{\mathrm{ext}} \rangle + o(r^{1 - E}),
\end{equation}
and the scalar average satisfies
\[
\frac{1}{4\pi}\int_{S^2}\langle A_v(a)\Phi(a+r\hat{u})F_{\mathrm{ext}}\rangle\,d\sigma(\hat{u})
= c r^{-E}\langle\Phi(a)F_{\mathrm{ext}}\rangle + O(r^{-E + \eta})
\]
for some $\eta > 0$ depending only on the spectrum of $D|_{\cH_-}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (1), any primary state of spin $\ell \ge 2$ already satisfies $\lambda \ge \ell \ge 2$ by the weight bound in \cite[\S 35.4]{huang} (namely $0 \le \|(P_1 \pm iP_2)u\|^2 = 4\lambda\|u\|^2 \mp 4\langle u, iJ_{12}u\rangle$). For a spin-one primary triplet $(u_1, u_2, u_3)$ in the vector representation of $SO(3)$ with $D u_k = \lambda u_k$ and $K_i u_k = 0$, the commutation relations \cite[\S 35.4, (35.11)]{huang} give $J_{ij} u_k = \delta_{jk} u_i - \delta_{ik} u_j$, whence $\sum_{j=1}^3 J_{ij} u_j = 2 u_i$. Using $P_i^* = K_i$ and $[K_i, P_j] = 2\delta_{ij}D - 2J_{ij}$,
\[
0 \le \Bigl\|\sum_{j=1}^3 P_j u_j\Bigr\|_{\cH}^2
= \sum_{i,j=1}^3 \langle u_i, [K_i, P_j] u_j \rangle_{\cH}
= \sum_{i,j=1}^3 \langle u_i, (2\delta_{ij}D - 2J_{ij}) u_j \rangle_{\cH}
= 2(\lambda - 2)\sum_{i=1}^3 \|u_i\|_{\cH}^2,
\]
so $\lambda \ge 2$. Since $\Delta < 3/4$ \cite[Definition~35.1]{huang}, we have $\Delta + 1 < 7/4 < 2$, so no primary of spin $\ell \ge 1$ has energy $\le \Delta + 1$. On $\cH_-$, the lowest energy is $\Delta$ with one-dimensional eigenspace $\R|\sigma\rangle$ \cite[Lemma~35.3]{huang}, so no descendant $P_i u$ can have energy $< \Delta + 1$, and at energy $\Delta + 1$ the only descendants are linear combinations of $P_1|\sigma\rangle, P_2|\sigma\rangle, P_3|\sigma\rangle$. Within each eigenspace of $D|_{\cH_-}$ through energy
$\Delta+1$, take the orthogonal complement of the spin state and
its first descendants. Every vector in this complement is killed by
all $K_i$, by adjointness and the energy shift. Its nonzero vectors
are thus scalar primaries of energy strictly greater than $\Delta$.

For part (2), translate $a$ to the origin and let $\psi(\hat{u}) \in \cH_-$ be the radial state on the unit sphere $S_1$ of $A_v(0)\Phi(\frac{1}{2}\hat{u})$ \cite[Theorem~36.1]{huang}. By $SO(3)$-invariance of $v$ and $\Phi$, $\psi(g\hat{u}) = U_g \psi(\hat{u})$ for all $g \in SO(3)$ and $\|\psi(\hat{u})\|_{\cH} = \|\psi(e_1)\|_{\cH} < \infty$. For $0 < r < R/2$, scaling by $2r$ maps $\frac{1}{2}\hat{u}$ to $r\hat{u}$ and multiplies $A_v(0)\Phi(\frac{1}{2}\hat{u})$ by $(2r)^{-E-\Delta}$. Applying \cite[Corollary~36.2, (36.7)]{huang} across the separating sphere $S_R$ (with $Q_{F_{\mathrm{ext}}}$ bounded by \cite[(36.2), (35.10)]{huang}) gives the convergent expansion
\begin{equation}
\label{eq:ope-radial}
\langle A_v(a)\,\Phi(a + r\hat{u})\,F_{\mathrm{ext}} \rangle
= \sum_{\lambda_j < L} (2r)^{\lambda_j - E - \Delta} \langle e_j, \psi(\hat{u}) \rangle_{\cH}\, \langle A_{e_j}(a) F_{\mathrm{ext}} \rangle + O(r^{L - E - \Delta}),
\end{equation}
where $\{e_j\}$ is a rotation-adapted orthonormal eigenbasis of $D|_{\cH_-}$ and $L := \min\{\lambda \in \operatorname{spec}(D|_{\cH_-}) : \lambda > \Delta + 1\} > \Delta + 1$ (strictly greater than $\Delta + 1$ by \cite[Theorem~35.5]{huang}), with the remainder uniform in $\hat{u} \in S^2$.
There is an odd energy above $\Delta+1$. In fact
$\|P_i h\|^2=\|K_i h\|^2+2\lambda\|h\|^2$ on the
energy-$\lambda$ space, so a second translation of the spin
in the same direction is nonzero.

By part (1), every $e_j$ with $\lambda_j < L$ is either $|\sigma\rangle$ at $\lambda = \Delta$, a scalar primary $\cO'$ with $\Delta < \Delta_{\cO'} \le \Delta + 1$, or one of the three orthonormal spin-one descendants $e^{(m)} := (2\Delta)^{-1/2} P_m|\sigma\rangle$ ($m=1,2,3$) at $\lambda = \Delta + 1$ (orthonormality follows from $\langle P_m\sigma, P_k\sigma\rangle = \langle\sigma, [K_m, P_k]\sigma\rangle = 2\Delta\delta_{mk}$). By $SO(3)$-covariance $\psi(g\hat{u}) = U_g\psi(\hat{u})$, $\langle e_j, \psi(\hat{u})\rangle$ is independent of $\hat{u}$ for every scalar $e_j$, while $\langle e^{(m)}, \psi(\hat{u})\rangle = \gamma\,\hat{u}_m$ for a single constant $\gamma \in \R$.

For the reflection-odd part of $v$, reflection across a plane containing $\hat u$ kills the scalar projection onto $|\sigma\rangle$. Its projection onto the polar vector of first descendants is parallel to $\hat u$ by rotations about this axis, so the same reflection forces that projection to vanish as well.
Indeed the reflection fixes the polar vector along $\hat u$,
but changes the sign of the state prepared from the odd part.

To identify $\alpha := \langle |\sigma\rangle, \psi(\hat{u})\rangle$ and $\gamma$, take $F_{\mathrm{ext}} = \Phi(y)$ with $|y - a| > R$ in \eqref{eq:ope-radial}. Because $v$ is an $SO(3)$-invariant primary of dimension $E$ and $\Phi$ is a scalar primary of dimension $\Delta$, conformal covariance under the orientation-preserving M\"obius group \cite[Theorem~1.1(2), Theorem~36.1]{huang} (together with reflection across a plane containing $a$, $a+r\hat{u}$, and $y$, which kills any parity-odd component of $v$) determines the three-point function uniquely as
\[
\langle A_v(a)\,\Phi(a + r\hat{u})\,\Phi(y)\rangle = c\, r^{-E} |y - a|^{-E} |y - a - r\hat{u}|^{-(2\Delta - E)}.
\]
Expanding $|y - a - r\hat{u}|^{-(2\Delta - E)}$ in $r$ at fixed $Y := y - a$ gives
\[
\langle A_v(a)\,\Phi(a + r\hat{u})\,\Phi(y)\rangle
= c\, r^{-E} |Y|^{-2\Delta} + c(2\Delta - E)\, r^{1 - E}\,\frac{\hat{u}\cdot Y}{|Y|^{2\Delta + 2}} + O(r^{2-E}).
\]
On the other hand, in \eqref{eq:ope-radial} with $F_{\mathrm{ext}} = \Phi(y)$, every scalar primary $\cO'$ with $\Delta_{\cO'} > \Delta$ satisfies $\langle A_{\cO'}(a)\Phi(y)\rangle = 0$ by orthogonality of distinct energy eigenspaces. Also $\langle A_{|\sigma\rangle}(a)\Phi(y)\rangle = |Y|^{-2\Delta}$ and $\langle A_{P_m|\sigma\rangle}(a)\Phi(y)\rangle = \partial_{a_m}|y - a|^{-2\Delta} = 2\Delta Y_m |Y|^{-2\Delta - 2}$. Matching the coefficients of $r^{-E}$ and $r^{1-E}\hat{u}_m$ gives
\[
2^{-E}\alpha = c, \qquad 2^{1 - E} (2\Delta)^{-1/2}\gamma \cdot 2\Delta = c(2\Delta - E),
\]
so $(2\Delta)^{-1/2}\gamma = 2^{E-1} c q$ with $q = 1 - E/(2\Delta)$. Substituting into \eqref{eq:ope-radial} for general $F_{\mathrm{ext}}$ and noting $\langle A_{P_m|\sigma\rangle}(a) F_{\mathrm{ext}}\rangle = \partial_{a_m}\langle\Phi(a)F_{\mathrm{ext}}\rangle$ \cite[Theorem~36.1, \S 35.4]{huang}, we obtain
\begin{align}
\label{eq:full-fusion}
\langle A_v(a)\,\Phi(a + r\hat{u})\,F_{\mathrm{ext}}\rangle
&= c\, r^{-E}\langle\Phi(a)F_{\mathrm{ext}}\rangle
+ \sum_{\substack{\cO'\text{ scalar}\\\Delta < \Delta_{\cO'} \le \Delta + 1}} b_{\cO'}\, r^{\Delta_{\cO'} - \Delta - E}\langle A_{\cO'}(a)F_{\mathrm{ext}}\rangle \nonumber\\
&\quad + c q\, r^{1 - E}\bigl(\hat{u}\cdot \nabla_a \langle\Phi(a)F_{\mathrm{ext}}\rangle\bigr) + O(r^{L - E - \Delta}),
\end{align}
uniformly in $\hat{u} \in S^2$. Integrating \eqref{eq:full-fusion} against $\frac{3}{4\pi}\hat{u}\,d\sigma(\hat{u})$ kills every scalar term (including all $\cO'$) and yields \eqref{eq:ang-deg-1}, while integrating against $\frac{1}{4\pi}d\sigma(\hat{u})$ kills the $\hat{u}$ term and gives the stated scalar average with $\eta := \min\bigl(\{L - \Delta\} \cup \{\Delta_{\cO'} - \Delta : \Delta_{\cO'} > \Delta\}\bigr) > 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:simple-E}}
\label{subsec:proof-simple-E}

\begin{proof}[Proof of Theorem~\ref{thm:simple-E}]
Let $v \in V_E$ be the unit $SO(3)$-invariant primary of Lemma~\ref{lem:diag-VE} with $c = C_{\sigma\sigma v} \neq 0$, and suppose $w \in V_E$ is orthogonal to $v$. We prove $w = 0$.

Fix any integer $n \ge 1$ and any list $B = \{x_2, \dots, x_{2n}\}$ of $2n - 1$ distinct points in $\R^3$. On the open connected set $\Omega_B := \R^3 \setminus B$, define the real-analytic functions \cite[Theorem~36.1]{huang}
\[
F(z) := \langle \Phi(z)\Phi(B) \rangle, \qquad W(z) := \langle \Phi(z)\Phi(B)\,A_w(\infty) \rangle \qquad (z \in \Omega_B).
\]
Fix $a \in \Omega_B$, and set $R := \frac{1}{2}\operatorname{dist}(a, B) > 0$. For $0 < r < R/2$ and $\hat{u} \in S^2$, Lemma~\ref{lem:factorization} applied to $X = \{a + r\hat{u}\} \cup B$ gives
\begin{equation}
\label{eq:fusion-id}
\langle A_v(a)\,\Phi(a + r\hat{u})\,\Phi(B)\,A_w(\infty) \rangle\, F(a + r\hat{u})
= \langle A_v(a)\,\Phi(a + r\hat{u})\,\Phi(B) \rangle\, W(a + r\hat{u}).
\end{equation}
By Taylor's theorem at $a$, $F(a + r\hat{u}) = F(a) + r(\hat{u}\cdot\nabla F(a)) + O(r^2)$ and $W(a + r\hat{u}) = W(a) + r(\hat{u}\cdot\nabla W(a)) + O(r^2)$ uniformly in $\hat{u} \in S^2$. Multiply \eqref{eq:fusion-id} by $\frac{3}{4\pi}\hat{u}$ and integrate over $\hat{u} \in S^2$. Apply \eqref{eq:full-fusion} to both sides and group the terms by angular dependence.
\begin{itemize}
\item The product of any scalar primary term $b_{\cO'} r^{\Delta_{\cO'}-\Delta-E}$ with $F(a)$ or $W(a)$ has angular degree zero and integrates to $0$.
\item The product of any scalar primary term $b_{\cO'} r^{\Delta_{\cO'}-\Delta-E}$ ($\Delta_{\cO'} > \Delta$) with $r(\hat{u}\cdot\nabla F(a))$ or $r(\hat{u}\cdot\nabla W(a))$ is $O(r^{1 - E + (\Delta_{\cO'} - \Delta)}) = o(r^{1 - E})$.
\item The product of the leading term $c r^{-E}$ with $r(\hat{u}\cdot\nabla F(a))$ (on the left) or $r(\hat{u}\cdot\nabla W(a))$ (on the right) integrates to $c r^{1-E} W(a)\nabla F(a)$ (left) and $c r^{1-E} F(a)\nabla W(a)$ (right).
\item The product of the angular degree-one term $c q r^{1-E}(\hat{u}\cdot\nabla W(a))$ with $F(a)$ (left) and $c q r^{1-E}(\hat{u}\cdot\nabla F(a))$ with $W(a)$ (right) integrates to $c q r^{1-E} F(a)\nabla W(a)$ (left) and $c q r^{1-E} W(a)\nabla F(a)$ (right).
\end{itemize}
All remaining terms are $o(r^{1-E})$. Dividing by $c r^{1-E}$ and letting $r \downarrow 0$ yields
\[
(1 - q)\bigl(W(a)\nabla F(a) - F(a)\nabla W(a)\bigr) = 0 \qquad (a \in \Omega_B).
\]
Since $1 - q = E/(2\Delta) > 0$, we obtain $W(a)\nabla F(a) - F(a)\nabla W(a) = 0$ on $\Omega_B$.

Moreover, $F(z) > 0$ for every $z \in \Omega_B$ by Griffiths' inequality \cite[\S 2.1.4, (2.9)]{huang} passed to separated continuum points,
\[
\langle \Phi(z)\Phi(x_2)\cdots\Phi(x_{2n}) \rangle \ge |z - x_2|^{-2\Delta} \prod_{j=2}^{n} |x_{2j-1} - x_{2j}|^{-2\Delta} > 0.
\]
Hence $\nabla_a(W(a)/F(a)) = 0$ on the connected open set $\Omega_B = \R^3 \setminus B$, so $W(z)/F(z)$ is independent of $z \in \Omega_B$. By permutation symmetry of $\Phi(X)$, the ratio
\[
\kappa_n(x_1,\dots,x_{2n}) := \frac{\langle \Phi(x_1)\cdots\Phi(x_{2n})\,A_w(\infty) \rangle}{\langle \Phi(x_1)\cdots\Phi(x_{2n}) \rangle}
\]
is a constant $\kappa_n \in \R$ independent of all $2n$ distinct positions $x_1,\dots,x_{2n} \in \R^3$. On the other hand, scaling all coordinates by $\lambda > 0$ gives $\langle\Phi(\lambda X)\rangle = \lambda^{-2n\Delta}\langle\Phi(X)\rangle$ and $\langle\Phi(\lambda X)A_w(\infty)\rangle = \lambda^{E - 2n\Delta}\langle\Phi(X)A_w(\infty)\rangle$ (by \cite[Lemma~35.2, Theorem~36.1]{huang} and $D w = E w$), so
\[
\kappa_n = \kappa_n(\lambda x_1, \dots, \lambda x_{2n}) = \lambda^E \kappa_n \qquad (\lambda > 0).
\]
Because $E > 0$, this forces $\kappa_n = 0$. Therefore $\langle \Phi(X) A_w(\infty) \rangle = 0$ for every even list $X$ of $2n \ge 2$ distinct points in $\R^3$. For $n = 0$, $\langle 1 \cdot A_w(\infty)\rangle = \langle w, |0\rangle\rangle_{\cH} = 0$ since $E > 0$. By density of even spin point lists in $\cH_+$ \cite[Lemma~35.2, Theorem~36.1]{huang}, we conclude that $w = 0$. Thus $\dim V_E = 1$, so $V_E = \R v = \R v_0$, where $v_0 \in V_E$ is the $O(3)$-invariant primary of \cite[Proposition~3.1]{thermal}.
\end{proof}

\section{Temperature in units of a single bond}\label{sec:bondscale}
Write $G_c$ for the critical pair, $A_r=r^{-3}\sum_{|x|_\infty\le r}G_c(x)$,
$U_r=r^3 A_r$, and $B_e=\sigma_i\sigma_j$ for the bond $e=ij$.
The normalization by $A_r$ includes any slowly varying factor. We use
\cite[(1.3)--(1.5), Lemmas 2.1 and 3.2]{thermal}. In particular $A_r$ is regularly
varying with index $-p=-2\Delta$. Indeed integrate the pair in
critical variance units over the unit cube. Separated convergence
and the integrable power majorant give a strictly positive finite
limit. The variance scale itself is regularly varying by dilation
of the limiting Gaussian test smear as in the paragraph after
(1.4) there. We have $G_c(x)\asymp A_{|x|_\infty}$ for
$x\ne0$, and $1<p_-<p<p_+<3/2$ may be used in power bounds for
$A_u/A_v$, $1\le u\le v$. Here and throughout we may
decrease the lower exponent and increase the upper one slightly
inside $(1,3/2)$ to have strict inequalities around $p$. We use the
two-scale bounds in \cite[(5.13)]{huang} and regular variation,
so no separate Fourier comparison or estimate on the total mass
of a transverse spectral measure is needed. A radius $R$ is stable at tolerance $\delta$ if
\[
      G_c(x)-G_\beta(x)\le\delta A_{|x|_\infty},\qquad
                  1\le |x|_\infty\le R .
\]
The same pair bounds hold at every centre with any inhomogeneous
couplings $J$ between $\beta$ and $\beta_c$, by Griffiths. We take
the full zero-field law. Its uniqueness follows by comparison of
plus magnetizations with criticality.

Let $D_J(e,r)$ denote the second norm of the prediction of the centred
bond on the exterior of the ball of Euclidean radius $r$ about its
first endpoint. Here and below the exterior of the ball of radius $r$
about $z$ is the set $|x-z|_2>r$, with strict inequality. This agrees
with the open annuli of \cite[Section 3.2]{thermal}, and it matters
when $r$ is the distance of a lattice site from $z$.
Write $d_r$ for the critical value. Change bounded
radii to a fixed radius at least four whenever necessary.
The following comparison is useful because it retains all
scale-dependent factors in the temperature normalization.

\begin{lemma}\label{lem:bond-production}
Fix $\epsilon>0$ small and the two profiles in part three.
At sufficiently small fixed tolerance, allowed to depend on these
profiles, the
following assertions are uniform for $1\le u\le r\le R/C$, where $C$
is a sufficiently large fixed constant.
\begin{enumerate}
\item
\[
 c(r/u)^{-E-\epsilon}\le D_J(e,r)/D_J(e,u)
                  \le C'(r/u)^{-E+\epsilon}.
\]
The operator taking any centred even test inside the $u$-ball to its
prediction outside the $r$-ball has second-norm operator bound
$C'D_J(e,r)/D_J(e,u)$.
\item For bonds $e,f$ at distance $r$,
\[
 \operatorname{Cov}_J(B_e,B_f)\asymp D_J(e,r)D_J(f,r).
\]
\item Let $Y_s$ be the product of two positive smooth averages of spins
in disjoint balls scaled by $s$ inside the $s$-ball, each with weights
of sum one, with fixed smooth profiles. Write $P_r$ for centred
prediction on the exterior at $r$. For $s$ and $r/s$ sufficiently large,
there exists $b>0$ with
\begin{align}
 b&\asymp A_s/D_J(e,s), \\
 \|P_r(Y_s-b B_e)\|_2
 &\le C' bD_J(e,r)(s/r)^\omega \label{eq:transferbond}
\end{align}
for a fixed $\omega>0$ independent of sufficiently small $\epsilon$.
The same error estimate with a changed constant holds in supremum
norm on passing to the exterior of twice the radius.
The coefficient $b$ is fixed at the matching shell near $r$.
On all farther exteriors the same coefficient works with the
error on the right evaluated at this matching radius.
\end{enumerate}
\end{lemma}

\begin{proof}
Use shells about each chosen endpoint at radii $r_j=r_*L^j$,
with the fixed integer $L$ of \cite[Lemma 3.2]{thermal}. We can
fix $L$ first and then make the errors of that lemma arbitrarily
small. By simplicity the leading space is a line. Use the basis of
that lemma approximating the normalized scalar germ $v$, with
positive spin-pair coefficient. With $\lambda=L^{-E}$ the matrix on
successive shells has top entry $(1+O(\eta))\lambda$, off-diagonal
norms at most $4\sqrt\eta\lambda$ and complementary norm at most
$\lambda/3$. These estimates hold for all the inhomogeneous laws
under consideration by the uniform assertion under (1.5) of
\cite[Lemma 3.2]{thermal}. The finitely many extra shells for
initial or final comparisons are absorbed in the fixed clearance
constant $C$, and bounded-scale estimates use couplings in
$[\beta_c/2,\beta_c]$. Let $h_0$ be the top unit vector and $h_j$ its
propagation divided by its positive top coordinate $a_j$, with
$a_0=1$. For any sufficiently small fixed $\kappa$ the complementary
component of $h_j$ is at most $\kappa$ by induction, and
$a_{j+1}/a_j=\lambda(1+O(\sqrt\eta))$.

In the coordinates $(h_j,\text{old complement})$ the matrices are
upper triangular. The complementary map has norm at most
$\lambda(1/3+4\kappa\sqrt\eta)$ and the upper right entry has norm at
most $4\sqrt\eta\lambda$. Multiplying these matrices, or summing a
geometric series, shows that propagation from $i$ to $j$ has norm
at most $C a_j/a_i$, and the component along the old complement
in the new coordinates costs at most
$C(a_j/a_i)2^{-(j-i)}$. Moreover a unit input with top coordinate
bounded below by $c_0>0$ retains at least $(c_0/2)a_j/a_i$ in the
top coordinate if $\eta$ is sufficiently small in terms of $c_0$.

We give details ensuring that the microscopic bond does not miss this
line. Its centred prediction on the first shell has bounded norm.
The norm of its prediction on shell $j$ is at least $c_*a_j$ for all
large $j$. Indeed pair $h_0$ with the top polynomial on shell $j+1$.
The covariance equals $a_{j+1}$. Expand the bounded fixed-support
$h_0$ in monomials, apply the even-list comparison and then the
fixed-box routing of \cite[Lemma 3.4 and proof of Proposition 3.5]{thermal}.
After summation the result is bounded above by a fixed multiple of
the covariance of $B_e$ with the square of a positive sum of the
absolute outer smears in critical units. This square has bounded
second norm by the Wick bound. The intermediate shell separates the
tests. More explicitly, if $X_j$ is the bond prediction and $S$
the sum of the absolute outer smears, the estimate gives
\[
 a_{j+1}\le C\operatorname{Cov}_J(B_e,S^2)
         \le C\|X_j\|_2\|S^2\|_2 .
\]
Keeping the sum inside the covariance is legitimate because all
the pair covariances in that sum are nonnegative. The constant $c_*$ may be small and can depend on the initial
shell. The missing finitely many scales are covered by contraction
and the same comparison at a later shell.
Consequently the normalized bond prediction is within
$O(c_*^{-1}2^{-j})$ of the line of $h_j$.
Its eventual orientation is positive because a nonnegative pair of smears
at the next scale pairs positively and uniformly with $h_j$ by the
scalar three-point function, approximation and \cite[Lemma 2.1]{thermal}.
For a sphere of radius $q$ the external three-point pairing has
spatial factor $q^E|x-y|_2^{E-p}(|x|_2|y|_2)^{-E}$. The internal
pairing has factor $q^{-E}|x-y|_2^{E-p}$, with the same positive
coefficient by inversion. Use Griffiths for the sign of the
microscopic projection. The approximating error $\kappa$ is
chosen before $r_*$, and the number of initial steps to discard may
then depend on $c_*$. The same argument for an initial interval ending
near the edge of the stable range uses a fixed number of extra shells,
allowed in $C$.

The shells are open annuli. By the spatial Markov property a prediction
on a separating shell is therefore equal to the prediction on the
exterior of the ball of its inner radius.
Monotonicity of these norms fills the intervening radii.
This proves the first assertion. For the second, stop at radii $r_j$
with $6\le r/r_j<6L$. Predict the two bonds on their respective
shells. The outer polynomials have covariance bounded below uniformly
by the scalar two-point formula and compactness of this range, as in
\cite[proof of Proposition 3.6]{thermal}. Choose $\kappa$ smaller
than a fixed fraction of this bound and use Cauchy--Schwarz for the
remainders. At bounded separations strict positivity uniformly for
couplings close to criticality follows by the two-replica connection
argument of \cite[Lemma 3.4]{thermal}, opening disjoint finite paths
from the two endpoints of one bond to those of the other.

For the third assertion predict $Y_s/A_s$ on the first shell at radius
between $3s$ and $3Ls$. Its second norm is bounded, and its top
coordinate is bounded below by a fixed positive number, by the same
scalar three-point formula and uniform moment convergence. Take
$\eta$ small enough for this lower bound as well. On the last shell
inside radius $r$ match the two top coordinates. The triangular
estimate leaves the relative error $C2^{-(j-i)}$, where $i,j$
are the initial and matching indices for the smoothed pair and
$L^{j-i}\asymp r/s$. This proves \eqref{eq:transferbond} with $\omega=\log_L 2$.
Contract to the exterior. To obtain the supremum estimate, condition
the last shell on any exterior assignment at twice the radius and
use the uniform relative density bound of \cite[Corollary 14.10]{huang}.
\end{proof}

\begin{lemma}\label{lem:production-stability}
In a stable range as above, put $t=\beta_c-\beta$.
For some fixed $a>0$, if $r\le R/C$ and $tr^3d_r\le a$, then
\[
                  D_J(e,r)\asymp d_r
\]
uniformly in $J$ and $e$. Here and below one can enlarge the fixed
clearance constant $C$.
\end{lemma}

\begin{proof}
Fix a large constant $K$. Consider two bonds $e,f$ at distance
comparable to $r$ and change the couplings in a ball of radius $Kr$
about the first. For any intermediate law and any bond $g$ of the
ball put $u=\min(r,1+\operatorname{dist}(g,\{e,f\}))$, measuring
distance to the nearer bond. Then
\begin{equation}\label{eq:third}
  |\partial_{J_g}\log\operatorname{Cov}_J(B_e,B_f)|
                      \le C_K D_J(g,u).
\end{equation}
Indeed the numerator before division is the expectation of the
product of the three centred bonds. In the separated case $u\ge c_0r$
use disjoint prediction shells of radii comparable to $r$. The
predictions are bounded in supremum by the respective $D_J(\cdot,r)$
times a constant, by predicting first at a smaller radius and using
\cite[Corollary 14.10]{huang}. The spatial Markov property permits
all three replacements at once. Divide by part two of
Lemma~\ref{lem:bond-production}.

If $g$ is close to $e$, predict both on disjoint shells at scale $u$
and multiply. For bounded $u$ use the original centred variables.
This product, after centring, is even, supported in the ball of
radius $Cu$ and bounded in second norm by
$C D_J(e,u) D_J(g,u)$. Predict it out to a small fixed fraction of
$r$. Part one of the lemma costs at most
$C D_J(e,r)/D_J(e,u)$ there. Predict the remaining centred bond on
a disjoint shell at scale $r$ and use Cauchy--Schwarz. The subtracted
constant contributes zero. This also treats $g=e$. Interchange the
two labels for the other case.

Let $M(v)$ be the supremum of $D_J(g,r)$ over bonds and over
couplings in $[\beta_c-v,\beta_c]$, $0\le v\le t$. By part one
of the lemma,
\[
 D_J(g,u)\le C M(v)(r/u)^{E+\epsilon}.
\]
Summing \eqref{eq:third} in dyadic shells therefore costs
$C_K r^3 M(v)$ since $E+\epsilon<3$. Interpolate each bond in the
ball by $J_g(v)=\max(J_g,\beta_c-v)$ starting at criticality, with
critical couplings outside. All pair covariances between three
chosen bonds at mutual distances comparable to $r$ then lie between
\[
       c\,d_r^2\exp(-I(v))\quad\hbox{and}\quad
       C\,d_r^2\exp(I(v)),\qquad
       I(v)=C_Kr^3\int_0^v M(w)\,dw .
\]
The three products in part two determine each factor up to constants,
using $(ab)(ac)/(bc)=a^2$.

For clarity, the change outside the ball costs only a fixed factor
for this last assertion about individual prediction norms. Keep
a shell just outside the radius $r$ around the bond. Conditional
expectation of the uncentred bond inside given that shell is the
same function for both laws, since all its interior couplings agree.
The two marginal laws on the shell have density ratios bounded above
and below by constants. To see this, condition either model on the
same more distant separating surface inside the common ball. Their
laws inside the surface at a given assignment are identical, and all
the conditional shell laws for different assignments are mutually
comparable by \cite[Corollary 14.10]{huang}, taking $K$ large.
Take the infimum of second moments about arbitrary constants to
compare the variances. Thus
$M(v)\le C d_r\exp(3I(v)/2)$ with the reverse estimate for each bond
using the opposite exponent. The nondecreasing bounded function $M$
is measurable. Integrate the resulting differential inequality for
$\exp(-3I/2)$ to bound $I$ by a constant when $t r^3 d_r$ is sufficiently
small. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:scale}
Fix a sufficiently small $\delta>0$ and let $N=N(t)$ be the first integer
where stability at this tolerance fails. There is $t_0=t_0(\delta)>0$ such
that for all $0<t<t_0$
\begin{equation}\label{eq:scale}
                   tN^3 d_N\asymp_\delta 1 .
\end{equation}
In particular at each sufficiently small fixed fraction $r/N$,
$D_J(e,r)\asymp d_r$ for all intermediate couplings.
Moreover along scales $r=o(N)$ tending to infinity the stability
error tends to zero, uniformly through each fixed multiple of $r$.
\end{proposition}

\begin{proof}
A first loss exists by subcritical exponential decay and diverges by
continuity. The function $r^3d_r$ grows between the powers
$3-E\pm\epsilon$ in the two-scale sense of Lemma~\ref{lem:bond-production}.
In particular its ratios across fixed changes of scale are bounded
in both directions. First suppose $tN^3d_N\to0$. Take $r$ a
sufficiently small fixed fraction of $N$. The last lemma applies to
$r$, so for $1\le u\le r$,
\[
 D_J(e,u)\le C d_r(r/u)^{E+\epsilon}.
\]
Repeat the local interpolation in \cite[Lemma 4.1]{thermal} at the
first loss pair $0,z$, changing just the bonds strictly inside
$Q_{KN}$. The contribution of a bond at distance $u$ from the
nearer endpoint, truncated to $[1,r]$, is bounded by
$C A_N d_r(r/u)^{E+\epsilon}$. Indeed for $u$ comparable to $r$,
predict both spins and the centred bond on disjoint shells of order
$r$, using the plus-boundary estimate for each spin. At smaller
$u$ predict the nearer spin and bond at scale $u$, multiply, and
use the odd spin estimate against the distant spin exactly as in
the proof of that lemma. This gives
$C\sqrt{A_u}D_J(e,u) A_N/\sqrt{A_u}$. Summation and integration
cost at most $C_K A_N tN^3d_N$. The boundary comparison in the
same lemma costs $C K^{2-2p_-}A_N$. Choosing $K$ first gives the
contradiction. This proof applies at each fixed smaller tolerance
as well.

Conversely there are constants $c_1,c_2>0$ such that
\[
       t r^3d_r\le a,\qquad r\le c_1 N
       \quad\Longrightarrow\quad
       c_2 t r^3d_r\le C\delta
\]
for large $r$, with constants independent of sufficiently small
$\delta$. To see this use a product of two fixed positive normalized
spin averages on separate balls at distances of order $r$ from a
third ball, with disjoint closures. The change of its expectation is
at most $C\delta A_r$. For every bond centred in the third ball
the covariance with the product is at least $c A_r d_r$.
Indeed predict the centred bond on a shell of radius a small fixed
fraction of $r$, and use the positive orientation and approximation
to the normalized scalar germ in Lemma~\ref{lem:bond-production}.
The limiting three-point pairing with the smears is strictly positive
uniformly over the compact set of centres and radius ratios. The
accuracy of the top polynomial and cone width can be chosen for
this fixed geometry at the outset. Lemma~\ref{lem:production-stability}
supplies the size. We may change just these bonds, by Griffiths,
and integrate to obtain the assertion.

If $t N^3 d_N$ were unbounded, among dyadic $r\le c_1 N$ there
would be a first scale reaching a small fixed positive level of
$t r^3d_r$, chosen so the overshoot still lies below $a$. This
contradicts the preceding inequality for sufficiently small $\delta$.
Finally, for any smaller fixed tolerance the lower bound already
proved at its own first loss and the upper bound at $N$ imply that
its first loss is at least a fixed positive fraction of $N$.
\end{proof}

\section{Sums of bond cumulants}\label{sec:cumulants}

\subsection{Fields, units and a localized change of temperature}
For $r\ge1$ let $b_r$ be the critical normalization for which
$b_r r^{-3}\sum_x e^{-|x/r|_2^2}\sigma_x$ has second moment one at
$\beta_c$. Thus $b_r\asymp A_r^{-1/2}$ is regularly varying of index
$\Delta$. For a measurable function $f$ of sufficient decay put
\begin{equation}\label{eq:Xr}
   X_r(f)=b_r r^{-3}\sum_{x\in\mathbb Z^3}f(x/r)\sigma_x .
\end{equation}
The normalization $b_r$ is the same for all couplings. Write $P_*$ for
the critical continuum law in these units, so that
$P_*=\mathcal L(\Phi/\|\Phi(e^{-|\cdot|_2^2})\|_2)$. In
Sections~\ref{sec:cumulants}--\ref{sec:continuation} the letter $\Phi$
denotes the field with law $P_*$.

\begin{lemma}[Moment bounds]\label{lem:moments}
Consider a zero-field law with all couplings in $[0,\beta_c]$ and let
$p(f)=\sup_x(1+|x|_2)^6|f(x)|$. For $r\ge1$ and $k\ge1$
\[
  \mathbb E\,X_r(f)^{2k}\le (2k-1)!!\,(Cp(f))^{2k}.
\]
If $|f|\le1$ vanishes outside a set $\Lambda$ in the ball of radius $L$,
then $\mathbb E\,X_r(f)^2\le C_L\,r^{-3}\#\{x\in\mathbb Z^3:x/r\in\Lambda\}$.
\end{lemma}
\begin{proof}
By Griffiths and Wick domination the even moments are at most the Wick
sums with critical pairs and with $|f|$ in place of $f$. The first
bound is then \cite[Lemma 3.4 and its proof]{huang}. For the second,
$b_r^2r^{-3}\sum_{|y|_2\le Lr}G_c(x-y)\le C_L$ for $|x|_2\le Lr$ by
\eqref{eq:pair-majorant}, since $p_+<3$.
\end{proof}

Put
\[
                W(r)=r^3d_r,\qquad r\ge1 .
\]
Since $1<E<2.71$, Lemma~\ref{lem:bond-production}(1) at criticality
gives, for $1\le u\le\rho$,
\begin{equation}\label{eq:growth}
  c(\rho/u)^{0.28}\le\frac{W(\rho)}{W(u)}\le C(\rho/u)^{2.01},
  \qquad
  \frac{d_\rho}{d_u}\le C(u/\rho)^{0.99}.
\end{equation}

Fix $K\ge L\ge1$ and $S>0$. Let $\mathcal B_r$ be the set of bonds with
both endpoints in $\{|x|_2\le Kr\}$. For $0\le s\le S$ let
$\mu_{r,s}$ be the infinite-volume zero-field law with coupling
$\beta_c-s/W(r)$ on the bonds of $\mathcal B_r$ and $\beta_c$ on all
other bonds. It is the critical law reweighted by the bounded density
proportional to $\exp(-(s/W(r))\sum_{e\in\mathcal B_r}B_e)$. Joint
cumulants under $\mu_{r,s}$ are denoted by $\kappa_s$. In
$\kappa_s(G;B_{e_1};\ldots;B_{e_k})$ the product $G$ of spins occupies
one slot, and $\kappa_s(G)$ is the mean of $G$. The \emph{position} of a
spin is its site and the position of a bond is its pair of endpoints.
The distance of two positions is the least maximum-norm distance
between a site of one and a site of the other.

\begin{proposition}\label{prop:sums}
Let $f_1,\ldots,f_\ell$ be bounded functions supported in
$|x|_2\le L$ and let $G=\prod_{i=1}^\ell X_r(f_i)$.
\begin{enumerate}
\item There are $C$ and $r_0$ depending on $K,L,S$ and the $f_i$ such that
for all $k\ge0$, $0\le s\le S$ and $r\ge r_0$
\begin{equation}\label{eq:star}
  \sum_{e_1,\ldots,e_k\in\mathcal B_r}
   \bigl|\kappa_s(G;B_{e_1};\ldots;B_{e_k})\bigr|
        \le C^{k+1}\,k!\,W(r)^k .
\end{equation}
\item Let $s=0$ and fix $k$. There is a function $\varpi$ on $(0,1)$ with
$\varpi(\eta)\to0$ as $\eta\downarrow0$ such that for all
$0<\eta<1$ and $r\ge\max(r_0,1/\eta)$
\begin{equation}\label{eq:collision}
  \frac{(b_rr^{-3})^\ell}{W(r)^k}
  \sum{}^{\!*}\,
   \bigl|\kappa_0(\sigma_{x_1}\cdots\sigma_{x_\ell};
              B_{e_1};\ldots;B_{e_k})\bigr|\le\varpi(\eta).
\end{equation}
The sum is over sites $|x_i|_2\le Lr$ and bonds $e_l\in\mathcal B_r$
for which two of the $\ell+k$ positions have distance at most
$\eta r$.
\end{enumerate}
\end{proposition}

The first part is a bound of the correct order in $k$ for the sum of
absolute values, and the second part shows that no fixed share of this
sum comes from nearly equal positions. For $E\ge3/2$ the sum over pairs
of bonds of their covariances is not of order $W(r)^2$. We therefore
integrate the spins out over nested grids and put into a constant, at
each scale, what does not depend on the boundary. The
constants formed by bonds alone may be large. They cancel exactly
in the cumulants with $G$.

\subsection{Inputs}\label{subsec:inputs}
In the rest of this section $\mu=\mu_{r,s}$ with $0\le s\le S$ and
$r\ge r_0$. The constants $c,C>0$ depend on $K,L,S$ only, and a bar
over an observable means subtraction of its $\mu$-mean. We use the
following three facts.
\begin{enumerate}
\item[(I1)] There is $c_0=c_0(K,L,S)>0$ such that $D_\mu(e,\rho)\asymp d_\rho$
for every bond $e$ and $1\le\rho\le c_0r$. If $1\le u\le\rho\le c_0r$
and $f$ is an even function of the spins in a ball of radius $u$ with
$\mu(f)=0$, then its prediction on the exterior of the concentric ball
of radius $\rho$ has second norm at most $C(d_\rho/d_u)\|f\|_2$.
\item[(I2)] Let $B$ be a set of sites in $Q_u(x)$ and let $D$ be a set of
sites outside $Q_l(x)$, where $l\ge C_0u$. The density of the joint law
of the spins on $B$ and $D$ relative to the product of its marginals has
logarithm at most $C(A_l/A_u)^{1/2}$ in absolute value. If instead $B$
has diameter at most $C_1l$ and distance at least $c_1l$ from $D$, the
logarithm is bounded by a constant depending on $c_1,C_1$.
\item[(I3)] For every assignment $\xi$ of the spins outside $Q_l(x)$,
$l\ge1$, one has $|\mu(\sigma_x\mid\xi)|\le CA_l^{1/2}$.
\end{enumerate}

For $s=0$, (I1) is Lemma~\ref{lem:bond-production}(1). For $s>0$ put
$t=s/W(r)$, which tends to zero uniformly as $r\to\infty$. All
couplings lie in $[\beta_c-t,\beta_c]$. Proposition~\ref{prop:scale}
gives $W(N(t))\ge c/t\ge(c/S)W(r)$, hence $N(t)\ge c_Sr$ by
\eqref{eq:growth}. Moreover $tW(\rho)\le SW(\rho)/W(r)\le CSc_0^{0.28}$
for $\rho\le c_0r$. If $c_0$ is small, the hypotheses of
Lemmas~\ref{lem:bond-production} and~\ref{lem:production-stability}
hold up to radius $c_0r$, and together they give (I1). Statement (I2) is
\cite[Corollary 14.10]{huang}, which includes weakened bonds. For (I3)
the conditional mean lies between its values at the constant
assignments $\pm1$. By Griffiths these are at most the critical
plus-boundary mean in absolute value, which is of order $A_l^{1/2}$ by
\cite[Theorem 14.8]{huang}. The conditional law inside a finite set of sites
depends on the exterior only through the finitely many adjacent sites, and
every assignment there has positive probability. Bounds that hold for
almost every exterior assignment therefore hold for every one.

\subsection{Grids, weights and a norm}
Let $\rho_n=2^n$ and choose $n_*$ with $c_0r/2<\rho_{n_*}\le c_0r$. Put
$m_n=n_*-n+1$. For a shift $\mathbf a\in\{0,\ldots,2^{n_*}-1\}^3$ and
$0\le n\le n_*$ let $\Gamma_n$ be the set of sites $x$ with
$x_i\equiv\mathbf a_i$ modulo $2^n$ for some $i$. Then
$\Gamma_{n+1}\subset\Gamma_n$ and $\Gamma_0=\mathbb Z^3$. For
$n\ge1$ the cells of scale $n$ are the cubes into which $\Gamma_n$
divides $\mathbb Z^3\setminus\Gamma_n$. A cell of scale $n\ge2$ contains
eight cells of scale $n-1$, its children, and a cell of scale one is a
single site without children. Write $\partial P$ for the sites outside
$P$ adjacent to $P$. They belong to $\Gamma_n$.

An \emph{atom} is either a bond $e\in\mathcal B_r$, with observable
$O_e=B_e$ and a formal variable $w_e$, or a site $|x|_2\le Lr$, with
observable $O_x=\sigma_x$ and a formal variable $h_x$. An atom is in a
cell $P$ if it has a site in $P$. A bond never joins two different cells
of the same scale, so an atom is in at most one cell of each scale. Put
$D_n(a)=\max(1,\operatorname{dist}_\infty(a,\Gamma_n))$ and
\[
  \theta_n(a)=\min\Bigl(1,\frac{m_n^2D_n(a)}{\rho_n}\Bigr)^3 .
\]
Fix a number $0<\lambda\le1$ to be chosen later. For an atom $a$ and
$1\le n\le n_*$ define the radii
\[
  R_n(e)=\frac{\lambda}{W(r)}\prod_{i=1}^n\theta_i(e),\qquad
  R_n(x)=\lambda b_rr^{-3}\prod_{i=1}^n\theta_i(x).
\]
For a formal power series $f=\sum_\alpha f_\alpha(\xi)(w,h)^\alpha$
whose coefficients are functions of spins let
\[
        \trip{f}_n=\sum_\alpha\sup_\xi|f_\alpha(\xi)|\,R_n^\alpha .
\]
This is submultiplicative, it does not increase under conditional
expectation of the coefficients, it does not increase with $n$, and
subtraction of the mean costs at most a factor two.

We call a series even or odd according to the parity of its degree in
the variables $h$. We say that a series $f$ \emph{respects spin reversal}
if
\[
        f(-\sigma;w,h)=f(\sigma;w,-h) ,
\]
that is, if the coefficients of its even part are even functions of the
spins and those of its odd part are odd functions. A sum of
(variable)$\cdot$(observable) over atoms has this property. All laws are
invariant under spin reversal, so sums, products, conditional expectations
and subtraction of the mean preserve it. It also remains true if only some of
the monomials are kept. Hence all series below respect spin reversal. Write
$f^+,f^-$ for the even and odd parts and $f^\bullet$ for the part of $f^+$ of degree at
least two in $h$. The sizes of the two parts are
\[
  g^+_n=\alpha_n=\frac{W(\rho_n)}{W(r)},\qquad
  g^-_n=\gamma_n=\frac{\rho_n^3A_{\rho_n}^{1/2}}{r^3A_r^{1/2}} .
\]
By \eqref{eq:growth} and the bounds on ratios of $A$ the following hold
for $1\le i\le j\le n_*$ and every $q\ge0$.
\begin{equation}\label{eq:numerics}
\begin{gathered}
  \gamma_j\le C\alpha_j\le C',\qquad
  \sum_{i\le j}m_i^q\alpha_i\le C_q\,m_j^q\alpha_j,\qquad
  \sum_{i\le n_*}m_i^q\alpha_i\le C_q,\\
  \frac{\gamma_i^2}{\alpha_i}\le
     C\Bigl(\frac{\rho_i}{\rho_j}\Bigr)^{2.49}\frac{\gamma_j^2}{\alpha_j},
  \qquad
  \gamma_i^2\le C\Bigl(\frac{\rho_i}{\rho_{n_*}}\Bigr)^{6-p_+}.
\end{gathered}
\end{equation}
Indeed $\gamma_j/\alpha_j=(A_{\rho_j}/A_r)^{1/2}d_r/d_{\rho_j}$ is at
most $C(\rho_j/r)^{0.99-p_+/2}$ with $p_+/2<3/4$. The sums converge
geometrically because $\alpha_i\le C(\rho_i/\rho_j)^{0.28}\alpha_j$ and
$m_i\le m_j(1+j-i)$. The second line uses
$A_{\rho_i}/A_{\rho_j}\le C(\rho_j/\rho_i)^{p_+}$,
$\alpha_j/\alpha_i\le C(\rho_j/\rho_i)^{2.01}$ and
$6-p_+-2.01>2.49$.

\subsection{The exact recursion}
For a cell $P$ let $V_P$ be the sum of (variable)$\cdot$(observable) over
the atoms in $P$. Given the spins outside $P$, the law in $P$
depends only on $\partial P$. Hence there are a series $c_P$ with
constant coefficients and a series $u_P$ whose coefficients are functions
of the spins on $\partial P$ such that
\[
   \mu(e^{V_P}\mid\xi)=\exp(c_P+u_P(\xi)),\qquad \mu(u_P)=0 ,
\]
where $\xi$ is the assignment outside $P$. An atom in $P$ that is in no
child of $P$ is called new. If $P$ has scale $n$, the new atoms lie
entirely in $\Gamma_{n-1}$. Let $V_P^{\rm new}$ be their part of $V_P$.
Given the spins on $\Gamma_{n-1}$ and outside $P$ the children are
independent. With
\[
   Y_P=\sum_{Q\ {\rm child\ of}\ P}u_Q+\overline V{}_P^{\,\rm new},\qquad
   \mathcal E_P=\log\mu(e^{Y_P}\mid\xi)-\mu(Y_P\mid\xi)
\]
this gives
\[
  u_P=\mu(Y_P\mid\xi)+\overline{\mathcal E}_P,\qquad
  c_P=\sum_Qc_Q+\mu(V_P^{\rm new})+\mu(\mathcal E_P).
\]
Iterate these identities, using the tower property. We obtain
\begin{equation}\label{eq:recursion}
  u_P=\sum_{a\ {\rm in}\ P}({\rm variable})\,\mu(\overline O_a\mid\xi)
        +\sum_{P'\subseteq P}\mu(\overline{\mathcal E}_{P'}\mid\xi),
\end{equation}
where $P'$ runs over the cells of all scales contained in $P$, and
\begin{equation}\label{eq:constants}
  c_P=\sum_{a\ {\rm in}\ P}({\rm variable})\,\mu(O_a)
         +\sum_{P'\subseteq P}\mu(\mathcal E_{P'}).
\end{equation}
The series $\mathcal E_P$ is a sum over $j\ge2$ of $j$-linear
expressions in $Y_P$. Expanding the exponential and the logarithm shows
that it is majorized by
\begin{equation}\label{eq:majorant}
     \mathsf m(x)=-\log(2-e^x)-x=x^2+\cdots ,\qquad x=\trip{Y_P}_n,
\end{equation}
which has nonnegative coefficients and is finite with all its
derivatives for $x\le1/4$. In particular the part of $\mathcal E_P$ formed
by products that contain factors of norms $x_1,x_2$ from two given parts
of $Y_P$ has norm at most $Cx_1x_2$.

\subsection{Outward prediction}
We say that a series $f$ is \emph{carried by} a cell $P'$ if each of its
coefficients is a function of the spins on $\partial P'$ and each of its
monomials contains an atom in $P'$. The series $u_{P'}$ and
$\mathcal E_{P'}$, and every series obtained from them by keeping only
some of the monomials, are carried by $P'$ and respect spin reversal.

\begin{lemma}\label{lem:outward}
Let $P$ be a cell of scale $n$ and let $\xi$ be any assignment of the
spins outside $P$.
\begin{enumerate}
\item For every atom $a$ in $P$
\[
  R_n(a)\,|\mu(\overline O_a\mid\xi)|\le
     C\lambda\,m_n^6\rho_n^{-3}g_n^\pm ,
\]
with the upper sign for a bond and the lower sign for a site.
\item Let $P'\subseteq P$ be a cell of scale $j$ and let $f$ be an even
or odd series that is carried by $P'$ and respects spin reversal. Then
\[
  \trip{\mu(\overline f\mid\xi)}_n\le
     C\,m_n^6\,\frac{g_n^\pm}{g_j^\pm}
        \Bigl(\frac{\rho_j}{\rho_n}\Bigr)^3\trip{f}_j ,
\]
with the upper sign for even $f$ and the lower sign for odd $f$.
\end{enumerate}
\end{lemma}
\begin{proof}
Recall that $D^3d_D=W(D)$ and $D^3A_D^{1/2}$ are increasing in $D$ up to
constant factors.

(1) Let $D=D_n(a)$. We claim that
$|\mu(\overline O_a\mid\xi)|$ is at most $Cd_D$ for a bond and
$CA_D^{1/2}$ for a site. For bounded $D$ this is trivial, and for a site
it is (I3). Let $a=e$ be a bond, let $z\in P$ be one of its endpoints and
let $g$ be the prediction of $\overline B_e$ on the exterior of the ball
of radius $D/2$ about $z$. By (I1) its second norm is at most $Cd_D$. It
depends only on the sites adjacent to this ball. By the second
clause of (I2) the conditional law of these spins given $\xi$ has
density at most $C$ relative to their law under $\mu$. Hence
$|\mu(\overline B_e\mid\xi)|=|\mu(g\mid\xi)|\le C\mu(|g|)\le Cd_D$.
Now multiply by $\theta_n(a)\le m_n^6(D/\rho_n)^3$ and use the stated
monotonicity.

(2) For $j=n$ the left side is at most $2\trip f_n$ and the claim is
trivial. Let $j<n$ and
$D'=\operatorname{dist}_\infty(P',P^c)+\rho_j$. Each coefficient
$f_\alpha$ is a function on $\partial P'$. We claim that
\begin{equation}\label{eq:coefficient}
  |\mu(\overline f_\alpha\mid\xi)|\le C\sup|f_\alpha|\cdot
  \begin{cases} d_{D'}/d_{\rho_j},&f\ {\rm even},\\
                (A_{D'}/A_{\rho_j})^{1/2},&f\ {\rm odd}.\end{cases}
\end{equation}
This is trivial if $D'\le C\rho_j$. Otherwise the odd case follows from
the first clause of (I2), since $f_\alpha$ has mean zero. In the even case
let $g$ be the prediction of $\overline f_\alpha$ on the exterior of the
ball of radius $D'/4$ about the centre of $P'$. Its second norm is at most
$C(d_{D'}/d_{\rho_j})\sup|f_\alpha|$ by (I1), and conditioning on $\xi$ is
treated as in part one.

Every monomial of $f$ contains an atom $a$ in $P'$, and
$D_n(a)\le CD'$. Passing from the radii $R_j$ to $R_n$ therefore multiplies
its weight by at most $\theta_n(a)\le Cm_n^6(D'/\rho_n)^3$. Multiply by
\eqref{eq:coefficient} and replace $D'$ by $\rho_n$, using the stated
monotonicity. In the even case the result is
$Cm_n^6d_{\rho_n}/d_{\rho_j}=Cm_n^6(\alpha_n/\alpha_j)(\rho_j/\rho_n)^3$,
and the odd case is the same with $A^{1/2}$ in place of $d$.
\end{proof}

The restriction to coefficients on $\partial P'$ is essential in part two.
A coefficient that depends on spins far from $P'$ need not decrease.

\subsection{Induction over the scales}
\begin{lemma}\label{lem:scales}
There are $A_0\ge1$ and $\lambda_0>0$ depending only on $K,L,S$ such that
for $\lambda\le\lambda_0$ and every cell $P$ of every scale
$1\le n\le n_*$
\begin{align}
 \trip{u_P^\pm}_n&\le A_0\lambda\,m_n^6\,g_n^\pm,&
 \trip{u_P^\bullet}_n&\le A_0^3\lambda^2\,m_n^{18}\,\gamma_n^2,
       \label{eq:usize}\\
 \trip{\mathcal E_P^\pm}_n&\le CA_0^2\lambda^2\,m_n^{12}\,\alpha_n g_n^\pm,&
 \trip{\mathcal E_P^\bullet}_n&\le CA_0^2\lambda^2\,m_n^{12}\,\gamma_n^2 .
       \label{eq:esize}
\end{align}
Moreover $\trip{Y_P}_n\le CA_0\lambda m_n^6\alpha_n\le1/4$, and the parts
of $Y_P$ satisfy \eqref{eq:usize} with an additional factor $C$.
\end{lemma}
\begin{proof}
We use induction on $n$. Suppose that \eqref{eq:usize} holds at the scales
below $n$.

\emph{The series $Y_P$.} The children contribute at most $C$ times the
bounds in \eqref{eq:usize}, since $\trip\cdot_n\le\trip\cdot_{n-1}$ and
neighbouring scales have comparable $m,\alpha,\gamma$. For $n\ge2$ there
are at most $C\rho_n^2$ new atoms. Each has $D_{n-1}(a)=1$, hence
$\theta_{n-1}(a)\le Cm_n^6\rho_n^{-3}$. Since $W(\rho_n)\ge c$ and
$\rho_n^3A_{\rho_n}^{1/2}\ge c$, their contribution to
$\trip{Y_P^\pm}_n$ is at most $C\lambda m_n^6g_n^\pm$. For $n=1$ there
are at most seven atoms and the same bound is clear. New atoms are linear
and do not contribute to $Y_P^\bullet$. This proves the assertions about
$Y_P$ if $\lambda$ is small in terms of $A_0$.

\emph{The series $\mathcal E_P$.} Every term has at least two factors from
$Y_P$. An even term has two factors of size at most
$CA_0\lambda m_n^6\alpha_n$. An odd term has an odd factor and one more
factor. A term of $\mathcal E_P^\bullet$ contains a factor from
$Y_P^\bullet$ and another factor, or two odd factors. The second case
gives $CA_0^2\lambda^2m_n^{12}\gamma_n^2$. The first gives
$CA_0^4\lambda^3m_n^{24}\alpha_n\gamma_n^2$, which is not larger if
$\lambda$ is small in terms of $A_0$, because $m_n^{12}\alpha_n\le C$.
Now \eqref{eq:esize} follows from \eqref{eq:majorant}.

\emph{The series $u_P$.} We use \eqref{eq:recursion}. There are at most
$C\rho_n^3$ atoms in $P$, so by Lemma~\ref{lem:outward}(1) the linear
terms contribute at most $C\lambda m_n^6g_n^\pm$. There are at most
$(\rho_n/\rho_j)^3$ cells $P'\subseteq P$ of scale $j$. By
Lemma~\ref{lem:outward}(2) and \eqref{eq:esize} the errors contribute
at most
\[
  C m_n^6g_n^\pm\,A_0^2\lambda^2\sum_{j\le n}m_j^{12}\alpha_j
        \le C A_0^2\lambda^2\,m_n^6g_n^\pm .
\]
For $u_P^\bullet$ there are no linear terms, and the errors contribute at
most
\[
  Cm_n^6A_0^2\lambda^2\sum_{j\le n}m_j^{12}\frac{\alpha_n}{\alpha_j}
            \gamma_j^2
  \le CA_0^2\lambda^2m_n^6\gamma_n^2
      \sum_{j\le n}m_j^{12}\Bigl(\frac{\rho_j}{\rho_n}\Bigr)^{2.49}
  \le CA_0^2\lambda^2m_n^{18}\gamma_n^2
\]
by \eqref{eq:numerics} and $m_j\le m_n(1+n-j)$. Take $A_0$ at least twice
the largest constant $C$ obtained here and then $\lambda_0$ small. This
gives \eqref{eq:usize} at scale $n$. The errors at scale $n$ are formed from
the series $u$ at scale $n-1$, so the induction is not circular.
\end{proof}

\subsection{The sum of absolute values}
Fix $\lambda\le\lambda_0$. Let $V$ be the sum of
(variable)$\cdot$(observable) over all atoms and let
\[
  F(w,h)=\frac{\mu(e^V)}{\mu(e^V)|_{h=0}} .
\]
Differentiating first in $h$ and then in $w$ gives
\begin{equation}\label{eq:generating}
  F=\sum_{\ell,k\ge0}\frac1{\ell!\,k!}\sum_{x_1,\ldots,x_\ell}
     \sum_{e_1,\ldots,e_k}\prod_ih_{x_i}\prod_lw_{e_l}\;
     \kappa_s(\sigma_{x_1}\cdots\sigma_{x_\ell};B_{e_1};\ldots;B_{e_k}).
\end{equation}

\begin{lemma}\label{lem:top}
Let $T=\sum_Pu_P+\overline V_{\Gamma}$, where $P$ runs over the cells of
scale $n_*$ that contain atoms and $V_\Gamma$ is the part of $V$ from
the atoms lying entirely in $\Gamma_{n_*}$. Let $T_0=T|_{h=0}$. Then
\begin{equation}\label{eq:quotient}
  F=e^{\mathsf C}\,\frac{\mu(e^T)}{\mu(e^{T_0})},\qquad
  \mathsf C=\sum_{P'}\mu(\mathcal E_{P'}^\bullet),
\end{equation}
where $P'$ runs over the cells of all scales $1,\ldots,n_*$. Moreover
$\trip T_{n_*}\le1/4$, $\trip{\mathsf C}_{n_*}\le C$ and
$\trip F_{n_*}\le C$ if $\lambda_0$ is small, uniformly in $r$, $s$ and
the shift.
\end{lemma}
\begin{proof}
Given the spins on $\Gamma_{n_*}$ the cells are independent, so
$\mu(e^V)=\exp(\sum_Pc_P+\mu(V_\Gamma))\,\mu(e^T)$. By
\eqref{eq:constants} the exponent is the sum of the linear terms and of all
$\mu(\mathcal E_{P'})$. The linear terms in $h$ and all terms of odd
degree in $h$ vanish by spin reversal. The terms of degree zero in $h$ are
the same in the numerator and the denominator of $F$. What remains is
$\mathsf C$.

At most $C$ cells of scale $n_*$ contain atoms, and $m_{n_*}=1$. There are
at most $Cr^2$ atoms in $\Gamma_{n_*}$, each of weight at most
$C\lambda r^{-3}$. Lemma~\ref{lem:scales} thus gives
$\trip T_{n_*}\le C\lambda\le1/4$. At most $C(r/\rho_j)^3$ cells of scale
$j$ contain atoms. By \eqref{eq:esize} and \eqref{eq:numerics}
\[
  \trip{\mathsf C}_{n_*}\le C\sum_j\Bigl(\frac r{\rho_j}\Bigr)^3
       m_j^{12}\gamma_j^2
   \le C\sum_jm_j^{12}\Bigl(\frac{\rho_j}{\rho_{n_*}}\Bigr)^{3-p_+}\le C .
\]
The quotient in \eqref{eq:quotient} is majorized by $e^x/(2-e^x)$ at
$x=\trip T_{n_*}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sums}(1)]
Put $\theta(a)=\prod_{n=1}^{n_*}\theta_n(a)$. A monomial of
\eqref{eq:generating} with multiplicities $n_x,m_e$ corresponds to
$\ell!\,k!/(\prod n_x!\prod m_e!)$ ordered lists. Hence
Lemma~\ref{lem:top} gives, for every shift,
\begin{equation}\label{eq:weighted}
 (\lambda b_rr^{-3})^\ell\Bigl(\frac\lambda{W(r)}\Bigr)^k
 \sum_{x_1,\ldots,x_\ell}\sum_{e_1,\ldots,e_k}
 \bigl|\kappa_s(\sigma_{x_1}\cdots\sigma_{x_\ell};B_{e_1};\ldots;B_{e_k})
 \bigr|\prod_i\theta(x_i)\prod_l\theta(e_l)\le C\,\ell!\,k! .
\end{equation}
Let the shift be uniformly distributed. For an atom $a$ and $y>0$ we have
$\Pr(D_n(a)<y)\le12y/\rho_n$. For $y\le1$ the probability is zero and for
$y>1$ count the excluded residues of each coordinate. Therefore
\[
  \mathbb E\log\frac1{\theta_n(a)}
   =3\int_0^\infty\Pr\Bigl(D_n(a)<\frac{\rho_ne^{-u}}{m_n^2}\Bigr)du
   \le\frac{36}{m_n^2},\qquad
  \mathbb E\log\frac1{\theta(a)}\le60 .
\]
By Jensen's inequality the expectation of the product of the weights in
\eqref{eq:weighted} is at least $e^{-60(\ell+k)}$ for every list,
whatever the relative position of its entries. Average
\eqref{eq:weighted} over the shift. Since $|f_i|$ is bounded, expanding
$G$ proves \eqref{eq:star}.
\end{proof}

\subsection{A marked cell}
We now take $s=0$. Fix a scale $\nu$ and a cell $P$ of scale $\nu$, and let
$P=Q_\nu\subset Q_{\nu+1}\subset\cdots\subset Q_{n_*}$ be the cells that
contain it. Put $\delta_j=\rho_\nu/\rho_j$. For a series $f$ let $f^{[0]}$,
$f^{[1]}$ and $f^{[2]}$ be the sums of its monomials with exactly zero,
exactly one and at least two atoms in $P$, counted with multiplicity.

\begin{lemma}\label{lem:marked}
There are constants $A_1,A_2,B_1,B_2$ and $0<\lambda_1\le\lambda_0$ depending only on
$K,L$ such that for $\lambda\le\lambda_1$ and $\nu\le j\le n_*$
\begin{align*}
 \trip{u_{Q_j}^{\pm,[1]}}_j&\le A_1\lambda\,m_j^6\delta_j^3g_j^\pm,&
 \trip{u_{Q_j}^{\pm,[2]}}_j&\le
     A_2\lambda^2m_\nu^{12}\alpha_\nu\;m_j^6\delta_j^3g_j^\pm,\\
 \trip{u_{Q_j}^{\bullet,[1]}}_j&\le B_1\lambda^2m_j^{18}\delta_j^3\gamma_j^2,&
 \trip{u_{Q_j}^{\bullet,[2]}}_j&\le
     B_2\lambda^2m_\nu^{30}\delta_j^3\gamma_j^2
                  \bigl(\alpha_\nu+\delta_j^{2.4}\bigr).
\end{align*}
\end{lemma}
\begin{proof}
Atoms in $P$ occur only in cells contained in $P$ and in the cells
$Q_i$. For $i>\nu$ a new atom of $Q_i$ lies in
$\Gamma_{i-1}\subset\Gamma_\nu$ and is not in $P$, so the marked parts of
$Y_{Q_i}$ are those of $u_{Q_{i-1}}$. Every monomial of
$\mathcal E_{P'}$ with $P'\subseteq P$ contains at least two atoms in $P$.
Hence \eqref{eq:recursion} gives
\begin{align}
 u_{Q_j}^{[1]}&=\sum_{a\ {\rm in}\ P}({\rm variable})\,
      \mu(\overline O_a\mid\xi)
   +\sum_{\nu<i\le j}\mu(\overline{\mathcal E}{}_{Q_i}^{[1]}\mid\xi),
      \label{eq:one}\\
 u_{Q_j}^{[2]}&=\sum_{P'\subseteq P}\mu(\overline{\mathcal E}_{P'}\mid\xi)
   +\sum_{\nu<i\le j}\mu(\overline{\mathcal E}{}_{Q_i}^{[2]}\mid\xi).
      \label{eq:two}
\end{align}
Each error is formed at its own scale, and then this error is predicted
as a whole from its own cell to the exterior of $Q_j$. Since $Q_i$ carries
$\mathcal E_{Q_i}^{[1]}$ and $\mathcal E_{Q_i}^{[2]}$,
Lemma~\ref{lem:outward}(2) applies and contributes the factor
\begin{equation}\label{eq:factor}
  C\,m_j^6\,\frac{g_j^\pm}{g_i^\pm}\,\frac{\delta_j^3}{\delta_i^3} .
\end{equation}
The right sides use only the series $u_{Q_{i-1}}$ with $i-1<j$, and we use
induction on $j$. The constants are chosen in the order
$A_1,A_2,B_1,B_2$, and $\lambda$ last. The constants $C$ below may depend
on $A_0$ and on constants chosen before. We
use Lemma~\ref{lem:scales} for unmarked factors, and we use that a product
of total parity $\pm$ with at least two factors has the product of its
sizes $g_i$ at most $C\alpha_ig_i^\pm$.

\emph{First bound.} There are at most $C\rho_\nu^3$ atoms in $P$. By
Lemma~\ref{lem:outward}(1) the linear terms are at most
$C\lambda m_j^6\delta_j^3g_j^\pm$ with $C$ independent of $A_1$. A term of
$\mathcal E_{Q_i}^{[1]}$ has one factor marked once and another factor, so
$\trip{\mathcal E_{Q_i}^{\pm,[1]}}_i\le
 CA_1\lambda^2m_i^{12}\delta_i^3\alpha_ig_i^\pm$. After \eqref{eq:factor}
the sum over $i$ is at most
$CA_1\lambda^2m_j^6\delta_j^3g_j^\pm\sum_im_i^{12}\alpha_i$, and the last
sum is bounded.

\emph{Second bound.} There are at most $(\rho_\nu/\rho_i)^3$ cells
$P'\subseteq P$ of scale $i$. By Lemma~\ref{lem:outward}(2) and
\eqref{eq:esize} the first sum in \eqref{eq:two} is at most
\[
 C\lambda^2m_j^6\delta_j^3g_j^\pm\sum_{i\le\nu}m_i^{12}\alpha_i
   \le C\lambda^2m_\nu^{12}\alpha_\nu\,m_j^6\delta_j^3g_j^\pm .
\]
A term of $\mathcal E_{Q_i}^{[2]}$ contains two factors marked once, or a
factor marked at least twice and another factor. In the first case the
bound after \eqref{eq:factor} is
$C\lambda^2m_j^6\delta_j^3g_j^\pm\,m_i^{12}\delta_i^3\alpha_i$. Here
$\delta_i^3\alpha_i=\alpha_\nu d_{\rho_i}/d_{\rho_\nu}\le
C\alpha_\nu\delta_i^{0.99}$ by \eqref{eq:growth}, so the sum over $i>\nu$ is
at most $C\lambda^2m_\nu^{12}\alpha_\nu\,m_j^6\delta_j^3g_j^\pm$. The second
case contributes at most $C\lambda\sum_im_i^{12}\alpha_i\le C\lambda$ times
the asserted bound.

\emph{Third bound.} A term of $\mathcal E_{Q_i}^{\bullet,[1]}$ contains
exactly one marked factor, and it contains a factor of type $\bullet$ or
two odd factors. If the marked factor is not of type $\bullet$, the
product is of one of the forms $u^{-,[1]}u^-$, $u^{+,[1]}u^\bullet$ and
$u^{+,[1]}u^-u^-$, possibly with further factors. Since
$m_i^q\alpha_i\le C_q$,
\begin{equation}\label{eq:bulletone}
 \trip{\mathcal E_{Q_i}^{\bullet,[1]}}_i\le
   C\lambda^2m_i^{12}\delta_i^3\gamma_i^2
   +C\lambda m_i^6\alpha_i\,\trip{u_{Q_{i-1}}^{\bullet,[1]}}_{i-1}.
\end{equation}
Apply \eqref{eq:factor} with the upper sign. By \eqref{eq:numerics} we have
$(\alpha_j/\alpha_i)\gamma_i^2\le C(\rho_i/\rho_j)^{2.49}\gamma_j^2$, and
$m_i\le m_j(1+j-i)$. The first term of \eqref{eq:bulletone} sums to at most
$C\lambda^2m_j^{18}\delta_j^3\gamma_j^2$ and the second to at most
$C\lambda$ times the asserted bound.

\emph{Fourth bound.} By \eqref{eq:esize}, Lemma~\ref{lem:outward}(2) and
\eqref{eq:numerics}, used first from $i$ to $\nu$ and then from $\nu$ to
$j$, the first sum in \eqref{eq:two} is at most
\[
  C\lambda^2m_j^6\delta_j^3\alpha_j\sum_{i\le\nu}m_i^{12}
       \frac{\gamma_i^2}{\alpha_i}
  \le C\lambda^2m_\nu^{18}\delta_j^3\alpha_j\frac{\gamma_\nu^2}{\alpha_\nu}
  \le C\lambda^2m_\nu^{18}\delta_j^3\gamma_j^2\,\delta_j^{2.49}.
\]
A term of $\mathcal E_{Q_i}^{\bullet,[2]}$ has a factor marked at least
twice or two factors marked once. If no factor marked at least twice is of
type $\bullet$, the possible products are
\[
\begin{gathered}
  u^{+,[2]}u^\bullet,\qquad u^{+,[2]}u^-u^-,\qquad u^{-,[2]}u^-,\qquad
  u^{\bullet,[1]}u^{[1]},\\
  u^{-,[1]}u^{-,[1]},\qquad u^{+,[1]}u^{-,[1]}u^-,\qquad
  u^{+,[1]}u^{+,[1]}u^\bullet,\qquad u^{+,[1]}u^{+,[1]}u^-u^- ,
\end{gathered}
\]
possibly with further factors. The first three bounds and
$m_i^q\alpha_i\le C_q$ give
\begin{equation}\label{eq:bullettwo}
 \trip{\mathcal E_{Q_i}^{\bullet,[2]}}_i\le
   C\lambda^2m_\nu^{24}\delta_i^3\gamma_i^2(\alpha_\nu+\delta_i^3)
   +C\lambda m_i^6\alpha_i\,\trip{u_{Q_{i-1}}^{\bullet,[2]}}_{i-1}.
\end{equation}
After \eqref{eq:factor} the first term sums to at most
\[
 C\lambda^2m_\nu^{30}\delta_j^3\gamma_j^2\sum_{\nu<i\le j}
   \Bigl(\frac{\rho_i}{\rho_j}\Bigr)^{2.49}
        \bigl(\alpha_\nu+\delta_i^{2.4}\bigr)
  \le C\lambda^2m_\nu^{30}\delta_j^3\gamma_j^2
        \bigl(\alpha_\nu+\delta_j^{2.4}\bigr),
\]
because $\delta_i^{2.4}=\delta_j^{2.4}(\rho_j/\rho_i)^{2.4}$ and
$2.4<2.49$. The second term contributes at most $C\lambda$ times the
asserted bound, since $m_j^6m_i^6\alpha_i\le m_i^{12}\alpha_i\le C$.
\end{proof}

\begin{lemma}\label{lem:markedtop}
For $\lambda\le\lambda_1$ the constant in \eqref{eq:quotient} satisfies
\[
  \trip{\mathsf C^{[1]}}_{n_*}\le C\delta_{n_*}^3,\qquad
  \trip{\mathsf C^{[2]}}_{n_*}\le
      Cm_\nu^{30}\delta_{n_*}^3\bigl(\alpha_\nu+\delta_{n_*}^{3-p_+}\bigr),
\]
and
$\trip{F^{[2]}}_{n_*}\le
      Cm_\nu^{30}\delta_{n_*}^3\bigl(\alpha_\nu+\delta_{n_*}^{3-p_+}\bigr)$.
\end{lemma}
\begin{proof}
By \eqref{eq:numerics} we have
$\delta_i^3\gamma_i^2\le C\delta_{n_*}^3(\rho_i/\rho_{n_*})^{3-p_+}$, where
$3/2<3-p_+<2$. Only the cells $Q_i$ with $i>\nu$ contribute to
$\mathsf C^{[1]}$, and by \eqref{eq:bulletone} and the third bound of
Lemma~\ref{lem:marked} the sum is at most
$C\sum_im_i^{18}\delta_i^3\gamma_i^2\le C\delta_{n_*}^3$. The cells contained
in $P$ contribute to $\mathsf C^{[2]}$ at most
\[
  C\sum_{i\le\nu}\Bigl(\frac{\rho_\nu}{\rho_i}\Bigr)^3m_i^{12}\gamma_i^2
   \le Cm_\nu^{12}\gamma_\nu^2
   \le Cm_\nu^{12}\delta_{n_*}^3\,\delta_{n_*}^{3-p_+}.
\]
By \eqref{eq:bullettwo} and the fourth bound of Lemma~\ref{lem:marked} the
cells $Q_i$ contribute at most
\[
  Cm_\nu^{30}\delta_{n_*}^3\sum_{i>\nu}
    \Bigl(\frac{\rho_i}{\rho_{n_*}}\Bigr)^{3-p_+}
      \bigl(\alpha_\nu+\delta_i^{2.4}\bigr)
   \le Cm_\nu^{30}\delta_{n_*}^3
          \bigl(\alpha_\nu+\delta_{n_*}^{3-p_+}\bigr),
\]
because $3-p_+<2.4$. The atoms in $\Gamma_{n_*}$ are not in $P$. Hence
$T^{[l]}=u_{Q_{n_*}}^{[l]}$ for $l=1,2$, and Lemma~\ref{lem:marked}
gives $\trip{T^{[1]}}_{n_*}\le C\delta_{n_*}^3$ and
$\trip{T^{[2]}}_{n_*}\le Cm_\nu^{12}\alpha_\nu\delta_{n_*}^3$. The same
bounds hold for $T_0$. A product in the expansion of \eqref{eq:quotient}
with at least two atoms in $P$ contains a factor marked at least twice or
two factors marked once. The majorant $e^ye^x/(2-e^x)$ has bounded
derivatives for $y=\trip{\mathsf C}_{n_*}\le C$ and
$x=\trip T_{n_*}\le1/4$. Since $\delta_{n_*}^6\le\delta_{n_*}^3\delta_{n_*}^{3-p_+}$,
the last assertion follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sums}(2)]
Fix $\lambda\le\lambda_1$. For $\eta$ above a fixed number the claim
follows from \eqref{eq:weighted} as in part one. For smaller $\eta$ and
$r\ge1/\eta$ let $\nu$ be the first scale with $\rho_\nu\ge12\eta r$. Then
$\nu\le n_*$, $\delta_{n_*}\le C\eta$ and $m_\nu\le C\log(2/\eta)$. For a
given shift let $\mathcal T$ be the set of lists
$(x_1,\ldots,x_\ell;e_1,\ldots,e_k)$ with two entries in a common cell
of scale $\nu$. At most $C\delta_{n_*}^{-3}$ cells of scale $\nu$ contain
atoms. Sum the last bound of Lemma~\ref{lem:markedtop} over these cells.
As in \eqref{eq:weighted} this gives, for every shift,
\begin{equation}\label{eq:markedsum}
 \frac{(b_rr^{-3})^\ell}{W(r)^k}\sum_{\mathcal T}
 \bigl|\kappa_0(\sigma_{x_1}\cdots\sigma_{x_\ell};B_{e_1};\ldots;B_{e_k})
 \bigr|\prod_i\theta(x_i)\prod_l\theta(e_l)
 \le C_{\ell,k}\,m_\nu^{30}\bigl(\alpha_\nu+\delta_{n_*}^{3-p_+}\bigr).
\end{equation}
Consider a list with two positions at distance at most $\eta r$, and
choose sites $y,y'$ of these positions with $|y-y'|_\infty\le\eta r$. For
a uniformly distributed shift, the probability that a plane of
$\Gamma_\nu$ meets one of the coordinate intervals between $y$ and $y'$ is at
most $3(\eta r+1)/\rho_\nu\le1/2$. Otherwise $y$ and $y'$ are in the
same cell. Thus the list belongs to $\mathcal T$ with probability at
least $1/2$. The sum of the numbers $\log(1/\theta)$ over the entries of the
list is nonnegative with mean at most $60(\ell+k)$, so its conditional
mean on this event is at most $120(\ell+k)$. By Jensen's inequality the
expectation of the product of the weights on this event is at least
$\frac12e^{-120(\ell+k)}$. Average \eqref{eq:markedsum} over the shift. The
sum in \eqref{eq:collision} is at most
\[
  C_{\ell,k}\bigl(\log(2/\eta)\bigr)^{30}
        \bigl(\eta^{0.28}+\eta^{3-p_+}\bigr),
\]
which tends to zero as $\eta\downarrow0$.
\end{proof}

\section{The temperature derivative at criticality}\label{sec:derivative}

Let $v\in V_E$ be the unit $O(3)$-invariant primary vector of
Theorem~\ref{thm:simple-E}, with the sign for which its coupling to a
pair of spins is positive. For $y\in\mathbb R^3$ and $\varepsilon>0$ let
$v_{y,\varepsilon}$ be the corresponding variable on the germ of the
sphere of radius $\varepsilon$ about $y$, transported from the unit sphere
with unchanged second norm. It is bounded, uniformly in $y$ and
$\varepsilon$, by \cite[(35.10)]{huang}. Let
\[
           \mathcal V(y)=A_v(y),\qquad
           \mathcal V(y)\ \hbox{is represented by}\
                   \varepsilon^{-E}v_{y,\varepsilon},
\]
be the local field of $v$. Its correlations with spins at distinct
points do not depend on the chosen radii and are real analytic
\cite[Theorem 36.1]{huang}. Since $v$ is $O(3)$-invariant, they are
invariant under all Euclidean motions of the points.

We show that $\mathcal V$ is the thermal perturbation. In units of
$W(r)$ the derivatives in the temperature at $\beta_c$ of all
moments of the field converge to integrals of correlations with
$\mathcal V$. All expectations in this section without a subscript are at
criticality or under $P_*$, and $\overline B_e=B_e-\mathbb E B_e$.

\begin{proposition}[One bond]\label{prop:onebond}
\begin{enumerate}
\item As $r\to\infty$, $d_{xr}/d_r\to x^{-E}$ locally uniformly in
$x\in(0,\infty)$. In particular $W$ is regularly varying of index
$3-E$ and $W(r+1)/W(r)\to1$.
\item Let $\varepsilon,\eta>0$. There are $a\in(0,\eta]$ and an even
polynomial $H$ in finitely many smooth smears supported in
$\{e^{-a}\varepsilon<|x|_2<e^a\varepsilon\}$ with
$\|H(\Phi)-v_{0,\varepsilon}\|_2\le\eta$, such that for all
sufficiently large $r$ and all bonds $e$ with first endpoint $z$
\[
  \Bigl\|\frac{\mathbb E[\overline B_e\mid\sigma_x,\ |x-z|_2>
             e^{-a}\varepsilon r]}{d_{e^{-a}\varepsilon r}}
        -H_{z/r}(X_r)\Bigr\|_2\le\eta .
\]
Here $H_y$ is the polynomial $H$ with all tests translated by $y$, and
$H_y(X_r)$ is its value at the lattice field \eqref{eq:Xr}. For given $\eta$
the number $a$ can be chosen arbitrarily small and independent of
$\varepsilon$, and the polynomials for different $\varepsilon$ can be chosen as
dilations of a single one.
\end{enumerate}
\end{proposition}
\begin{proof}
(2) By translation invariance we may let $z=0$. There are three
orientations of $e$, exchanged by the cubic symmetries. Use the
annuli, the integer $L$ and the splitting of
\cite[Lemma 3.2]{thermal} at criticality, with half-width
$a\le\eta$ and with error $\eta_0$ to be chosen small in terms of
$\eta$. By simplicity the first summand is a line. At scale $\rho$ it is
spanned by a polynomial $H$ in smooth smears on the unit annulus,
evaluated in critical units at scale $\rho$, centred and normalized,
where $\|H(\Phi)-v_{0,1}\|_2\le\eta/4$. By moment convergence the
centring and the normalization change it by $o(1)$ as
$\rho\to\infty$, if $H(\Phi)$ has mean zero and norm one, as we may
assume.

Run the proof of Lemma~\ref{lem:bond-production}(1) along the radii
$\rho_j=\rho_0L^j$ with $\rho_nL^{-n}=\rho_0\in[r_*,Lr_*)$ and
$\rho_n=\varepsilon r$. Only finitely many different lattice annuli
occur at the initial radius, so its constants are uniform. That proof
shows that the normalized prediction of $\overline B_e$ on the annulus of
scale $\rho_j$ is within $O(c_*^{-1}2^{-j})$ of a unit vector $h_j$ whose
component orthogonal to the first summand is at most $\eta/4$, if
$\eta_0$ is small, and that its orientation is positive for large
$j$. As $r\to\infty$ also $n\to\infty$. The annulus of scale $\rho_n$ is
the set $e^{-a}\varepsilon r<|x|_2<e^a\varepsilon r$. For large $r$ it
contains all sites with $|x|_2>e^{-a}\varepsilon r$ that are adjacent to the
ball $|x|_2\le e^{-a}\varepsilon r$. By the Markov property the prediction on
the exterior $|x|_2>e^{-a}\varepsilon r$ of this ball depends only on these
sites. It is therefore equal to the prediction on the annulus, and its norm is
$d_{e^{-a}\varepsilon r}$. Rescaling $H$ to radius $\varepsilon$ gives part
two for all three orientations with the same $H$. The polynomial on the unit
annulus and $a$ were fixed before $\varepsilon$, which proves the last
statement.

(1) Let $0<x<x'$, and let $a$ and $H$ be as in part two for $\varepsilon=x$,
with $a$ so small that $e^ax<e^{-a}x'$. The dilation of the same
polynomial to radius $x'$ serves for $\varepsilon=x'$. Call it $H'$. Let $e$
have first endpoint zero. Since $H'(X_r)$ depends only on spins at
distance more than $e^{-a}x'r$ from the origin, part two at $x'$ and at $x$
gives two evaluations,
\begin{align*}
 \mathbb E[\overline B_eH'(X_r)]
   &=d_{e^{-a}x'r}\bigl(\mathbb E[H'(X_r)^2]+O(\eta)\bigr)
    =d_{e^{-a}x'r}\bigl(1+O(\eta)+o(1)\bigr),\\
 \mathbb E[\overline B_eH'(X_r)]
   &=d_{e^{-a}xr}\bigl(\mathbb E[H(X_r)H'(X_r)]+O(\eta)\bigr)
    =d_{e^{-a}xr}\bigl((x/x')^E+O(\eta)+o(1)\bigr).
\end{align*}
The last step uses moment convergence and
$\mathbb E[v_{0,x}v_{0,x'}]=\langle v,(x/x')^Dv\rangle=(x/x')^E$. Put
$\rho=e^{-a}r$. All limit points of $d_{x'\rho}/d_{x\rho}$ as
$\rho\to\infty$ are therefore within $O(\eta)$ of $(x/x')^E$. Let
$\eta\downarrow0$. Convergence is locally uniform because $d$ is
nonincreasing and the limit is continuous. The remaining assertions follow.
\end{proof}

For distinct points put
\[
  \mathsf c(x_1,\ldots,x_\ell;y_1,\ldots,y_k)=
   \kappa\bigl(\Phi(x_1)\cdots\Phi(x_\ell);\mathcal V(y_1);\ldots;
                \mathcal V(y_k)\bigr),
\]
the joint cumulant in which the product of the spins occupies one slot. It
is the usual polynomial in the correlations of $\Phi$ and $\mathcal V$ at
these points, where $\mathcal V$ has mean zero.

\begin{proposition}[Derivatives]\label{prop:derivatives}
Let $f_1,\ldots,f_\ell$ be bounded, supported in $|x|_2\le L$ and
continuous outside a closed set of measure zero, let
$G_r=\prod_iX_r(f_i)$, and let $B_K$ be the ball of radius
$K\ge L$ about zero. For every $k\ge1$ the function
$\prod_if_i(x_i)\,\mathsf c(x;y)$ is integrable on
$(\mathbb R^3)^\ell\times B_K^k$, and
\begin{equation}\label{eq:derivlimit}
 \lim_{r\to\infty}\frac1{W(r)^k}\sum_{e_1,\ldots,e_k\in\mathcal B_r}
   \kappa_0(G_r;B_{e_1};\ldots;B_{e_k})
  =3^k\int_{B_K^k}\int\prod_{i=1}^\ell f_i(x_i)\;
      \mathsf c(x;y)\,dx\,dy .
\end{equation}
The limit does not change if every $f_i$ is replaced by
$f_i\circ U$ with the same $U\in O(3)$.
\end{proposition}
\begin{proof}
Both sides vanish by spin reversal if $\ell$ is odd. Let $\zeta>0$ and
divide $\mathbb R^3$ into half-open cubes of side $\zeta$ from one grid.
The cube of a spin at $x$ is the one containing $x/r$, and the cube of a
bond with first endpoint $z$ is the one containing $z/r$. We call a list
of $\ell$ sites and $k$ bonds \emph{near} if two of its $\ell+k$ cubes are
equal or have touching closures, and \emph{far} otherwise. In a near list
two positions have distance at most $2\zeta r$. By
Proposition~\ref{prop:sums}(2) the near lists contribute to the left side
of \eqref{eq:derivlimit} at most $C\varpi(2\zeta)$ in absolute value for
all large $r$.

\emph{The far part.} It is a sum over finitely many choices of cubes
$q_1,\ldots,q_\ell,q_1',\ldots,q_k'$ whose closures are pairwise disjoint.
Fix such a choice, put $g_i=f_i\mathbf1_{q_i}$, and let the bond $e_l$ have
its first endpoint $z_l$ in $rq_l'$. Cumulants with at least two slots do
not change if the bonds are centred. They are polynomials in expectations of
the form
\begin{equation}\label{eq:block}
   \mathbb E\Bigl[M_r\prod_{l\in J}\overline B_{e_l}\Bigr],
   \qquad J\subseteq\{1,\ldots,k\},\qquad
   M_r=\prod_iX_r(g_i)\ \hbox{or}\ M_r=1 .
\end{equation}
We show that
\begin{equation}\label{eq:blocklimit}
   d_r^{-|J|}\,\mathbb E\Bigl[M_r\prod_{l\in J}\overline B_{e_l}\Bigr]
   -\mathbb E\Bigl[M\prod_{l\in J}\mathcal V(z_l/r)\Bigr]\longrightarrow0
\end{equation}
uniformly in these bonds, where $M=\prod_i\Phi(g_i)$ or $M=1$
respectively.

Let $\varepsilon=\zeta/4$, let $\eta\in(0,1/10)$ and take $a$ and $H$ from
Proposition~\ref{prop:onebond}. The balls of radius
$e^{a}\varepsilon r$ about the points $z_l$ are at mutual distance at least
$c\zeta r$, and they have this distance also from the supports of the
$g_i(\cdot/r)$. Let $P_l$ be the prediction of $\overline B_{e_l}$ on the
exterior of the ball of radius $\varepsilon_ar$ about $z_l$, where
$\varepsilon_a=e^{-a}\varepsilon$. Given the spins outside these balls, the
bonds are independent. Hence the expectation in \eqref{eq:block} does not
change if each $\overline B_{e_l}$ is replaced by $P_l$. We have
$|P_l|\le C_\zeta d_{\varepsilon_ar}$ pointwise. To see this, predict first
at radius $\varepsilon_ar/2$, where the second norm is at most
$C d_{\varepsilon_ar}$, and use the second clause of
\cite[Corollary 14.10]{huang} for the remaining step. Let $\clip$ denote
truncation at a level $C_\zeta$ which also bounds
$|v_{y,\varepsilon}|$. By Proposition~\ref{prop:onebond}
\[
  \Bigl\|\frac{P_l}{d_{\varepsilon_ar}}-\clip H_{z_l/r}(X_r)\Bigr\|_2
          \le\eta ,\qquad
  \bigl\|\clip H_y(\Phi)-v_{y,\varepsilon}\bigr\|_2\le\eta .
\]
The second norm of $M_r$ is bounded by Lemma~\ref{lem:moments}. Replace
the factors one at a time. This gives
\[
  d_{\varepsilon_ar}^{-|J|}\,
  \mathbb E\Bigl[M_r\prod_{l\in J}\overline B_{e_l}\Bigr]
   =\mathbb E\Bigl[M_r\prod_{l\in J}\clip H_{z_l/r}(X_r)\Bigr]
      +O_\zeta(\eta).
\]
For fixed $\eta$ and points $y_l$ in the closures of the $q_l'$, the
expectation $\mathbb E[M_r\prod_l\clip H_{y_l}(X_r)]$ converges to the same
expression with $\Phi$ in place of $X_r$. Indeed the smears converge
jointly in law. The functions $g_i$ may be approximated by smooth
functions outside a set of small measure using
Lemma~\ref{lem:moments}, and all moments are uniformly bounded. The
expectations are equicontinuous in the $y_l$, again by
Lemma~\ref{lem:moments}, so convergence is uniform. In the limit replace
$\clip H_{y_l}(\Phi)$ by $v_{y_l,\varepsilon}$, with an error
$O_\zeta(\eta)$. Finally
$d_{\varepsilon_ar}/d_r\to\varepsilon_a^{-E}$ by
Proposition~\ref{prop:onebond}(1), and
$\varepsilon_a\to\varepsilon$ as $\eta\downarrow0$. Since
$\varepsilon^{-E}v_{y,\varepsilon}$ represents $\mathcal V(y)$, this proves
\eqref{eq:blocklimit}.

The number of bonds with first endpoint in a region $r\Lambda$ is
$3r^3|\Lambda|+o(r^3)$ for a Jordan measurable set $\Lambda$, and
$W(r)^{-k}=r^{-3k}d_r^{-k}$. Bonds of which only the first endpoint lies in
$|x|_2\le Kr$ are not in $\mathcal B_r$. There are $O(r^2)$ of them, and by the
pointwise bounds above they would contribute $O_\zeta(r^{-1})$. The correlations are continuous on the
product of the closures of the cubes. By \eqref{eq:blocklimit} the
contribution of the chosen cubes converges to
\[
   3^k\int_{\prod_l(q_l'\cap B_K)}\int_{\prod_iq_i}
      \prod_if_i(x_i)\,\mathsf c(x;y)\,dx\,dy .
\]

\emph{Conclusion.} Denote the left side of \eqref{eq:derivlimit} before
the limit by $\mathsf D(r)$ and the limit of its far part by
$\mathsf F(\zeta)$. Then
$\limsup_{r\to\infty}|\mathsf D(r)-\mathsf F(\zeta)|\le C\varpi(2\zeta)$ for
every $\zeta$. Hence $\mathsf D(r)$ is a Cauchy family, and its limit is
$\lim_{\zeta\downarrow0}\mathsf F(\zeta)$.

For integrability apply the preceding limit to each product of
subcubes of a fixed far product. The sum of the absolute values of these
limits is at most the lower limit of the lattice sums in which absolute values
are taken for every list of sites and bonds. By \eqref{eq:weighted},
averaged over the shift, these sums are bounded independently of $\zeta$.
Refining the subcubes shows that the integral of
$|\prod_if_i(x_i)\,\mathsf c(x;y)|$ over the far set at side $\zeta$ has the
same bound. As $\zeta\downarrow0$ through powers of two the far sets
increase to the set of lists of distinct points. This proves integrability and
\eqref{eq:derivlimit}. The function $\mathsf c$ is invariant when an
element of $O(3)$ is applied to all points, and $B_K$ is a ball. This
proves the last assertion.
\end{proof}

\section{Continuation in the temperature}\label{sec:continuation}

Write $X_{t,r}$ for the field \eqref{eq:Xr} under the homogeneous
zero-field law at $\beta=\beta_c-t$, $t\ge0$.

\begin{proposition}\label{prop:thermalfield}
For every $s\ge0$ there is a law $Q^{(s)}$ on $\mathcal S'(\mathbb R^3)$
with the following property. If $r\to\infty$ and $t\ge0$ varies such that
$tW(r)\to s$, then $X_{t,r}$ converges to $Q^{(s)}$ in law on
$\mathcal S'(\mathbb R^3)$ and in all joint Schwartz moments. Moreover
\begin{enumerate}
\item $Q^{(0)}=P_*$, and $Q^{(s)}\to P_*$ in law and in all joint moments
as $s\downarrow0$,
\item if $\Phi$ has law $Q^{(s)}$ and $x>0$, then
$x^\Delta\Phi(x\,\cdot)$ has law $Q^{(x^{3-E}s)}$,
\item every $Q^{(s)}$ is invariant under Euclidean motions and spin reversal,
is reflection positive and is not Gaussian.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Compact tests and the localized law.} Let $f_1,\ldots,f_\ell$ be
smooth with support in $|x|_2\le L$, and let $S>0$, $K\ge L$. Let
$\mathsf m_r^K(s)$ be the expectation of $G_r=\prod_iX_r(f_i)$ under the
localized law $\mu_{r,s}$ of Section~\ref{sec:cumulants}, $0\le s\le S$.
Only finitely many couplings depend on $s$, so $\mathsf m_r^K$ is a smooth
function and
\[
  \frac{d^k}{ds^k}\mathsf m_r^K(s)
   =\frac{(-1)^k}{W(r)^k}\sum_{e_1,\ldots,e_k\in\mathcal B_r}
     \kappa_s(G_r;B_{e_1};\ldots;B_{e_k}).
\]
By Proposition~\ref{prop:sums}(1) this is at most $C^{k+1}k!$ in
absolute value, with $C$ independent of $k$, $r\ge r_0$ and $s\in[0,S]$. Hence
every sequence $r\to\infty$ has a subsequence along which
$\mathsf m_r^K$ converges uniformly on $[0,S]$ with all derivatives, and
the limit satisfies the same bounds. It is thus real analytic on
$[0,S]$ and is determined by its derivatives at zero. These do not depend
on the subsequence, by Proposition~\ref{prop:derivatives} and, for $k=0$, by
critical moment convergence. Therefore
\[
       \mathsf m_r^K\longrightarrow\mathsf m^K
                 \qquad\hbox{uniformly on}\ [0,S]
\]
as $r\to\infty$. By the last assertion of
Proposition~\ref{prop:derivatives} and invariance of $P_*$, the function
$\mathsf m^K$ does not change if all $f_i$ are replaced by $f_i\circ U$,
$U\in O(3)$, since its derivatives at zero do not change.

\emph{Removing the localization.} Let $K\ge C_0L$, $0\le s=tW(r)\le S$ and
$r\ge r_0(K)$. We compare the homogeneous law at $\beta_c-t$ with
$\mu_{r,s}$. Both have the coupling $\beta_c-t$ on every bond with an
endpoint in $|x|_2\le Kr/2$. For every assignment $\xi$ outside this ball
they therefore have the same conditional law $\pi_\xi$ for the spins in
$|x|_2\le Lr$. By \cite[Corollary 14.10]{huang}, applied to either
law, the density of $\pi_\xi$ relative to the unconditional law of these
spins lies between $e^{-\varepsilon_K}$ and $e^{\varepsilon_K}$, where
$\varepsilon_K=C(L/K)^{p_-/2}$. Fix one $\xi$. The two unconditional laws
in $|x|_2\le Lr$ thus have relative density between
$e^{-2\varepsilon_K}$ and $e^{2\varepsilon_K}$. With
Lemma~\ref{lem:moments},
\begin{equation}\label{eq:removeball}
 \Bigl|\mathbb E\prod_iX_{t,r}(f_i)-\mathsf m_r^K(tW(r))\Bigr|
      \le C_G\,(L/K)^{p_-/2}.
\end{equation}
The constant depends on the $f_i$ but not on $S$, $t$, $K$ or $r$. Let
$r\to\infty$ and $tW(r)\to s$. The upper and lower limits of the
expectation in \eqref{eq:removeball} lie within
$C_G(L/K)^{p_-/2}$ of $\mathsf m^K(s)$. Let $K\to\infty$. The
expectation converges, and its limit is
\begin{equation}\label{eq:mlimit}
          \mathsf m(s)=\lim_{K\to\infty}\mathsf m^K(s),\qquad
          |\mathsf m(s)-\mathsf m^K(s)|\le C_G(L/K)^{p_-/2}.
\end{equation}

\emph{Laws.} By Lemma~\ref{lem:moments} convergence extends to all
Schwartz tests, the fields are tight on $\mathcal S'(\mathbb R^3)$ by
the argument with weighted Hermite coefficients in
\cite[Lemma 3.4]{huang}, and the limiting moments determine the law. This
gives $Q^{(s)}$ and the asserted convergence. For $t=0$ we have $s=0$, so
$Q^{(0)}=P_*$.

(1) Each $\mathsf m^K$ is continuous at zero and the bound in
\eqref{eq:mlimit} is uniform in $s$. Hence $\mathsf m(s)\to\mathsf m(0)$ as
$s\downarrow0$. Lemma~\ref{lem:moments} gives the assertion for all tests
and for the laws.

(2) Let $tW(r)\to s$. For a test $f$ put $f_x(z)=x^{-3}f(z/x)$. By
\eqref{eq:Xr} we have $X_{t,xr}(f)=(b_{xr}/b_r)X_{t,r}(f_x)$. Here
$b_{xr}/b_r\to x^\Delta$ by regular variation, and
$tW(xr)\to x^{3-E}s$ by Proposition~\ref{prop:onebond}(1). The variable
$x^\Delta\Phi(f_x)$ is the value of the field $x^\Delta\Phi(x\,\cdot)$ at
$f$.

(3) Lattice shifts and spin reversal give invariance under translations
and spin reversal. Invariance under $O(3)$ holds for $\mathsf m^K$ and
passes to $\mathsf m$. Reflection positivity in the coordinate planes holds
on the lattice and passes to the limit for polynomials in smears supported
in an open half-space, which are dense by the exponential moment bound.
Rotations and translations give all planes. The fourth cumulant of $P_*$
does not vanish \cite[Theorem 1.1(1)]{huang}. By (1) the fourth cumulant of
$Q^{(s)}$ does not vanish for small $s$, and by (2) this holds for all $s$.
\end{proof}

In particular there is no dependence on a subsequence, and all the laws
$Q^{(s)}$, $s>0$, are dilations of a single one. The scale is
fixed as follows. By \eqref{eq:growth} $W(r)\to\infty$. Let
\[
       R(t)=\max\{r\in\mathbb Z:\ r\ge1,\ W(r)\le1/t\}
\]
for small $t>0$. Since $W(r+1)/W(r)\to1$ we have
\begin{equation}\label{eq:Rt}
            tW(R(t))\longrightarrow1\qquad(t\downarrow0).
\end{equation}
Then $R(t)\asymp N(t)$ by Proposition~\ref{prop:scale} and
\eqref{eq:growth}, and $R(t)=t^{-1/(3-E)+o(1)}$. We do not presume an
asymptotic amplitude for the unnormalized lattice energy. Put
$Q=Q^{(1)}$. The fields $X_{t,R(t)}$ converge to $Q$ as $t\downarrow0$.

\section{Bounding the susceptibility in the thermal units}\label{sec:bridge}

\begin{theorem}\label{thm:order-one}
Fix a sufficiently small tolerance $\delta>0$ and let $N=N(t)$ be as in
Proposition~\ref{prop:scale}. There are $t_0>0$ and $0<c<C<\infty$,
depending only on $\delta$, such that for all $0<t<t_0$
\[
   c\,U_N\le\chi\le C\,U_N,\qquad
   c\,N\le\xi_{\exp}\le C\,N,\qquad
   c\,N\le\xi_2\le C\,N .
\]
\end{theorem}

The restriction to small $t$ is necessary. As $\beta\downarrow0$ both
lengths tend to zero, while $N\ge1$.

We use the current estimates of \cite[Sections 5--9]{thermal}.
We give the changes needed for a constant-factor bound. In that
argument one compares two pairs of disjoint components in concentric
bands. With a fixed microscopic source, the exceptional-set estimate
requires order $\log N$ bands. This yields exponent bounds but costs
a power of $N$ with arbitrarily small exponent. We first average
the microscopic source on a scale that depends on the \emph{excess}
susceptibility. This allows us to pay for only the bands needed at
that excess. The loss from replacing the source cancels when we
return to the bond.

Use maximum-norm cubes $Q_r$ about zero. On a graph $J$ let
$W_J(i,a)$ be the measure of mass $G_J(i,a)$ on the component
containing $i$ in the union of an $ia$-source current and an
independent sourceless current. With $C$ the first component let
$M_J(i,a;j,b)$ denote the joint weight
$W_J(i,a)(dC)W_{J-C}(j,b)(dD)$, or its total mass. Mark measures
in place of sites mean integration over those sites. These
conventions and exchange of the two arms are
\cite[(1.6)--(1.8)]{thermal}. On the full lattice $F$ at the current
coupling, define
\[
 k(z)=\chi^{-2}\sum_{a,b}M_F(0,a;z,b),\qquad
 K_*(r)=\max_{|z|_\infty\le200r} k(z).
\]
Thus the covariance of two spin products is the sum of the two
crossed $M$ masses, and $\partial_\beta\chi=6\chi^2k(e_1)$.

\subsection{A coarse estimate independent of the lattice scale}
Fix a large stable scale $\rho$ with stability through $1000\rho$.
For this paragraph put $A=A_\rho$, $U=U_\rho$, $H=\chi/U$,
$\mathsf B=\sum_z G_\beta(z)^2$, and
$a=(3-2p_-)/(3-p_-)<1/2$. We claim for large $H$ that
\begin{equation}\label{eq:coarse}
            K_*(\rho)\ge c H^{-a}(\log(2+H))^{-C}.
\end{equation}

Here are the details of the truncations in
\cite[Proposition 6.1]{thermal}. The averaged cut in its Section 6.2
bounds $G_\beta(y)$ by half the maximum of $G_\beta(y-w)$ on
$|w|_\infty\le3M$ for $|y|_\infty>4M$, with $M$ a sufficiently
large multiple of $\rho H$. Stop this iteration outside $Q_M$.
There and throughout $|y|_\infty\ge\rho$ critical domination supplies
the prefactor $C A$. Thus for any fixed $P$ there is a cutoff
$T=C_P\rho H\log(2+H)$ with
\[
       \sum_{|y|_\infty>T}G_\beta(y)\le \chi H^{-P}.
\]
This also holds at any fixed fraction of $T$ on increasing $C_P$.

Tile by grid cubes $Q(z)$ of side $\rho$ with centres rounded to
sites. Write $V^w$ for uniform probability on the band of radii
$2\rho$ to $6\rho$ about $w$, and put
\[
 g_w=G_F(0,V^w),\qquad b_z=\sum_{x\in Q_{16\rho}(z)}G_\beta(x),
 \qquad b'_z=\sum_{x\in Q_{42\rho}(z)}G_\beta(x).
\]
Draw $C$ from $\chi^{-1}\sum_a W_F(0,a)$ and put
$\chi_J(v)=\sum_y G_J(v,y)$, extended linearly to measures.
Write $L_H=\log(2+H)$. The following is the required averaged
replacement for \cite[(6.8)]{thermal}.

\begin{lemma}[Averaged hit]\label{lem:averaged}
If $|w-z|_\infty\le22\rho$ and $|z|_\infty>16\rho$, then
\[
 \mathbb E[{\bf1}_{C\cap Q(z)\ne\varnothing}\chi_{F-C}(V^w)]
 \le b_z+C L_H^C(g_z/A)\chi K_*(\rho)+C\chi H^{-10}.
\]
For $|z|_\infty\le16\rho$ the bound $\chi K_*(\rho)$ holds.
\end{lemma}
\begin{proof}
The latter follows from $\mathbb E\chi_{F-C}(v)=\chi k(v)$
by the definition of $k$, since $|v|_\infty\le44\rho$.
In the first case the terms $a\in Q_{16\rho}(z)$ in the original
exposure cost at most $b_z$, using $\chi_{F-C}\le\chi$.
With $a$ restricted to the complement, exchange the two
components using \cite[(1.7)]{thermal}. The remaining quantity
is exactly
\[
 \frac1\chi\int dV^w(v)\sum_y\int W_F(v,y)(dD)
             \sum_{a\notin Q_{16\rho}(z)}
                 W_{F-D}(0,a)[C\cap Q(z)\ne\varnothing].
\]
The inner sum is always bounded by $\chi$. Thus the terms
$|y-w|_\infty>2T$ cost at most $\chi H^{-P}$ by the row tail,
independently of $z,w$. Write $K=K_\rho(F-D)$ centred at $z$
as defined in \cite[Section 6.1]{thermal}. Its loss uses
$G_F-G_{F-D}$ at the actual coupling. Cover the remaining $y$
by whole cubes of side $\rho$, using positivity to enlarge the
sum. For each cube with uniform probability $\omega$,
\[
 \begin{split}
 \int dV^w(v)\sum_{y\ {\rm in\ cube}}
        W_F(v,y)[K>C_P'L_H]
 &=\rho^3 W_F(V^w,\omega)[K>C_P'L_H]\\
 &\le C \rho^3 H^{-P}
          \sqrt{G_c(V^w,V^w)G_c(\omega,\omega)}
 \le C U H^{-P}.
 \end{split}
\]
Here \cite[Lemma 12.1 and (12.2)]{huang} applies to the one
positive band kernel of \cite[Lemma 7.6]{thermal}. It estimates
the exponential moment of the actual loss with a \emph{critical}
pair prefactor. The fixed small exponential parameter and
$C_P'$ large give the stated power. Each critical self-pair
is at most $CA$ by a row sum on a cube of side $O(\rho)$.
There are $O((H L_H)^3)$ cubes. Even after summation the cost
is $O(\chi H^{-10})$ for $P$ sufficiently large. This uses the
factor $\chi/\chi=1$ from the inner sum and its normalization.

For $K\le C'_P L_H$ the pointwise wired hit and local pin bounds
\cite[Section 6.3, (6.9)]{thermal} on $J=F-D$ give
\[
 \sum_{a\notin Q_{16\rho}(z)} W_J(0,a)[C\cap Q(z)\ne\varnothing]
 \le C L_H^C A^{-1}G_J(0,V^z)\chi_J(V^z).
\]
Bound the first pair by $g_z$ and drop all restrictions on $D,y$.
For fixed $v$, translation and the definition of $k$ give
\[
 \sum_y\int W_F(v,y)(dD)\,\chi_{F-D}(V^z)
      =\chi^2\int k(u-v)\,dV^z(u)\le\chi^2 K_*(\rho)
\]
since $|u-v|_\infty\le34\rho$. Divide by $\chi$ and integrate
the probability $V^w$ to finish.
\end{proof}

To complete \eqref{eq:coarse}, bounded overlap and Cauchy--Schwarz
give
\[
 \begin{aligned}
 \max_z b'_z&\le CU, &\sum_z b_z&\le C\chi, &
 \sum_z (b'_z)^2&\le C\rho^3\mathsf B,\\
 \max_z g_z&\le CA, &\sum_z g_z&\le C\chi/\rho^3, &
 \sum_z g_z^2&\le C\mathsf B/\rho^3.
 \end{aligned}
\]
In the average of the row from zero the sites within $40\rho$
of $C$ cost at most $\sum_z b'_z\Pr(C\cap Q(z)\ne\varnothing)$.
For distant centres the unweighted bound $b_z/\chi+C g_z/A$
of \cite[(6.7)]{thermal} uses only the original full graph,
hence holds without a truncation error. The finitely many nearby
centres cost $O(U)$ and the total is $O(U+\mathsf B/A)$.
For the other sites apply the pointwise depleted cut
\cite[(6.5)]{thermal}. Extend the depleted row sum to all sites.
Every cutting centre $w$ is within $22\rho$ of a hit cube centre
$z$. Hence the remaining cost is at most
\[
 \begin{split}
 &\frac C A\sum_{z,w:\,|z-w|_\infty\le22\rho}
 g_w\mathbb E[{\bf1}_{C\cap Q(z)\ne\varnothing}\chi_{F-C}(V^w)]\\
 &\ \le C\chi K_*(\rho)+C\mathsf B/A+
       C L_H^C\chi K_*(\rho)\mathsf B/(UA)+C\chi H^{-9}.
 \end{split}
\]
Indeed each centre has a bounded number of partners. The two mixed
sums of $g_w b_z$ and $g_wg_z$ cost $C\mathsf B$ and
$C\mathsf B/\rho^3$, respectively. The new error uses
$\sum_w g_w/A\le CH$. Divide by $\chi$ and use
$c\le\mathsf B/(UA)\le CH^a$ by stability and
\cite[(6.3)]{thermal}. This gives
\[
 1\le C L_H^C H^a (K_*(\rho)+H^{-1})+C H^{-9},
\]
which proves \eqref{eq:coarse}.

\subsection{Two ensembles at the excess scale}
Fix $r=\lfloor c_0 N\rfloor$ sufficiently small relative to $N$
for stability through $1000r$ and
$D_J(e,u)\asymp d_u$ through $r$. For the rest of the proof freeze
$r$ and take any $\beta'\in[\beta,\beta+t/2]$. Write $G,\chi,k,F$
at $\beta'$ and set $H=\chi/U_r$. Uniformly over this interval,
$H\le r^{o(1)}$ by \cite[Theorem 1.1]{thermal} and
Proposition~\ref{prop:scale}. We consider $H$ large.
Take $\epsilon=(1-2a)/40$, $D_*=6/\omega$ for the power $\omega$
in \eqref{eq:transferbond}, increasing $D_*$ if necessary so
$D_*>1$. Put
\[
   r_0=\lfloor r H^{-\epsilon}\rfloor,\quad
   s=\lfloor r H^{-D_*}\rfloor,\quad
   T=C_P r H\log(2+H).
\]
Every radius here tends to infinity. A large $P$ is fixed as above. The tolerance is chosen below the
thresholds of \cite[Lemmas 5.2 and 8.4]{thermal} throughout this
section, shrinking $c_0$ as necessary by Proposition~\ref{prop:scale}.

The outer family starts with $z,z+y$ for $z$ uniform in $Q_{r_0}$
and a fixed maximizer $y$ in $K_*(r_0)$. Its other endpoints
$a',b'$ run with counting measure over $D=Q_T\setminus Q_{2r}$.
Write $O$ for its total $M$ mass. Since
$\chi/U_{r_0}\le C H^{1+2\epsilon}$ by the power bounds,
\eqref{eq:coarse} and translation give
\begin{equation}\label{eq:outer}
 O\ge c\chi^2 H^{-a-3\epsilon}.
\end{equation}
Indeed discarding a near mark costs $C U_r\chi$ by the product
bound, and a far mark costs at most $\chi^2 H^{-10}$.

For the inner family take as first endpoints the two smooth
probabilities at scale $s$ of Lemma~\ref{lem:bond-production}(3).
Use two more probabilities with fixed smooth profiles on scale $r$
in balls of radii and mutual separation comparable to $r$, at distance
between $r$ and $2r$ from the origin in maximum norm. The covariance
of the two products of averages is comparable to $b d_r A_r$,
where $b\asymp A_s/d_s$ is the matching coefficient of
\eqref{eq:transferbond}. Indeed the bond prediction pairs with the
two outer averages with covariance comparable to $d_r A_r$ by the
positive scalar pairing in the proof of Proposition~\ref{prop:scale}.
Use \eqref{eq:transferbond} at a fixed small fraction of $r$ and
the second norm $O(A_r)$ of the outer product for the error.
Choose the larger of the two crossed orientations. Its mass $I$
satisfies
\begin{equation}\label{eq:inner}
                I\ge c b d_r A_r .
\end{equation}
The same matching coefficient can be used on every more distant
exterior by contraction, including the supremum estimate after
doubling the matching radius.

\subsection{A common regular band}
By a weighted ensemble we mean a finite measure
\[
  \sum_\lambda w_\lambda\,
     W_F(i_1,j_1)(dC)\,W_{F-C}(i_2,j_2)(dD),\qquad
        \lambda=(i_1,j_1;i_2,j_2),\quad w_\lambda\ge0,
\]
with a retained end on each arm. Each arm runs between
$Q_{201r_0}$ and the exterior of $Q_r$ (allowing its boundary).
For the inner ensemble retain its small marks, and for the outer
ensemble its distant marks. We shall use exactly the two weight
systems above. In the first the four marks are sampled independently.
In the second the small marks have their joint translated law and
the two retained marks have counting measure. The two exposure
orders give the same measure by \cite[(1.7)]{thermal}. In testing
an arm its graph $J$ is the full graph with the opposite component
deleted. All exceptional fractions refer to the normalized ensemble,
with an independent uniform choice of band index where specified.

Put $B_0=2^{18}$ and
take a geometric progression of powers of $B_0$ between
$r H^{-3\epsilon/4}$ and $r H^{-\epsilon/4}$. Use all powers in this interval. Their number $n$ satisfies
$n=(\epsilon/2)\log_{B_0}H+O(1)$. For all fixed offsets as in
\cite[Section 7.1]{thermal}, including all the additional indices
there, the bands separate the two ends with the prescribed clearance
as $H\to\infty$. Their radii tend to infinity.

Here are the precise conditions. Use the band $E_m$ of radii
$2m$ through $6m$, its uniform probability $V_m$, and
$a_m=G_J(i,V_m)$, $b_m=G_J(j,V_m)$ with $i$ the small and $j$ the
far mark. Let
\[
 K_m(J)=1+\sum_{\text{dyadic }u\le m}(u/m)^{3+\nu_0}
       \sum_{D'\subset E_m,\ {\rm side}\ u}
       (G-G_J)(V_{D'},V_{D'})/A_m
\]
with $0<\nu_0<p_- -1$ and whole cubes of the nested grid.
Write $K_m(J;v)$ for translation of the grid by $v$.
An offset pattern is a fixed finite set $\mathcal O$ of powers
of two with at most four designated. All band ratios called
dyadic below are also powers of two. At a progression radius $s_k$
test $m=o s_k$ for $o\in\mathcal O$. For both arms require
\begin{enumerate}
\item $K_m(J)\le K_0$ at the designated offsets,
\item $K_m(J;v)\le K_1$ at every offset, for $v=0$ or
$2^{-\ell}m$ times a coordinate vector,
\item the two row suprema on $E_m$ are at most $R_0$ times their
respective averages,
\item averages on any two offsets are within a factor $R_0$ of
one another on each row,
\item $G_J(i,j)\ge c_2 a_m b_m/A_m$ at every offset.
\end{enumerate}

\begin{proposition}[Regularity for weighted endpoints]\label{lem:weightedregularity}
Let $F$ be the full zero-field lattice at $\beta'\in[\beta_c/2,\beta_c)$,
stable through $1000r$ at sufficiently small fixed tolerance.
Let $r,H=\chi/U_r\to\infty$ with $H\le r^{o(1)}$.
Use $r_0=\lfloor rH^{-\epsilon}\rfloor$,
$s=\lfloor rH^{-D_*}\rfloor$, $T=C_P rH\log(2+H)$ and the
$n=(\epsilon/2)\log_{B_0}H+O(1)$ progression above, with fixed
$D_*>1$, $0<\epsilon<1/10$, $B_0=2^{18}$.
Write $q=a+3\epsilon$ and $D=Q_T\setminus Q_{2r}$.
Allow either of the following measures with fixed constants
$c,C>0$ in the hypotheses.
\begin{enumerate}
\item Inner mass $I$. The weights are
$\pi_1(x)\pi_2(y)\nu_1(u)\nu_2(v)$ on $(x,u;y,v)$.
All four are probability measures. The first two are supported
in $Q_s$ with critical self-pairs at most $CA_s$, and the last
two on radii $[r,2r]$ with critical self-pairs at most $CA_r$.
Assume $I\ge c A_s(d_r/d_s)A_r$.
\item Outer mass $O$. The weights are
$\eta(z,z')\mathbf1_D(a')\mathbf1_D(b')$ on $(z,a';z',b')$.
Here $\eta$ is a probability on $Q_{201r_0}^2$, and each
marginal has critical self-pair at most $CA_{r_0}$.
Assume $O\ge c\chi^2 H^{-q}$.
\end{enumerate}
Take the product of the uniform index law and the respective
normalized arm measure. For $\theta=1/800$ there is $K_0$
independent of the pattern with the following property.
For every fixed pattern with at most four designated offsets,
there are $K_1,R_0,c_2,\ell$ such that the probability of failure
of any of the five tests is at most $\theta$ for all sufficiently
large $H$ in either family. No lower bound on individual label
weights is required.
\end{proposition}
\begin{proof}
We replace the two uses of powers of $r$ in
\cite[Section 7]{thermal}. By the proof of Lemma 7.6 there, for any fixed $L$ and a suitable $C_L$,
\begin{equation}\label{eq:loss}
 W_F(\pi,\nu)\left\{\sum_m K_m(F-C)>C_L n\right\}
          \le C e^{-Ln}\sqrt{G_c(\pi,\pi)G_c(\nu,\nu)} .
\end{equation}
Here $\pi,\nu$ are finite nonnegative endpoint measures. The
sum is over one offset progression, allowing its fixed number
of extra terms and translated grids. The bound follows by
using the measures $\pi,\nu$ in \cite[Lemma 12.1]{huang} with
the same sum of positive band kernels. The covariance-weighted
operator norm is bounded and its squared Hilbert--Schmidt norm
is $O(n)$ independently of the offset, by the separated supports
as in \cite[(12.13)]{huang}. In detail write the sum of losses
minus the number $n'$ of bands as
$M:(G-G_{F-C})$ for the sum $M$ of the nonnegative kernels
$V_{D'}\otimes V_{D'}$ with the displayed loss weights.
The two norm bounds concern $G_c^{1/2} M G_c^{1/2}$.
Thus some fixed $u>0$ gives
\[
 \int e^{u\sum_m K_m(F-C)}\,dW_F(\pi,\nu)
 \le C\sqrt{G_c(\pi,\pi)G_c(\nu,\nu)}\,e^{C'n'}
\]
for the same measures, without dividing by $G_F(\pi,\nu)$.
Take $n'\le2n$ and $u C_L\ge2C'+L$ to obtain \eqref{eq:loss}.

Exclude either an arm whose pair in the graph with the other
component removed is less than $A_r H^{-P_1}$, or a loss event
in \eqref{eq:loss}, for either exposure order. Take $P_1$ large
depending on $D_*,p_\pm,E$, then $L$ large depending also on
$\epsilon$. Here are bounds showing that the excluded fractions
tend to zero.
\begin{itemize}
\item For the outer family, sum over the far end of the small
pair, then over the first arm. This costs at most
$C T^3 A_r H^{-P_1}\chi$. For a loss event bound the other row
by $\chi$ uniformly in both small endpoints, which leaves
the exposed starting endpoint distributed by its marginal of
$\eta$. Cover the far region by cubes of
side $r$ and use \eqref{eq:loss}. The cost is at most
$C\chi T^3\sqrt{A_{r_0}A_r}e^{-Ln}$.
\item For the inner family the corresponding costs are
$C A_r^2 H^{-P_1}$ and $C A_r\sqrt{A_s A_r}e^{-Ln}$.
Indeed each opposite-arm pair costs at most $C A_r$, and the
remaining two endpoint probabilities have critical self-pairs of
orders at most $A_s,A_r$.
\end{itemize}
Divide by \eqref{eq:outer} and \eqref{eq:inner}. Apart from the
chosen small factors the ratios grow at most polynomially in $H$,
since $d_s/d_r\le C(r/s)^{E+1}$ and
$A_{r_0}/A_r\le C(r/r_0)^{p_+}$. More explicitly, with $q=a+3\epsilon$ and $L_H=\log(2+H)$, the
relative bounds up to constants are
\[
\begin{array}{c|cc}
 &\text{small pair}&\text{large total loss}\\ \hline
 \text{outer}& H^{2+q-P_1}L_H^3 &
 H^{2+q} L_H^3 \sqrt{A_{r_0}/A_r}\,e^{-Ln}\\
 \text{inner}&(d_s/d_r)(A_r/A_s) H^{-P_1}&
 (d_s/d_r)\sqrt{A_r/A_s}\,e^{-Ln}
\end{array}
\]
The order is $D_*$, then $P_1,L$, then $K_0$, then the pattern.
The powers to beat are independent of the offsets. A fixed finite set of offsets only affects the
threshold for $H$.

For the variation estimate of \cite[Lemma 7.9]{thermal}, let
$a_m,b_m$ be the arm's two pair functions averaged on the band
with its respective endpoints. Now both are bounded by
$C A_m\le C A_r H^{p_+\epsilon}$ by critical domination.
The band cut (F1) there and the lower threshold for the arm pair
give
\[
           a_m b_m/A_r^2\ge c H^{-P_1}K_m(J)^{-C}.
\]
The logs of $a_m/A_r,b_m/A_r$ thus have absolute values bounded
by $C(1+\log H+\log K_m(J))$. Telescope the one-sided inequalities
of Lemma 7.8 there. The total variation on each progression is
$O(n)$ since $\log H=O(n)$ and the sum of the losses is $O(n)$.
More explicitly, the positive changes of $\log a_m$ and negative
changes of $\log b_m$ between consecutive bands cost at most
$C(1+\log K)$ by the band cut of Lemma 7.8 there, using the loss
at the smaller and larger band respectively. Sum, then subtract
the endpoint difference to control the opposite signs.

Let $J_0$ be the integer in \cite[Section 7.1]{thermal} for the
pattern, and use all the additional indices from $1-J_0$ to
$n+J_0+1$ in the preceding estimates. Take $n$ large enough that
there are at most $2n$ terms. Outside an exceptional ensemble mass
fraction $\theta/4$, each sum of losses is at most $2C_L n$
and each total variation at most $C_1 n$, for fixed $C_L,C_1$
independent of the pattern. The loss estimate is uniform in
each of the four grid translations, including the choice of $\ell$.
Set $K_0=64C_L/\theta$. By counting indices, failure of condition
one costs at most $2\cdot4\cdot 2C_L/K_0=\theta/4$.
Set $J_*=(2J_0+1)|\mathcal O|$, $K_1=64J_* C_L/\theta$.
For the two arms, four grids, and offsets including shifts
$B_0^j$, $|j|\le J_0$, the corresponding loss exception costs at
most $\theta/4$. Discard also any index with a log change, summed
in absolute value over the two rows at one of the shifted offsets,
exceeding $32J_* C_1/\theta$. These exceptions cost at most
$\theta/16$ by the variation bound.

At a remaining index the deterministic comparison of Lemma 7.10
there is pointwise in $i,j,J$. To see the hypotheses explicitly,
for $m'\ge 8m$ the band cut (F1) and the full pair upper bound
between bands give
\[
 \sup_{E_{m'}}G_J(i,\cdot)\le C K_m^P a_m,\qquad
 \sup_{E_m}G_J(j,\cdot)\le C K_{m'}^P b_{m'}.
\]
Here $P$ is the fixed exponent of (F1). Apply these at the
neighboring progression bands below and above the desired one.
Each step back to the desired average costs at most $e^D$ with
$D=32J_* C_1/\theta$. For a comparison between two offsets,
shift the target band above the other by a factor at least eight
for the $i$ row, or below by this factor for the $j$ row.
At most $J_0$ shifts suffice by its definition. Thus conditions
three and four hold with $R_0=C K_1^P e^{J_0 D}$. Now choose $\ell,c_2$ by the
deterministic Lemma 7.11 there with these $K_1,R_0$. Its hypotheses
are the shifted-grid losses and the supremum bounds. The intact
pair floor on subcubes follows from stability, all the grid lengths
tend to infinity at fixed $\ell$, and its two-visit argument on the
deleted graph requires no further ensemble property. This gives
condition five. The preceding probability estimates apply with
this choice of $\ell$ by taking $H$ sufficiently large last.
\end{proof}

\subsection{Joining and returning to a bond}
\begin{proposition}[Joining for weighted endpoints]\label{lem:joining}
Take a full zero-field lattice in the stable window through
$1000r$, with $r,H,\epsilon,D_*,r_0,s,T,D,q$ as in
Proposition~\ref{lem:weightedregularity}. Pair any inner product
weights $\pi_1\pi_2\nu_1\nu_2$ and outer weights
$\eta\mathbf1_D\mathbf1_D$ satisfying its support, self-pair
and total mass bounds (so that in this general form the discarded
outer pair has joint probability weight $\eta$ summing to one;
the single translated pair used below is a special case). Then
\[
 \int\sum_{a',b'\in D} M_F(x,a';y,b')\,d\pi_1(x)d\pi_2(y)
                             \ge c' I O/A_r^2 .
\]
The constant $c'>0$ depends only on the fixed parameters and the
constants in those bounds. It is independent of $H,r$, the
number of labels, their smallest nonzero weight, and the choice
of the joint law $\eta$ within these hypotheses.
\end{proposition}
\begin{proof}
Choose the constants of \cite[Section 8.2]{thermal} as follows.
With $K_0$ fixed by Proposition~\ref{lem:weightedregularity}, choose the
dyadic first stop ratio $M_1$ for truncation cost at most $1/10$ and a
dyadic $L_b\ge128M_1$. Increase the loss threshold by the constant
of the far deletion Lemma 8.3 there and choose dyadic $M_2\ge4$ for the
protected cut with this increased threshold. Take $B_b$ dyadic
above $10^4(L_bM_2)^2$ and sufficiently large for Lemma 8.2 there
at ratio $B_b/(L_bM_2)^2$. Designate $1,L_b,B_b,B_b/L_b$, and add
$2^{-4},4L_bM_2,B_b/(32L_bM_2),8B_b$. Only now take the remaining
regularity constants. Choose the tube width by Lemma 8.7 there
with loss at most $1/(10R_0)$, then the finite window cover of
Lemma 8.11. These choices are independent of $H$. The regularity
proposition gives an index with at least $19/20$ of each mass regular:
the fraction of indices failing this bound for either ensemble is
at most $40\theta<1$. Write $m$ for that radius.

\paragraph{Dependence on scales.}
We specify the reductions to \cite[Section 8]{thermal} before
proving the comparisons. In that section the letter $s$ denotes
the selected band radius. Throughout its application here that
radius is $m$, distinct from the smoothing scale $s$. For
\emph{every} candidate index and fixed $C_*>1$,
\[
 \frac{201r_0}{m}\le 201H^{-\epsilon/4},\quad
 \frac m r\le H^{-\epsilon/4},\quad
 \frac{m}{C_*}\ge C_*^{-1}rH^{-3\epsilon/4}\longrightarrow\infty.
\]
In particular, after all constants are fixed, every scale between
$m/C_*$ and $C_*m$ exceeds any fixed required minimum and is
below $r$ eventually. We may include all the fixed ratios of the
cut, the offsets, widths and cover in $C_*$. The following are
the precise uses of the thermal results.
\begin{center}
\small
\begin{tabular}{@{}p{.21\linewidth}p{.74\linewidth}@{}}
\toprule
Thermal result & Input at the selected band and role of the weights\\
\midrule
7.3 and 7.5 & Replaced by Proposition~\ref{lem:weightedregularity}
and the common-index bound above. The number $n$ will no longer
enter.\\[3pt]
8.2 and 8.3 & Separation of prescribed components uses only
the fixed ratio $B_b/(L_bM_2)^2$. Far deletion increases the
second loss by $C_6$ on every graph at that band.\\[3pt]
8.4 and 8.5 & Comparison cubes have radii comparable to $m$
at fixed path width. They are intact on the indicated graph.
All paths lie in $Q_{1000r}$ and $1\ll m\le r$.
Both restricted tip measures have mass at most one.\\[3pt]
8.6 and 8.7 & The vacuum bound uses only fixed rescaled paths
and widths. For the radial tube the length divided by $m$ is
bounded and its lattice width tends to infinity. The endpoints
satisfy the two required clearances uniformly by the display.\\[3pt]
8.8 and 8.9 & Both cutting radii exceed twice their respective
stop ratios. The first draw is normalized at fixed original
components. The second comparison uses the new first component
fixed. The inequalities below precede all label summation.\\[3pt]
8.10 & The endpoint penalties are bounded by the full pairs
at distances comparable to $r$ or to the cutting radius.
Only probability masses of discarded labels are summed.\\[3pt]
8.11 and
Section 8.6 & After division by $m$ the retained points tend
to zero or escape all compact sets. The tip windows and two
paths are chosen from a fixed finite cover. Joining is pointwise
in retained points.\\
\bottomrule
\end{tabular}
\end{center}

The ratio concerning separation is a lower
bound. For the first pair of confined components the actual
ratio is $B_b/M_1^2$, which is larger. The constants of the
intact-tube comparison can be taken uniformly over the finite
cover. In particular a chain of comparison cubes of radius
$\lfloor\delta m/4\rfloor$ along a fixed rescaled path $\Gamma$
needs at most $C(1+\operatorname{length}(\Gamma)/\delta)$
steps. The only normalization of the resulting pair estimate is
$1/A_m$, using $A_{\delta m}\le C\delta^{-p_+}A_m$. Likewise for
two fixed separated paths the covering bound of Lemma 8.6 there
is $C\delta^{2p_--2}$, independent of $m$. Thus neither the
number of bands nor the growth of $T/r$ changes either tube
constant.

\paragraph{Two cuts at fixed labels.}
Work on either side and write $S$ for its total mass $I$ or $O$.
The two cutting radii are
\[
 (m_1,m_2)=
 \begin{cases}(m,L_bm)&\text{inner},\\
 (B_bm,B_bm/L_b)&\text{outer}.
 \end{cases}
\]
Orient the arms from retained endpoints $i,k$ to discarded
endpoints $j,l$. Write
\[
 M_\lambda=M_F(i,j;k,l),\qquad
 \Gamma_1=\max_\lambda G_F(j,V_{m_1})/A_{m_1},\qquad
 \Gamma_2=\max_\lambda G_F(l,V_{m_2})/A_{m_2}.
\]
Write $C,D$ for the original components and $\mathcal R$ for
regularity. Thus $\sum_\lambda w_\lambda M_\lambda[\mathcal R]
\ge 19 S/20$, with no restriction on this fraction at any one label.

For $u\in E_{m_1}$ let $T(u)$ be the closed tube, of chosen
width times $m$, about the radial segment from $u$ to the point
in its direction at maximum radius $2 L_b M_2m$ on the inner
side or $B_bm/(2L_bM_2)$ on the outer. Let $\mathcal C,\mathcal D$
be confinement of the new components $C_1,D_1$, respectively.
For component $h=1,2$ this means containment in $Q_{M_h m_h}$
on the inner side and avoidance of $Q_{m_h/M_h}$ on the outer.
Define, suppressing the windows when all tips are allowed,
\[
 \begin{split}
 N_{1,\lambda}
 &=\int dV_{m_1}(u)\, M_F(i,u;k,l)
      [\mathcal C,\ D\cap T(u)=\varnothing,\ 
        K_{m_h}(F-D)\le K_0\ (h=1,2)],\\
 N_2(i,k;U,V)
 &=\int_{U\times V}dV_{m_1}(u)dV_{m_2}(v)\,
      M_F(i,u;k,v)[\mathcal C,\mathcal D,\ D_1\cap T(u)=\varnothing].
 \end{split}
\]
The required versions of \cite[Lemmas 8.8--8.9]{thermal} are
\[
 \begin{split}
 \tfrac9{10}M_\lambda[\mathcal R]-\tfrac1{10}M_\lambda[1]
     &\le C\Gamma_1 N_{1,\lambda},\\
 N_{1,\lambda}&\le C\Gamma_2 N_2(i,k).
 \end{split}
\]
Both comparisons are pointwise in the original label. The left
side of the first is allowed to be negative.

For the first start from $\mathbf1_{\mathcal R}M_\lambda(dC,dD)$
and draw $u,C_1$ by
\[
 dV_{m_1}(u)W_{F-D}(i,u)(dC_1)/h_D,\qquad
                    h_D=G_{F-D}(i,V_{m_1}).
\]
This is the only normalization of a new arm. Its denominator
is positive on the original mass by the band cut. Condition
one and \cite[Lemma 5.4]{thermal} bound the lost mass from
$\mathcal C^c$ by $M_\lambda[\mathcal R]/10$. For the tube
hit use condition three to bound the tip density by $R_0$ and
integrate out $C_1$. Expose the original first component first,
keeping just regularity $\mathcal R_D(C)$ of the original second
arm on $F-C$. Its constraints depend on $C$ alone. The lost
mass is at most
\[
 R_0\int dV_{m_1}(u)\int W_F(i,j)(dC)\,
  \mathbf1_{\mathcal R_D(C)}
            W_{F-C}(k,l)[D\cap T(u)\ne\varnothing]
 \le \tfrac1{10} M_\lambda[1].
\]
Indeed for each such $u,C$ the last arm weight is at most
$G_{F-C}(k,l)/(10R_0)$ by \cite[Lemma 8.7]{thermal}. Its two
auxiliary bands are $m/16,4L_bM_2m$ or
$B_bm/(32L_bM_2),8B_bm$, respectively. They satisfy the tube
clearances, conditions two, four and five hold in the original
arm graph, and the tube length is at most a fixed multiple of $m$.
The small and far endpoints satisfy the inner and outer restrictions
at the auxiliary bands for all sufficiently large $H$.

For the surviving mass expose $D$ first and keep only the two
loss constraints in $N_{1,\lambda}$. Integrating the original
first component against the draw denominator costs
\[
 \frac{G_{F-D}(i,j)}{h_D}
 \le C K_0^P\frac{G_F(j,V_{m_1})}{A_{m_1}}
 \le C'\Gamma_1
\]
by the pointwise band cut, with $P$ its fixed exponent.
At a zero denominator the original contribution is zero.
Exchange exposure order once more to give the first inequality.

For the second comparison fix $u,C_1$ satisfying $\mathcal C$
and put $J=F-C_1$. The first new component lies inside $Q_{m_2}$
or outside $Q_{8m_2}$ by $L_b\ge128M_1$. Thus on the retained
loss event $K_{m_2}(J-D)\le K_0+C_6$ by
\cite[Lemma 8.3]{thermal}. The protected cut of
\cite[Proposition 5.5 and proof of Lemma 8.9]{thermal} gives
\[
 \begin{split}
 &W_J(k,l)[D\cap T(u)=\varnothing,\ K_{m_2}(J-D)\le K_0+C_6]\\
 &\hspace{12mm}\le C\frac{G_F(l,V_{m_2})}{A_{m_2}}\,
 W_J(k,V_{m_2})[\mathcal D,\ D_1\cap T(u)=\varnothing].
 \end{split}
\]
The boundary estimate applies uniformly in $u$, since the thickened
segment has boundedly many planar faces and the layer of thickness
$d\ge1$ at a face in this band has at most $C d m_2^2$ sites for
$d\le 2m_2$. Integrate against
$dV_{m_1}(u)W_F(i,u)(dC_1)\mathbf1_{\mathcal C}$.
This proves the second comparison.

Multiply both comparisons by $w_\lambda$ and sum. The net left
side of the first is at least $(0.9\cdot0.95-0.1)S>S/2$.
The weight $N_2$ no longer uses either $j$ or $l$. For fixed
retained points the label weights sum over discarded points to
$\pi_1(i)\pi_2(k)$ on the inner side and to one on the outer
side. The latter sum is $\sum_{z,z'}\eta(z,z')=1$ over the two
discarded small marks $z,z'$. By critical domination
$\Gamma_h\le C A_r/A_m$ on the inner side since the discarded
endpoints are at distances comparable to $r$. On the outer side
$\Gamma_h\le C$ since they have distance comparable to $m_h$
from the band. Now $D$ again denotes the distant endpoint set.
The cut masses satisfy
\[
 \begin{split}
 S_{\rm in}' &=\int N_2^{\rm in}(x,y)\,d\pi_1(x)d\pi_2(y)
                          \ge c I(A_m/A_r)^2,\\
 S_{\rm out}'&=\sum_{a',b'\in D}N_2^{\rm out}(a',b')\ge c O.
 \end{split}
\]

\paragraph{Pointwise joining.}
The finite cover in \cite[Lemma 8.11]{thermal} depends only on the
rescaled tips and the preceding fixed choices. The small retained
points have distances $o(m)$ from the origin and all far retained
distances divided by $m$ diverge, uniformly over the labels.
The finitely many polygonal paths after rescaling stay in fixed
compact shells. Take widths in the cover construction small enough
so that the doubled tubes do also. This gives (G5) there for all
retained labels. With $J_{\rm cov}$ the size of the cover,
for at least one tuple of windows the product of the two cut
masses restricted to these windows is at least
$S_{\rm in}' S_{\rm out}'/J_{\rm cov}$, since their sum dominates
the unrestricted product.

For these windows the inequality before summation is
\[
 M_F(x,a';y,b')\ge
   c A_m^{-2} N_2^{\rm in}(x,y;U,V)
              N_2^{\rm out}(a',b';U',V').
\]
Here is the reduction to the pointwise tube inequalities of
\cite[Section 8.6]{thermal}. Denote the tubes joining
$U,U'$ and $V,V'$ by $\mathbb X,\mathbb Y$. Use the restricted
uniform tip measures without renormalizing them. Write $\Theta_J$
for the joint weight of disjoint prescribed components in $J$
from \cite[(1.7)]{thermal} with those tip measures understood.
Restrict the arm from $x$ to miss $\mathbb Y$.
Lemma 8.5 there on the remaining graph bounds the other row
from below by $c/A_m$ times its two rows to the second tips.
Require their components $D_1,D_2$ confined on their respective
sides and missing $\mathbb X$, a restriction denoted $\mathcal D'$.
They are separated by a ratio at least $B_b/(L_bM_2)^2$.
Lemma 8.2 there compares their product with their joint weight
at constant cost. Expose them first to obtain the lower bound
\[
 \frac c{A_m}\int \Theta_F(dD_1,dD_2)\mathbf1_{\mathcal D'}
              W_{J}(x,a')[C\cap\mathbb Y=\varnothing],
             \qquad J=F-D_1-D_2 .
\]
For two sourceless currents on $J$, let $\mathsf B$ be the
union of components hitting $\mathbb Y$. The last weight equals
$\mathbb E_J^{0,0}G_{J-\mathsf B}(x,a')$ by the vacant cut.
Keep $\mathsf B$ missing $\mathbb X$ and use Lemmas 8.5 and
8.2 there on this graph for the first tips, gaining $c/A_m$
times the joint weight of the two confined first components
$C_1,C_2$, an event denoted $\mathcal C'$. Reversing the cut
gives
\[
 \begin{split}
 &\mathbb E_J^{0,0}
   [\mathbf1_{\mathsf B\cap\mathbb X=\varnothing}
        \Theta_{J-\mathsf B}(\mathcal C')]\\
 &=\int\Theta_J(dC_1,dC_2)\mathbf1_{\mathcal C'}
     \Pr_{J-C_1-C_2}^{0,0}(\mathbb X\not\leftrightarrow\mathbb Y)
 \ \ge \tfrac12\Theta_J(\mathcal C').
 \end{split}
\]
Indeed $\mathcal C'$ implies avoidance of $\mathbb Y$ by (G3).
In either order the remaining partition factor is the square
of $Z_{J-\mathsf B-C_1-C_2}/Z_J$, and the inequality uses
Lemma 8.6 there. The four-component weight now separates
between inner and outer pairs at constant cost by Lemma 8.2.
Restrict the second components to avoid the original radial
tubes from the first tips. By (G2) this ensures avoidance of
$\mathbb X$ under confinement, yielding the two displayed
$N_2$ factors. All comparisons were at fixed retained endpoints
and used only nonnegative restrictions or integration. Finally
integrate the pointwise inequality against $\pi_1\otimes\pi_2$
and sum the distant endpoints. The result is at least
$c S_{\rm in}' S_{\rm out}'/(J_{\rm cov} A_m^2)\ge c' I O/A_r^2$.
\end{proof}

\paragraph{Application to the two ensembles.}
In \eqref{eq:inner}, each smooth probability at scale $s$ or $r$
has maximal atom at most $C s^{-3}$ or $C r^{-3}$, respectively.
The critical row sums thus give the required self-pairs, and
$b\asymp A_s/d_s$ supplies the inner mass hypothesis.
In \eqref{eq:outer} take $\eta$ to be the law of the two jointly
translated marks. Both marginals are uniform on translates of
$Q_{r_0}$, so each self-pair costs at most $C A_{r_0}$.
The outer mass hypothesis is exactly \eqref{eq:outer}.
Apply Proposition~\ref{lem:joining}. By switching we obtain, for $Y_s$ as in
Lemma~\ref{lem:bond-production} and $Z=(\sum_{x\in D}\sigma_x)^2$,
\[
 \operatorname{Cov}(Y_s,Z)\ge c I O/A_r^2
             \ge c b(d_r/A_r)\chi^2 H^{-a-3\epsilon}.
\]

Since $Z\ge0$ and $\mathbb E Z\le C T^3\chi$, the supremum error
in \eqref{eq:transferbond} costs at most
\[
 C b d_r H^{-6} T^3\chi
   \le C b(d_r/A_r)\chi^2 H^{-4}\log^3(2+H).
\]
This is negligible. Divide by $b$ and include all omitted pairs
using Griffiths. Thus $k(e_1)\ge c(d_r/A_r) H^{-a-3\epsilon}$.
Whenever the initial $H(\beta)$ is large, it remains large
through the interval by monotonicity. With $r$ still frozen,
\[
        \frac{d H}{d\beta'}\ge c r^3 d_r H^{2-a-3\epsilon}.
\]
Integration gives $t r^3 d_r\le C H(\beta)^{-1+a+3\epsilon}$,
contradicting Proposition~\ref{prop:scale} if $H(\beta)$ is unbounded.
This proves the upper susceptibility bound. The lower one follows
by stability. The cut at the start of this section now gives
$\xi_{\exp}\le C N$, and the axial log-convexity argument of
\cite[Section 4]{thermal} gives the reverse inequality.
For the second-moment length, integrate the exponential tail
with prefactor $C A_r$ and use the stable pairs at distances between
$r/2$ and $r$ for the lower bound. This proves Theorem~\ref{thm:order-one}.

\section{Calibration and passage to infinite distances}\label{sec:limits}
Throughout this section we use Theorem~\ref{thm:order-one}.
For any scale $R\asymp N$ we have
\begin{equation}\label{eq:tailpair}
 G_\beta(y)\le C A_R e^{-c|y|_2/R}
                       \qquad (|y|_2\ge R).
\end{equation}
Indeed use the averaging cut in the proof of
\cite[Proposition 6.1]{thermal} at a sufficiently small fixed
fraction of $N$ and stop the iteration a distance of order $R$
from the other endpoint. There $G_\beta\le G_c\le C A_R$.
Equivalently, on the coordinate axis log convexity bounds successive
ratios by $e^{-1/\xi_{\exp}}$. Begin at a small fixed fraction of
$R$ using the critical upper bound. For arbitrary $y$ use reflection
Cauchy--Schwarz across the plane perpendicular to an axis of maximal
displacement halfway between the sites. Both reflected pairs are
axial at that maximal displacement.

\subsection{Fixing the length and field units}
Let $R=R(t)$ and $Q=Q^{(1)}$ be as in \eqref{eq:Rt}, and consider the
measures
\[
     \nu_t=\frac{b_R^2}{R^3}\sum_{y\in\mathbb Z^3}G_\beta(y)\,\delta_{y/R}.
\]
Put $w(y)=(|y|_2^{-p_-}+|y|_2^{-p_+})e^{-c|y|_2}$. By
\eqref{eq:pair-majorant}, Griffiths and \eqref{eq:tailpair}, the mass
of each point $y/R$ is at most $C$ times the integral of $w$ over a cube of
side $C/R$ containing it, with bounded overlap of these cubes. Hence the
measures $\nu_t$ are tight, their moments of every order are uniformly
integrable, and every weak limit has a density bounded by $Cw$, after
decreasing the constant $c$ in $w$. For smooth compactly supported $f,g$
\[
  \mathbb E\,X_{t,R}(f)X_{t,R}(g)
     =\int\Bigl(\int f(x)g(x+y)\,dx\Bigr)\nu_t(dy)+o(1).
\]
The left side converges by Proposition~\ref{prop:thermalfield}, and the
inner integrals determine the weak limit. Thus $\nu_t$ converges weakly to
$K_Q(y)\,dy$, where $K_Q$ is the two-point function of $Q$ with the first
point at zero. Define
\[
 c_Q=\int_{\mathbb R^3} K_Q(y)\,dy,\qquad
 l_Q^2=\frac1{6c_Q}\int_{\mathbb R^3}|y|_2^2 K_Q(y)\,dy .
\]
Both constants are finite, and they are strictly positive by stability on
a small fixed fraction of $R$. Along the full approach $t\downarrow0$
\[
            b_R^2\chi/R^3\longrightarrow c_Q,\qquad
            \xi/R\longrightarrow l_Q .
\]

Now use the scale $\xi$. By regular variation $tW(\xi)\to l_Q^{3-E}$ and
\[
   \frac{b_\xi^2\chi}{\xi^3}
     =\Bigl(\frac{b_\xi}{b_R}\Bigr)^2\Bigl(\frac R\xi\Bigr)^3
           \frac{b_R^2\chi}{R^3}\longrightarrow l_Q^{2\Delta-3}c_Q .
\]
The field of Theorem~\ref{thm:main} is
$\mathcal X_t=(b_\xi^2\chi/\xi^3)^{-1/2}X_{t,\xi}$.
Proposition~\ref{prop:thermalfield} shows that $X_{t,\xi}$ converges along
the full approach to the law $Q^{(l_Q^{3-E})}$. Therefore $\mathcal X_t$
converges in law and in all joint Schwartz moments to
\[
   \mathcal X=\Bigl(\frac{l_Q^{3-2\Delta}}{c_Q}\Bigr)^{1/2}\Phi,
       \qquad \mathcal L(\Phi)=Q^{(l_Q^{3-E})} .
\]
The symmetries, reflection positivity and non-Gaussianity are part of the
same proposition. For $b>0$ the field $b^\Delta\mathcal X(b\,\cdot)$ is the
same constant multiple of a field with law $Q^{((bl_Q)^{3-E})}$, which
converges to $P_*$ as $b\downarrow0$. This is the short-distance claim. The
argument with $\nu_t$ at the scale $\xi$ shows that the covariance of
$\mathcal X$ has integral $\lim\chi/\chi=1$ and second spatial moment
$\lim 6\xi^2/\xi^2=6$.

\subsection{Transfer of the gap}\label{subsec:gap}
Take $R=\xi$. Use reflection at $x_1=0$ on bounded Lipschitz
functions of compactly supported smooth positive-time smears. As in
\cite[Section 5.4]{magnetic}, quotient by the null space in the
reflection form and complete. Positive-time translations give a
strongly continuous self-adjoint contraction semigroup, denoted
$e^{-u\mathcal H}$. Its vacuum is the constant. For a centred real
cylinder $F$ in this class and its centred lattice version $F_t$,
write
\[
        a_t(j)=\langle (\vartheta F_t)\tau_j F_t\rangle_{\beta,0}.
\]
Here $\vartheta$ is reflection and $\tau_j$ translates the support
by $j$ lattice spacings in the positive time direction. Site and
bond reflection positivity give nonnegativity and log convexity.
At fixed $t$ the covariance of any two such cylinders is bounded by
the sum of pair covariances with the coordinate Lipschitz constants
as weights. This follows by adding and subtracting the corresponding
positive linear majorants and using association. Reflection
Cauchy--Schwarz and the axial rate therefore give
$\limsup_{j\to\infty}a_t(j)^{1/j}\le e^{-1/\xi_{\exp}}$.
Thus $a_t(j)\le a_t(0)e^{-j/\xi_{\exp}}$. Take
$j=\lfloor uR\rfloor$ and use convergence on the subsequence
attaining the upper limit of $R/\xi_{\exp}$. The spectral theorem
and density of centred cylinders give
\[
  0<\limsup_{t\downarrow0} R/\xi_{\exp}\le
             m_*:=\inf\operatorname{spec}(\mathcal H|_{\mathbf1^\perp}).
\]
The orthogonal complement is nonzero since a nonnegative smooth
linear test in a small ball near the plane has strictly positive
reflected covariance by stability. It can be approximated in second
norm by truncated tests. Thus $m_*<\infty$.

We detail the reverse comparison, where compact-scale convergence
alone could miss a weak tail. The two-shell argument of
\cite[Proposition 6.1]{magnetic} uses an oscillation estimate
which is available here directly from \cite[Lemma 2.3]{thermal}.
This replaces Lemma 3.1 of \cite{magnetic}. Its use of critical
Corollary 14.7 becomes Corollary 14.10 of \cite{huang} on the
weakened lattice. The first comparison took the lattice
infinite-distance rate before passing to the scaling limit.
For the reverse bound we first estimate the limiting law at
a large fixed separation, then iterate back on the lattice.
For increasing $F$ write $D(F,V)$ for the difference of its
conditional expectations given the two constant signs on $V$.
Put $a=\lfloor\lambda R\rfloor$ and
$Z_z=\sum_{i\in Q_a(z)}\sigma_i/(|Q_a|\sqrt{A_a})$, where $Q_a$
is the maximum-norm cube. Write $W_z^\pm$ for the signed indicators
$\pm\mathbf1_{\{\sigma|_{Q_a(z)}=\pm1\}}$ divided by the respective
event probabilities. They are both increasing. Define
\[
 J(z)=\operatorname{Cov}(Z_0,Z_z),\quad
 U(z)=D(Z_0,Q_a(z)),\quad V(z)=\max_\pm D(W_0^\pm,Q_a(z)).
\]
Here $U(z)$ is a function of displacement, distinct from $U_r$.
The three quantities are bounded by a fixed constant at separation
at least $10a$ in Euclidean norm, by the separated odds estimate
\cite[Corollary 14.10]{huang} and the second moment bound for $Z$.

For every fixed $s\ge1$,
\[
  \limsup_{t\downarrow0}\sup_{|z|_2\ge sR} J(z)
                           \le C_\lambda e^{-m_*s}.
\]
Indeed along bounded rescaled displacements dominate the two
averages by positive smooth smears in the covariance using
nonnegative pairs. Rotate the limiting displacement to the time
axis and use the gap with a fixed allowance for the smear diameters.
Unbounded displacements give zero by \eqref{eq:tailpair}.
For fixed large $H_1$ the patch estimate of
\cite[Section 6.2]{magnetic} gives
\[
 D(F,Q_{H_1a}(z))\le C_{H_1}\max_{|w-z|_2\le 6H_1a} D(F,Q_a(w))
\]
for $F$ supported outside $Q_{5H_1a}(z)$. The proof reveals
the shell of radius $3H_1a$ in a bounded number of patches,
using the bounded-ratio clause of \cite[Corollary 14.10]{huang}
on each increment. Choose the error coefficient in
\cite[Lemma 2.3]{thermal} less than $1/(4C_{H_1})$.
The tolerance it requires is available by
Proposition~\ref{prop:scale} on $2H_1a$ for small fixed $\lambda$.
Take $\lambda$ also small enough that $b=6H_1\lambda<1/10$
and $e^{m_* b}<2$. With $M\ge1$ the resulting constant, for
$|z|_2\ge R$ we obtain
\[
 U(z)\le \tfrac14\sup_{|w-z|_2\le bR}U(w)+M J(z),\qquad
 V(z)\le \tfrac14\sup_{|w-z|_2\le bR}V(w)+M U(z).
\]
For the second bound the covariance of a normalized pin with
$Z_z$ is bounded by the oscillation at the origin, equal to $U(z)$.
For the limiting upper envelope $P(s)$ of $\max(V,4M U)$ on
$|z|_2\ge sR$ this yields
$P(s)\le P(s-b)/2+C_\lambda e^{-m_*s}$.
Iteration gives $P(s)\le C'_\lambda e^{-m_*s}$.

Fix $0<\nu<m_*$ and $0<\rho<1/4$ with $\nu(1+2\rho)<m_*$.
On shells at Euclidean radii $sR,(1+\rho)sR$ of thickness one,
each partitioned into $O_\lambda(s^3)$ patches of side at most
$a$, use the martingale argument of \cite[Section 6.3]{magnetic}.
For completeness, if $F$ is increasing and supported beyond $2sR$,
the range of its conditional expectation on the first shell is at
most $D(F,D_1)$ for the ball $D_1$ out to $sR+1$. The mean absolute
increments of the normalized pins are bounded by the unconditional
patch oscillations as in \cite[Section 3.2]{magnetic}. On the
second shell the conditional means of the normalized constant pins
on $D_1$ are bounded by $C_\rho$ by the odds estimate, so use the
mean absolute increment bound for $F$ there. Thus, for fixed large
$s$ and sufficiently small $t$,
\[
 D(F,Q_a)\le C_\lambda s^3 e^{-m_*s}D(F,D_1)
 \le C_{\lambda,\rho}s^6 e^{-m_*s}
             \max_{z\ {\rm on\ second\ shell}}D(F,Q_a(z)).
\]
These martingale estimates use only association, the spatial Markov
property and conditional odds, valid at the present coupling.
Choose $s$ so the last coefficient is at most
$e^{-\nu(1+2\rho)s}$. Iterating at translated centres with
$F=\sigma_{ne_1}$ advances by at most $(1+2\rho)sR$ per step.
The remaining oscillation is bounded by two. Taking $n\to\infty$
at fixed $t$ gives $R/\xi_{\exp}\ge\nu$, since the initial
oscillation dominates $2G_\beta(ne_1)$ by conditioning first
on the spin at zero. This proves
Theorem~\ref{thm:main}. In particular the ratio of the two lengths
has a finite strictly positive limit.

\section{Nonlinear response}\label{sec:responses}
\begin{proof}[Proof of Theorem~\ref{thm:responses}]
In this section put $R=\xi$, $b=\sqrt{R^3/\chi}$ and
$S=\sqrt{R^3\chi}$. Thus $b^2 A_R\asymp1$ and $Sb=R^3$.
For an even list of $n$ points, fix $x_1=0$ and consider
\[
 b^n\operatorname{cum}_{\beta,0}
     (\sigma_{\lfloor Rx_1\rfloor},\ldots,\sigma_{\lfloor Rx_n\rfloor}).
\]
We first bound this by an integrable function independent of $t$.
Let $D$ be the Euclidean
diameter of the list. Split the points into two nonempty parts at
mutual distance at least $D/n$, by taking the components at
threshold $D/n$ with strict inequality for adjacency.
Subtract the cumulant computed after making the two parts
independent, which is zero. Telescope each partition product.
Each changed moment is a covariance between products on the
opposite sides. With even slot counts on both sides it is bounded by
a sum of products of pair functions with at least one crossing
pair by \cite[Section 1.2, switching and the even-list estimate
in Section 3.3]{thermal}. Indeed the two marked pairs are bounded
by the two crossed products. With odd counts on both sides the
separate means vanish and every matching in the ordinary Wick bound
crosses. Mixed parities give zero. These arguments also apply to
repetitions.

Thus for constants depending on $n$ an integrable majorant is
\[
 C_n e^{-c_n D}\sum_{\text{matchings }M}
       \prod_{ij\in M}\big(1+|x_i-x_j|_2^{-p_+}\big).
\]
Use \eqref{eq:tailpair} on the crossing pair for large $D$ and
critical domination otherwise. Integrability follows on bounded
regions from disjointness of the matched pairs and $p_+<3$,
with at most polynomial growth of these integrals on expanding
balls.

Let $f\ge0$ be smooth and compactly supported with integral one, and let
$0\le\eta_M\le1$ be smooth cutoffs equal to one on $|x|_2\le M$. By
Theorem~\ref{thm:main} the joint cumulant of $\mathcal X_t(f)$ and $n-1$
copies of $\mathcal X_t(\eta_M)$ converges to the same cumulant for
$\mathcal X$. By translation invariance and the majorant, replacing all
$\eta_M$ by one changes it by at most $\epsilon_M$, uniformly in $t$, where
$\epsilon_M\to0$ as $M\to\infty$. At each $\beta<\beta_c$ the lattice
cumulant sum is the corresponding pressure derivative by
\cite[Section 10.1]{thermal}. After the replacement the cumulant is
therefore
\[
  S^{-n}\Bigl(\sum_if(i/R)\Bigr)\partial_h^nP(\beta,0)
    =(1+o(1))\,\frac{\partial_h^nP(\beta,0)}{\chi^{n/2}R^{3(n/2-1)}},
\]
since $R^3S^{-n}=\chi^{-n/2}R^{-3(n/2-1)}$. Hence these ratios converge, and
their limit is the limit as $M\to\infty$ of the joint cumulants of
$\mathcal X(f)$ and $n-1$ copies of $\mathcal X(\eta_M)$. The majorant
passes to the limiting field. Indeed the normalized lattice cumulants define
signed measures with step densities bounded by the integrable majorant on
every bounded set. These measures are uniformly absolutely continuous, and
their limit is determined by products of smooth tests. The connected
$n$-point function of $\mathcal X$ is therefore
a translation-invariant function with the same bound and without terms on
the diagonals, and the last limit is its integral with one point fixed.
This proves the response formula. No convergence of lattice correlations at
fixed points is needed. The fourth cumulant is nonpositive by switching.
It cannot vanish identically by the short-distance convergence
in Theorem~\ref{thm:main} and the strictly negative critical limit on positive test functions
\cite[Theorem 1.1]{huang}. There is no diagonal contribution,
so its integral is strictly negative.

For the equation of state, take a smooth compactly supported cutoff $0\le\eta\le1$
equal to one on a cube of radius $M$. The finite-support applied
field $h_i=u\eta(i/R)/S$ changes the law by the normalized weight
$\exp(u\mathcal X_t(\eta))$. All joint compact smear moments
therefore converge to the corresponding tilted moments by the
zero-field Wick exponential bound, which also controls the squares of the tilt weights uniformly
on bounded $u$-intervals. For $u$ in such an interval,
arbitrary fields in $[0,u/S]$ give
$0\le b\langle\sigma_i\rangle\le b\chi u/S=u$ by integration of
the signed-field covariance bound of \cite[Corollary 1.3]{DSS}.
The variance of any real smear is bounded by the zero-field
variance of the smear with absolute coefficients, using association
and the same comparison. These estimates also hold for constant
fields by exhaustion. For a fixed smooth test $f$ supported inside
a cube of radius $L$, the total variation distance of the restricted
law from that for the homogeneous field $u/S$ is at most
$C(L/M)^{p_-/2}$ for $M$ sufficiently large compared with $L$.
Indeed use \cite[Corollary 14.10]{huang} for the law with the common
cutoff field, reweight on the distant exterior by a positive
density, and exhaust by finite perturbations. Consequently the
expectations of $\mathcal X_t(f)$ differ by at most
$C_{f,u}(L/M)^{p_-/4}$ by Cauchy--Schwarz. Taking $f$ of integral
one and then $M\to\infty$ gives convergence of $\mathcal M_t(u)$
by translation invariance, since the Riemann sum
$R^{-3}\sum_i f(i/R)$ tends to one. The same covariance bound makes every
$\mathcal M_t$ Lipschitz with constant one. This implies local
uniform convergence. Integration gives the pressure statement
since $R^3/S=b$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{9}
\bibitem{ADS} M. Aizenman, H. Duminil-Copin and V. Sidoravicius,
\emph{Random currents and continuity of Ising model's spontaneous
magnetization}, \href{https://arxiv.org/abs/1311.1937v3}{arXiv:1311.1937v3} (2014).
\bibitem{DSS} J. Ding, J. Song and R. Sun,
\emph{A new correlation inequality for Ising models with external fields},
\href{https://arxiv.org/abs/2107.09243v3}{arXiv:2107.09243v3} (2022).
\bibitem{DT} H. Duminil-Copin and V. Tassion,
\emph{A new proof of the sharpness of the phase transition for
Bernoulli percolation and the Ising model},
\href{https://arxiv.org/abs/1502.03050v2}{arXiv:1502.03050v2} (2016).
\bibitem{magnetic} D. Goel,
\emph{Any magnetic field opens a 3D Ising mass gap and pins down critical exponents},
\href{https://hexagonmath.org/2612.03270v2}{Hexagon 2612.03270v2} (2026).
\bibitem{thermal} D. Goel,
\emph{Thermal critical exponents and hyperscaling proved for 3D Ising magnets},
\href{https://hexagonmath.org/2612.03280v1}{Hexagon 2612.03280v1} (2026).
\bibitem{rfim} D. Goel,
\emph{Any random magnetic field lowers the 3D Ising critical temperature},
\href{https://hexagonmath.org/2612.03684}{Hexagon 2612.03684} (2026),
\href{https://doi.org/10.5281/zenodo.25349126}{doi:10.5281/zenodo.25349126}.
\bibitem{ordered} D. Goel,
\emph{The spontaneous magnetization of the 3D Ising model vanishes with exponent $\Delta/(3-E)$},
\href{https://hexagonmath.org/2612.04098}{Hexagon 2612.04098} (2026),
\href{https://doi.org/10.5281/zenodo.25367927}{doi:10.5281/zenodo.25367927}.
\bibitem{widom} D. Goel,
\emph{3D Ising critical exponents match across the phase transition, as Widom and Kadanoff predicted},
\href{https://hexagonmath.org/2612.04100}{Hexagon 2612.04100} (2026),
\href{https://doi.org/10.5281/zenodo.25373679}{doi:10.5281/zenodo.25373679}.
\bibitem{huang} T. C. Huang (contributor),
\emph{Construction of the three-dimensional Ising conformal field theory},
\href{https://hexagonmath.org/2612.02399v2}{Hexagon 2612.02399v2} (2026).
\end{thebibliography}
\end{document}